\documentclass[11pt,a4paper]{article}
\newcommand{\PaperTitle}{Large and small zeta values at zeros of higher derivatives}
\newcommand{\TitleLines}{Large and small zeta values\\ at zeros of higher derivatives}
\newcommand{\ShortTitle}{Zeta values at zeros of higher derivatives}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,top=27mm,bottom=29mm,left=29mm,right=29mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor,booktabs,enumitem,fancyhdr}
\usepackage{titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182E42}
\definecolor{link}{HTML}{155474}
\hypersetup{colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,
  pdfauthor={Brice Pouly},pdftitle={\PaperTitle},bookmarksnumbered=true,bookmarksopen=false}
\setlist{nosep,topsep=.4em,leftmargin=*}
\titleformat{\section}{\normalfont\large\bfseries\color{ink}}{\thesection}{.8em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .9ex minus .3ex}{1.3ex plus .4ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.8ex plus .2ex}
\newcommand{\frontmatterRMF}{%
 \thispagestyle{plain}
 \begin{center}
 {\LARGE\bfseries\color{ink}\TitleLines\par}
 \vspace{.9em}{\large Brice Pouly\par}
 \vspace{.45em}{\small Research and writing with AI assistance\par}
 \end{center}\vspace{.25em}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\lcm}{lcm}

\newcommand{\eps}{\varepsilon}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\one}{\mathbf1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\oa}[2]{\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/#1}{#2}}

\usepackage{tikz}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\,d}
\newcommand{\area}{\,dA}
\newcommand{\cD}{\mathcal D}
\newcommand{\cA}{\mathcal A}

\newcommand{\cI}{\mathcal I}
\newcommand{\cF}{\mathcal F}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cL}{\mathcal L}

\newcommand{\cR}{\mathcal R}
\newcommand{\cU}{\mathcal U}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\He}{\mathrm{He}}
\newcommand{\Hez}{\mathcal H}
\newcommand{\ts}{\mathsf T}
\newcommand{\EP}{\EE_P}
\newcommand{\PPt}{\PP_{\rm ht}}
\newcommand{\EEt}{\EE_{\rm ht}}

\newcommand{\high}{\mathrm h}
\newcommand{\cp}{\xrightarrow{\PP}}
\newcommand{\law}{\ \Longrightarrow\ }

\begin{document}
\frontmatterRMF
\begin{abstract}
How often does the Riemann zeta function take an extremely
large or small value at a zero of its $k$th derivative?
Fix $k\ge1$ and a vertical strip with left edge $1/2<s<1$.
For $Y<\Im w\le2Y$, let $\rho$ be the number per unit
height of zeros $w$ of $\zeta^{(k)}$ with $\zeta(w)\ne0$ and
$\pm\log|\zeta(w)|\ge T$, where $T=D^{1-s}/(\log D)^2$
and $D\to\infty$. For either sign
$\log\rho\sim-C(s)D/\log D$ up to $D=\kappa\log Y$
for sufficiently small fixed $\kappa>0$. The positive
constant is independent of $k$. We evaluate $\log\rho$
to within $O(\log D)$ in this range and give an asymptotic
equivalent for $\rho$ if $(\log Y)^s/(D^s\log D)\to\infty$.
We can also prescribe the phase to accuracy $D^{-s}$.

Each root of a Hermite polynomial gives a possible local
form of the function. For $k\ge2$, one form accounts for
almost all the large values. Two conjugate forms share
the small values. We locate the neighbouring zeros
relative to the edge of the strip. Conversely, given the
starting point and the counting parameters, the nearby
zeros of one higher derivative give the logarithm of
the value up to an error tending to zero in probability.
For small values with a prescribed nonreal phase we find
a change at $s=5/7$ in the weights of the two forms when
their centres are equidistant from that phase.

If the threshold uses the actual real part of each
zero, we obtain equivalents for $D=o(\log Y)$.
We locate the unique maximum of $C(s)$. We can also
choose a threshold making the real parts asymptotically
uniform on a fixed interval. For small values and $k\ge2$
this choice gives a uniform phase law with estimates
on shrinking arcs.

We compute these frequencies for random Euler products
by exponential tilting along the constraint on the
derivative, then compare small sets of Taylor data in
height. Separately, under the Riemann hypothesis, we
obtain a pointwise bound for the complex logarithm, with
one additional power of $\log\log\Im w$ in the denominator
for each sufficiently close zero of the derivative of
order $k$.
\end{abstract}
\begingroup
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.2em}}
\makeatother
\small
\tableofcontents
\endgroup

\section{Two zeros at nearly the same abscissa}\label{sec:two}

Suppose $\zeta''(w)=0$ and $0<|\zeta(w)|\le\e^{-T}$
with $T$ large. Is there a second zero of $\zeta''$ nearby
at which $\zeta$ is just as small? The simplest local
approximation gives such a pair, with equal moduli and
equal real parts. If we choose the first zero in a
prescribed strip, does its partner still lie inside?

Fix $1/2<s<1$ and $0<b<1-s$. All logarithms are natural.
For a first result take $D=(\log Y)^\delta$ with
$0<\delta<1$ fixed and let
\begin{equation}\label{eq:first}
 R=\log D,\qquad T=D^{1-s}/R^2,\qquad
 \ell=1/(R\sqrt T).
\end{equation}
Choose uniformly among the zeros just described in
$s\le\Re w\le s+b$, $Y<\Im w\le2Y$, counting each with
its multiplicity. In the following statements $Y\to\infty$.
We write $\cp$ for convergence in probability under this
choice.

\begin{thm}\label{thm:two}
The count is $Y^{1-o(1)}$. With probability tending to one
the chosen zero is simple, and within $3\ell$ of it we
find exactly one other zero $w'$ of $\zeta''$ and
exactly one zero $w_0$ of $\zeta'$. For an asymptotically fair sign
$B\in\{-1,1\}$,
\begin{align*}
 \frac{w'-w}{\ell}+2\ii B&\cp 0, &
 \frac{\zeta(w')}{\zeta(w)}&\cp 1,\\
 \frac{w_0-w}{\ell}+\ii B&\cp 0, &
 \frac{\zeta(w_0)}{\zeta(w)}&\cp\e^{1/2}.
\end{align*}
On the finer horizontal scale,
\begin{equation}\label{eq:firstleft}
 RT\big(\Re w-s,\ \Re w_0-s,\ \Re w'-s\big)
                       \cp (0,-1/4,-1/2).
\end{equation}
With probability tending to one there is no other
index in the count within vertical distance
$\exp(D^\theta)$ of $w$ for each fixed
$0<\theta\le\min(s/(2+2s),(1-s)/2)$.
\end{thm}

Here and below we may set marks such as $w'$ to arbitrary
fixed values when the asserted local configuration fails.
The second zero falls outside the strip. An argument
using only the limit of the quotients of values would
miss the separation.

\subsection{Where the two signs enter}

Write $g=\log\zeta$ locally and $v=\ell g'(w)$.
The equation of the zero is
\[
                       v^2+\ell^2g''(w)=0 .
\]
We shall prove that $\ell^2g''(w)$ tends to one in
probability. Then $v$ is close to $\ii B$ and, to
leading order on bounded sets of $u$,
\[
          \frac{\zeta(w+\ell u)}{\zeta(w)}
             \simeq \exp(\ii B u+u^2/2).
\]
The derivative of the model vanishes at $-\ii B$,
where its value is $\e^{1/2}$. Its second derivative
vanishes at $0$ and $-2\ii B$, where its value is one.
Both displacements are purely imaginary. Figure~\ref{fig:pair}
shows what is lost in taking this first limit.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small]
 \begin{scope}[x=1.25cm,y=1.25cm]
 \fill[ink!6] (0,.37) rectangle (2.28,-2.4);
 \draw[ink!60] (0,.37)--(0,-2.4);
 \draw[->,ink!65] (-1.8,0)--(2.1,0);
 \node[above] at (1.68,0) {$\Re u$};
 \fill[ink] (0,0) circle (2.7pt) (0,-2) circle (2.7pt);
 \draw[link,thick,fill=white] (0,-1) circle (3.1pt);
 \node[above left] at (-.04,.02) {$0$};
 \node[left] at (-.06,-1) {$-\ii$};
 \node[left] at (-.06,-2) {$-2\ii$};
 \node at (.22,-2.79) {Scale $\ell$ in both directions};
 \end{scope}
 \begin{scope}[shift={(7.25,0)},x=4.5cm,y=1.25cm]
 \fill[ink!6] (0,.37) rectangle (.45,-2.4);
 \draw[ink!60] (0,.37)--(0,-2.4);
 \draw[->,ink!65] (-.83,0)--(.43,0);
 \node[above] at (.27,0) {$RT(\sigma-s)$};
 \draw[densely dashed,ink!45] (-.25,0)--(-.25,-1)--(0,-1);
 \draw[densely dashed,ink!45] (-.5,0)--(-.5,-2)--(0,-2);
 \node[above] at (-.25,0) {$-\frac14$};
 \node[above] at (-.5,0) {$-\frac12$};
 \fill[ink] (0,0) circle (2.7pt) (-.5,-2) circle (2.7pt);
 \draw[link,thick,fill=white] (-.25,-1) circle (3.1pt);
 \node[left] at (-.27,-1) {$w_0$};
 \node[left] at (-.52,-2) {$w'$};
 \node[below right] at (0,0) {$w$};
 \node at (-.17,-2.79) {Horizontal scale $1/(RT)$};
 \end{scope}
\end{tikzpicture}
\caption{Limiting positions for $B=1$. The filled points
are zeros of $\zeta''$ and the open point is a zero of
$\zeta'$. In both views the vertical coordinate is the
change in ordinate divided by $\ell$. Shading indicates
the strip to the right of $s$.}\label{fig:pair}
\end{figure}

Two corrections matter. The cubic term in the logarithm
moves the zeros. Also, conditioning on a zero of $\zeta''$
changes the preferred imaginary part of the logarithm by
order $\sqrt T$. This changes the direction of the line
through the zeros. The two effects enter \eqref{eq:firstleft}
at the same order.

For the $k$th derivative the second-degree equation in
$v$ becomes an equation with $k$ possible solutions.
The leading approximation identifies them with roots
of a Hermite polynomial. Computing how often each occurs
requires greater precision. At the scale of the leading
exponential rate they all have the same frequency.
At the next two scales the answer depends on the sign
of $\log|\zeta|$.

\section{Functions, intervals and thresholds}\label{sec:settings}

Let $1/2<s<1$, $0<b\le\infty$, $\alpha>0$ and
$k\ge1$ an integer be fixed. Use the strip and interval
\begin{equation}\label{eq:strip}
           s\le \Re w\le s+b,\qquad U<\Im w\le U+Y .
\end{equation}
An infinite $b$ means there is no upper bound on $\Re w$.
We study three types of function in height and one
stationary random function.

\begin{enumerate}[label=\textup{(\roman*)}]
\item For the Riemann zeta function $F=\zeta$ put
$\alpha=1$. One may take $U=Y\to\infty$. Additional
ranges are given below.
\item For arbitrary completely multiplicative $f$ of
modulus one, take
\begin{equation}\label{eq:section}
       F(w)=\sum_{j\le X}d_\alpha(j) f(j)j^{-w},
    \qquad \sum_{j\ge1} d_\alpha(j)j^{-w}=\zeta(w)^\alpha
                     \quad(\Re w>1),
\end{equation}
where the power is positive for real $w>1$.
Require $X,Y\to\infty$, $X\ge Y^\eps$ and
$Y\ge X^{2(1-s)+\eps}$ for fixed $\eps>0$.
Here $U$ is arbitrary.
\item For the same choice of phases, one may also take
\begin{equation}\label{eq:cut}
      F(w)=\exp\left(\alpha\sum_{p^d\le Y^\delta}
                 \frac{f(p)^d}{d p^{dw}}\right)
\end{equation}
with $0<\delta<1/2$ fixed, $Y\to\infty$ and arbitrary $U$.
The index $p$ always runs over primes and $d\ge1$.
\item For the random model put
\begin{equation}\label{eq:torus}
     F(w)=\e^{g(w)},\qquad
         g(w)=\alpha\sum_{p,d}\frac{\omega_p^d}{d p^{dw}},
              \qquad \Re w>1/2 ,
\end{equation}
where the $\omega_p$ are independent uniform points on
the unit circle. The powers $d\ge2$ converge absolutely
on compact sets. For the first powers, on a slightly
larger rectangle the sum of the expected squared
$L^2$ norms is finite. The martingale maximal inequality
there and the area submean inequality on the smaller
rectangle give almost sure locally uniform convergence,
using a countable exhaustion. Vertical translation
preserves the law. Use a unit height interval.
\end{enumerate}

\subsection{Other intervals for zeta}\label{sec:intervals}

For $\zeta$ let $Y\to\infty$ with $U\ge Y$.
As in \cite[Sections~2.2 and 35]{PoulyExtreme} each
of the following suffices.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $Y\ge U^{2\nu(1-s)+\eps}$ with $\nu=1273/4053$
and fixed $\eps>0$.
\item Under the Lindel\"of hypothesis, $Y\ge U^\eps$
for fixed $\eps>0$.
\item Under the Riemann hypothesis \textup{(RH)},
$Y\ge(\log U)^B$ with fixed $B>4(1-s)/(2s-1)$.
\item For $V\to\infty$ and $Y_0\to\infty$ with $Y_0\le V$,
all $Y_0\le Y\le V$ and $V\le U\le2V$, outside one set
of origins $U$ of measure $O(VY_0^{-\delta_0})$ for
some $\delta_0>0$ depending only on $s$. This set can
be taken independent of $Y$, the threshold and the
phase restriction.
\end{enumerate}
Section~\ref{sec:cells} gives the analytic input needed
on these intervals. The case $U=Y$ also has a direct
proof there.

\subsection{Two counts}\label{sec:tails}

The signs $e=\pm1$ distinguish large and small values.
We use $\e$ for the base of natural logarithms.
Let $D\to\infty$ and put
\begin{equation}\label{eq:scales}
 \begin{aligned}
 R&=\log D,& N&=D/R,& q&=\alpha D^{-s},\\
 H&=qN,& T&=H/R=\alpha D^{1-s}/R^2,&
          \eta&=T^{-1/2},\qquad \ell=\eta/R .
 \end{aligned}
\end{equation}
Equivalently, given $T\to\infty$ use the large solution
for $D$. The scale $D$ is the size of the primes that
will determine the leading exponential rate. A factor
$R$ separates the size $H$ of a shifted derivative
from the size $T$ of the logarithm itself.

Count indices of zeros of $F^{(k)}$ in \eqref{eq:strip}
satisfying
\begin{equation}\label{eq:tails}
              F(w)\ne0,\qquad e\log |F(w)|\ge T .
\end{equation}
In the second count impose in addition
\begin{equation}\label{eq:phase}
 \left|F(w)\e^{-eT-\ii\phi}-1\right|\le A T/N ,
       \qquad -\pi<\phi\le\pi,\qquad c_0\le A\le C_0 R ,
\end{equation}
with $c_0,C_0>0$ fixed. All indices at a zero of
multiplicity $j$ are counted, giving weight $j$.
The exclusion in \eqref{eq:tails} matters for small
values. No logarithm of the function needs to be
chosen to define either count. Taking $A=\lambda R$
with $\lambda>0$ fixed gives relative radius $\lambda q$.

Write $\rho,\rho^\phi$ for the two counts divided by
$Y$ in height. In the random model take their expectations
per unit height. A probability statement about a counted
point refers to a uniform choice of an index in height.
In the random model its probability is the expected
number satisfying the statement divided by the expected
count. The same convention applies when restricting to
a class of indices. Positivity in all the limits below
follows from the estimates for the counts.

Put $L=\log Y$ in height. Our two ranges there are
\begin{align}
   &L^s q/R\longrightarrow\infty,
                       &&\text{relative estimates},\label{eq:fine}\\
   &D\le\kappa L,
                       &&\text{logarithmic estimates},\label{eq:wide}
\end{align}
where $\kappa>0$ is sufficiently small and fixed.
The logarithmic estimate for \eqref{eq:phase} uses
$A=\lambda R$ with $\lambda$ in a fixed compact subset
of $(0,\infty)$. No condition involving $Y$ is required
for the random model. All estimates are uniform in
the sign, the allowed intervals, the phases of $f$,
$\phi$ and the specified ranges for $A$. Constants
including $\kappa$ may depend on the fixed parameters
and the compact sets. We use $\sim$ for ratio tending
to one, and $\asymp$ for two positive quantities with
ratio bounded above and away from zero.

\section{Frequencies of the different slopes}\label{sec:counts}

At the scale $\ell$ the logarithm will have a linear
and a quadratic term of order one. The polynomials
needed to differentiate the corresponding exponential
are the probabilists' Hermite polynomials
\[
         \He_j(v)=j!\,[t^j]\exp(vt-t^2/2).
\]
Their zeros are simple and real, as recalled in
Section~\ref{sec:roots}. Write $\cR_k$ for the set of
zeros of $\He_k$ and $h_k=\max\cR_k$, so $h_1=0$,
$h_2=1$ and $h_3=\sqrt3$.

For an index satisfying \eqref{eq:tails}, label it by
the $r\in\cR_k$ for which
\begin{equation}\label{eq:label}
                \left|\ell F'(w)/F(w)-r\sqrt e\right|
\end{equation}
is smallest, resolving ties by the smaller $r$.
Use $\sqrt 1=1$ and $\sqrt{-1}=\ii$.
Call this class the branch $r$, and use subscripts $r$
on either frequency. Outside a set of relatively negligible
size this simple rule identifies a local solution
of the derivative equation. It works with no choice of
a logarithm.

\subsection{Constants and centres}\label{sec:constants}

For $v\ge0$ define
\[
  f_0(v)=\log I_0(v)=
      \log\int_{-\pi}^{\pi}\exp(v\cos u)\,\frac{du}{2\pi},
             \qquad \mu(v)=f_0'(v).
\]
On affine polynomials $P(x)=p_0+p_1x$ with complex
coefficients put
\begin{equation}\label{eq:functional}
 \cF(P)=\int_\R f_0(\e^{sx}|P(x)|)\e^{-x}\dd x .
\end{equation}
Take $P_*$ maximizing $\Re p_1-\cF(P)$, let
$\beta>0$ be its linear coefficient and $K$ the Hessian
of $\cF$ there in the four real variables.
Section~\ref{sec:tilt} proves existence, uniqueness and
the identity $\cF(P_*)=s\beta$. Thus
\[
             C=(1-s)\beta
\]
is the maximum. These are $\beta_2,K_2,C_2$ of
\cite[Sections~3 and 7]{PoulyExtreme}.

We need one finite-$D$ cost for each branch. We describe
it first in terms of expectations, so that all the
quantities in the count can be computed using only
\eqref{eq:torus}. At $\sigma=s+a/R$ write
\begin{equation}\label{eq:X}
     X_j=(\partial+R)^jg,\qquad U_j=X_j/H,\qquad
           W=(U_2,\ldots,U_J),\qquad J\ge\max(2,k).
\end{equation}
Here $\partial$ is complex differentiation. Use
$z=g/T$ and $v=\ell g'$. Then
$U_0=z/R$ and $U_1=z+\eta v$.
For $a$ near zero and $z$ near $e$, the equation
$F^{(k)}=0$ gives a possible value $V_r(z,W)$ of $v$
near $r\sqrt e$ for each $r$. It is the polynomial
root specified by \eqref{eq:bell}--\eqref{eq:branch}.
Write
\[
     B_r(z,W)=(z/R,z+\eta V_r(z,W),W),\qquad
      \cF_a(P)=N^{-1}\log\EE\exp(NP\cdot U).
\]
With $U=(U_0,\ldots,U_J)$ we use real scalar products
$P\cdot U=\Re\sum_j\overline{p_j} U_j$ and real
derivatives. The matrix transpose is taken in these
same coordinates. Use the solution near the limiting
one of
\begin{equation}\label{eq:system}
 \nabla\cF_a(P)= B_r(z,W_*),\qquad
               (D_W B_r(z,W_*))^{\ts}P=0.
\end{equation}
The first equation makes the indicated vector a mean.
The second makes the linear form $P$ vanish on the tangent
directions along which the higher derivatives are free.
Proposition~\ref{prop:system} specifies the limiting
solution and proves local uniqueness. Increasing $J$
above $\max(2,k)$ only appends zero coefficients to $P$
and the corresponding means to $W_*$.

Define
\begin{equation}\label{eq:j}
 j_r(a,z)=P\cdot B_r(z,W_*)-\cF_a(P),\qquad
                   J_r(y)=N j_r(0,e+\ii y/T).
\end{equation}
A small fixed neighbourhood $|y|\le c_1 T$ suffices.
Write $y_r$ for the unique minimizer there, and let
$\cL_r$ consist of the nearest members of $\phi+2\pi\Z$
on either side of $y_r$. In case of equality with a
lattice point use it and the next point above it.
Finally put
\begin{equation}\label{eq:IA}
    I(A)=\int_{\substack{u^2+v^2\le A^2\\u\ge0}}
         \e^{-\beta u}\dd u\dd v
           =2\int_0^A \sqrt{A^2-u^2}\,\e^{-\beta u}\dd u .
\end{equation}

\begin{thm}[Counts]\label{thm:counts}
For each $r\in\cR_k$, in the relative range
\eqref{eq:fine} in height and without that condition
in the random model,
\begin{align}
  \rho_r
     &\sim\frac{\exp(-J_r(y_r))}
               {(2\pi)^{3/2}\beta^{5/2}\sqrt{\det K}\,R\sqrt N},
                                          \label{eq:equiv}\\
  \rho_r^\phi
     &\sim\frac{I(A)}{(2\pi)^2\beta\sqrt{\det K}\,D}
                       \sum_{y\in\cL_r}\exp(-J_r(y)).
                                          \label{eq:equivphi}
\end{align}
In height in the logarithmic range \eqref{eq:wide},
write $\cA_r,\cA_r^\phi$ for the right sides of
\eqref{eq:equiv} and \eqref{eq:equivphi}. Then
\begin{align}
   \log(\rho_r/\cA_r)
       &=O(1+R(D/L)^s),\label{eq:wide1}\\
   \log(\rho_r^\phi/\cA_r^\phi)
       &=O(1+R(D/L)^s)\qquad(A=\lambda R).
                                            \label{eq:wide2}
\end{align}
In all four formulas the leading logarithm is
$-(C+o(1))N$. They hold unchanged if one counts only
simple zeros, or also imposes $\Re w\le s+R/D$.
\end{thm}

For example, for $F=\zeta$, $Y=U$, $D=\kappa\log Y$
and either sign we get
\begin{equation}\label{eq:many}
  Y\exp\left(-(\kappa C+o(1))
                     \frac{\log Y}{\log\log Y}\right)
\end{equation}
simple zeros in the restricted strip even when we
prescribe the phase to relative accuracy $\lambda q$.
Here and throughout, an exponential with $o(1)$ in
its exponent has exactly the precision indicated there.
For $w=\sigma+\ii t$ at these points,
\[
 e\log|\zeta(w)|=(\kappa^{1-s}+o(1))
           \frac{(\log t)^{1-\sigma}}{(\log\log t)^2}.
\]
Indeed $\sigma-s\le R/D$ and \eqref{eq:phase} fixes
the logarithmic modulus to within $O(q)$.

\begin{thm}[Selection]\label{thm:selection}
In the ranges of Theorem~\ref{thm:counts}, for either
count, the proportion on the following branches tends
to one.
\begin{equation}\label{eq:choose}
 \begin{array}{c|c|c}
     & e=1 & e=-1\\ \hline
   k=1 & 0 & 0\\
   k\ge2 & -h_k & -h_k,\ h_k .
 \end{array}
\end{equation}
For $k\ge2$, in the relative range without the phase
condition, the two small-value branches each have
limiting proportion $1/2$. For small values on any
branch $y_r=-(r/2+o(1))\sqrt T$. For large values
$y_r=0$ exactly.
\end{thm}

The finer estimates in Section~\ref{sec:selection} explain
why even the logarithmic range distinguishes these
branches. The gap in the cost between a surviving branch
and any discarded one is of order $N/\sqrt T$ for large
values and $N/T$ for small values. Both dominate $R$.
The lattice of possible phases can split a pair with
equal minimum costs.

\section{The view from a counted zero}\label{sec:local}

We next describe a point chosen on a given branch.
In height take $g$ to be the logarithm continued
horizontally from the right, starting with the branch
tending to zero at infinity. All assertions involving
$g$ will hold on rectangles where this determines a
holomorphic logarithm. The complementary indices have
negligible relative frequency by Section~\ref{sec:cells}
and the counts. In the random model use
\eqref{eq:torus}. Fix a branch and put $z=g(w)/T$.

\begin{thm}[Depth and value]\label{thm:marks}
In the relative range, without \eqref{eq:phase},
\begin{equation}\label{eq:marks}
 \left(\beta D(\Re w-s),\
       \beta N(e\Re z-1),\
       \sqrt{\beta N}\,(\Im z-y_r/T)\right)
           \law (E_1,E_2,Z),
\end{equation}
where $E_1,E_2$ are exponentials of mean one and $Z$
is a real standard normal, all independent.

With \eqref{eq:phase}, the lift $y\in\phi+2\pi\Z$
nearest to $\Im g(w)$ lies in $\cL_r$ with probability
tending to one. Its probabilities on that set are,
up to relative error $o(1)$, proportional to
$\exp(-J_r(y))$. Given either of these lifts put
\[
           u=N(e\Re z-1),\qquad v=N(\Im z-y/T).
\]
For $A\to A_0<\infty$ the limiting law of $(u,v)$
has density
\begin{equation}\label{eq:disc}
   I(A_0)^{-1}\e^{-\beta u}
     \one_{\{u\ge0,\ u^2+v^2\le A_0^2\}} .
\end{equation}
For $A\to\infty$, $\beta u$ and $v/A$ converge jointly
to an exponential of mean one and a uniform point
of $[-1,1]$, independently. In both cases the normalized
depth has the limit in \eqref{eq:marks}, independently
of the other variables.
\end{thm}

In particular, without \eqref{eq:phase}, $\Im g(w)-y_r$
tends to zero in probability since $T/\sqrt N\to0$.
We shall keep the exact centre when reducing the
imaginary part modulo $2\pi$.

\begin{thm}[Neighbouring derivatives]\label{thm:geometry}
For either count in the corresponding ranges of
Theorem~\ref{thm:counts}, a chosen zero is simple with
probability tending to one. On branch $r$,
\begin{equation}\label{eq:model}
        \frac{F(w+\ell u)}{F(w)}
                   \cp \exp\big(r\sqrt e\,u-eu^2/2\big)
\end{equation}
locally uniformly in $u\in\C$. For each fixed $d\ge1$
and $t\in\cR_d$ there is a zero $w_t$ of $F^{(d)}$
such that
\begin{equation}\label{eq:neighbour}
     \frac{w_t-w}{\ell}\cp\frac{r-t}{\sqrt e},
     \qquad
     \frac{F(w_t)}{F(w)}\cp\exp((r^2-t^2)/2).
\end{equation}
With probability tending to one there is exactly one
such zero in each sufficiently small fixed disc about
the indicated limit in $u$ coordinates. On compact
sets outside these discs there are no other zeros
with probability tending to one. For $d=k,t=r$ take
$w_t=w$. All assertions hold jointly for any finite
set of orders.

For $e=-1$ the horizontal offsets have the finer limit
\begin{equation}\label{eq:horizontal}
   RT(\Re w_t-s)\cp
             \frac{(r-t)(r+4t)}{12}+\frac{d-k}{3}.
\end{equation}
For either sign, if $k\ge2$ and $r$ is a surviving
branch in \eqref{eq:choose}, both the associated zero
of $F'$ and the zero for $d=k,t=-r$ lie strictly to
the left of the strip with probability tending to one.
\end{thm}

The statements concern the neighbourhood of $w$ even
when some of it lies outside the counting strip.
Section~\ref{sec:fluctuation} gives a common Gaussian
fluctuation of the rescaled positions, after centring
them using \eqref{eq:system}. The implication works
also in the other direction. Section~\ref{sec:inverse}
recovers $g(w)$ to an error $o_{\PP}(1)$ from the local
positions for a single order $d\ge2$ and the parameters
of the count.

\begin{thm}[Separation]\label{thm:distance}
For either count in the ranges of Theorem~\ref{thm:counts},
choose an index from the whole count for a fixed sign.
With probability tending to one no other index of that
count has ordinate within
\begin{equation}\label{eq:sep}
              \exp(c_2\,\cD(s,D)),\qquad
 \cD(s,D)=\min\{(D^s R^2)^{1/(2+2s)},R D^{(1-s)/2}\}
\end{equation}
of its ordinate, for some fixed $c_2>0$.
When $e=1$ or $k=1$ one may omit the second term
without a phase test and replace it by $D^{1-s}/R^2$
with a phase test.
Assuming RH the distance may be taken to be
$\exp(c_3\sqrt D)$ for some fixed $c_3>0$.
In the random model comparisons include the entire
vertical strip, also outside the unit interval.
In height both indices must be in \eqref{eq:strip}.
\end{thm}

The unconditional distance bound here refers to the
spacing argument itself. Assumptions used in selecting
a short interval in Section~\ref{sec:intervals} remain
in force. Neither distance is asserted to be of the
order of the reciprocal frequency. A separate ingredient of
the proof is a simultaneous approximation bound. For
every sufficiently large real $b_0$, with $B=\log b_0$,
some prime $p\ll B^2$ satisfies
$|1-p^{\ii b_0}|\gg1/B$. See Section~\ref{sec:return}.

\begin{proof}[Deduction of Theorem~\ref{thm:two}]
The choice \eqref{eq:first} satisfies \eqref{eq:fine}.
Use Theorem~\ref{thm:counts} and \eqref{eq:choose} with
$e=-1$ and the roots $r=\pm1$. Put $B=r$.
For $d=1,t=0$ and $d=2,t=-r$, \eqref{eq:horizontal}
gives $-1/4$ and $-1/2$ respectively. For the starting
point it gives zero. The other conclusions follow from
\eqref{eq:neighbour} and Theorem~\ref{thm:distance}.
\end{proof}

\section{Choosing a phase for a small value}\label{sec:phase}

Take $k\ge2$, $e=-1$ and $r=h_k>0$.
Conjugation gives $J_{-r}(y)=J_r(-y)$ and $y_{-r}=-y_r$.
In \eqref{eq:marks} the two centres thus give phases
which travel in opposite directions as $T$ increases.
Write $v=\sqrt T$ in this section. For ordinary small
values the angular spread around either centre is
$O_{\PP}(T/\sqrt N)=o_{\PP}(1)$. This makes the
following two ways of sampling quite different.

\begin{thm}[Moving centres]\label{thm:moving}
One has $dy_r/dv\to-r/2$. Throughout the relative range,
without \eqref{eq:phase}, the set of possible weak
limits of $F(w)/|F(w)|$ along subsequences of parameters
is
\begin{equation}\label{eq:phaseweak}
       \left\{\tfrac12(\delta_{\e^{\ii\theta}}+
                   \delta_{\e^{-\ii\theta}}):0\le\theta\le\pi\right\}.
\end{equation}
Here one may choose the thresholds freely. If first
$v$ is drawn uniformly in $[V,2V]$, $V\to\infty$, and
then one samples a counted index at this threshold, the
limiting phase is uniform on the circle. In height
require \eqref{eq:fine} throughout this interval of $v$.

For any finite list of distinct orders $k\ge2$, use
the same $v$ and choose the indices independently
given $v$ with the specified counting laws. The limiting
phases are then independent and uniform. This remains
true with $v$ uniform on the integers in $[V,2V]$.
\end{thm}

In the sampling with independent indices we use the
product of the normalized counting laws at each $v$.
This distinction applies also to the random model.
Weighting thresholds by the numbers of points they produce
would define a different experiment.

\subsection{The effect of a prescribed phase}

Now impose \eqref{eq:phase} with a fixed $0<\phi<\pi$.
Reflection gives the case of negative $\phi$, while
for $\phi=0$ or $\pi$ the two frequencies are equivalent
by \eqref{eq:equivphi}. To compare the other phases,
move the threshold until $y_r$ passes through $n\pi$
for a negative integer $n$. Put
\begin{equation}\label{eq:cross}
     c=y_r-n\pi,\qquad
     \delta_n=\begin{cases}\phi& n\text{ even},\\
                             \phi-\pi& n\text{ odd},\end{cases}
               \qquad \Lambda=\beta N/T^2 .
\end{equation}
For $|c|$ small, $n\pi+\delta_n$ is the unique nearest
point of $\phi+2\pi\Z$ to $y_r$.
Reflecting the second branch gives the competing lift
$n\pi-\delta_n$. Write
\[
    \Delta=J_r(n\pi+\delta_n)-J_r(n\pi-\delta_n).
\]
The two distances are equal at $c=0$.
A quadratic approximation to the cost about its minimum
predicts equal weights there.

\begin{thm}[Phase transition]\label{thm:phase}
There is a small fixed $c_4>0$ such that for every
sufficiently negative $n$, in $|c|\le c_4$ there
is exactly one threshold $T_*$ with $\Delta=0$.
In the relative range
\begin{equation}\label{eq:odds}
      \rho_r^\phi/\rho_{-r}^\phi\sim \exp(-\Delta).
\end{equation}
At $c=0$ one has
\begin{equation}\label{eq:cubic}
      \Delta=\big(\tfrac38 r\delta_n^3+o(1)\big)
                       \Lambda/T^{3/2}.
\end{equation}
Consequently the two weights at equal distances are
asymptotically equal if $s<5/7$. If $s\ge5/7$,
the proportion on branch $r$ tends to zero for even
$n$ and to one for odd $n$.

Write $c_*,\Lambda_*$ for $c,\Lambda$ at $T_*$.
Then
\begin{equation}\label{eq:shift}
 c_*=\left(\frac{3r\delta_n^2}{16}+o(1)\right)T_*^{-3/2}.
\end{equation}
If $2\delta_n\Lambda_*(c-c_*)\to x\in\R$ as
$n\to-\infty$, the proportion on branch $r$ tends to
$(1+\exp(-x))^{-1}$.
\end{thm}

Indeed $\Lambda/T^{3/2}=\beta\alpha^{-7/2}
 D^{(7s-5)/2}R^6$, which diverges already at $5/7$.
The last assertion uses the exact centre defined by
equality of the costs. Using the leading approximation
\eqref{eq:shift} in its place would require an error
estimate on the scale $\Lambda_*^{-1}$.

\section{A threshold evaluated at the zero}\label{sec:adaptive}

The fixed threshold in \eqref{eq:tails} makes the left
edge special. The points lie very close to it. What
happens if the test at each zero uses the real part
of that zero? For example we could impose
\[
      \log|\zeta(w)|\le
           -\frac{D^{1-\Re w}}{(\log D)^2}
\]
throughout a fixed strip. To count such points one
can tolerate larger errors in locating the zero.
Both the frequency and the geometry change.

\subsection{Counts on intervals}

Fix a compact interval $\cI_0=[s_0,s_1]\subset(1/2,1)$
of positive length. Use the height conditions in
Section~\ref{sec:settings} at $s_0$, including the
conditions for the sections. In the random model
use the same unit height convention as before.
Keep the common parameters $D,R,N$, but for
$\sigma\in \cI_0$ set
\begin{equation}\label{eq:scaleprofile}
 D_\sigma=d_D(\sigma)D,\qquad
      0<d_-\le d_D(\sigma)\le d_+,\qquad
                     |d_D'(\sigma)|\le d_+ .
\end{equation}
Allow any positive $C^1$ function satisfying these
bounds. The subscript $\sigma$ on any local quantity
now means that we use $s=\sigma$, $D=D_\sigma$ in
its definition, in particular
\[
    R_\sigma=\log D_\sigma,\quad N_\sigma=D_\sigma/R_\sigma,
    \quad q_\sigma=\alpha D_\sigma^{-\sigma},\quad
    T_\sigma=\alpha D_\sigma^{1-\sigma}/R_\sigma^2 .
\]
The argument $a$ of the cost is always zero here.
Take an interval $I\subset \cI_0$, possibly moving, with
$|I|\ge c_I/N$ for a fixed $c_I>0$.

Count as before with $\sigma=\Re w\in I$ and
\begin{equation}\label{eq:adaptive}
 F^{(k)}(w)=0,\qquad F(w)\ne0,\qquad
                              e\log|F(w)|\ge T_\sigma .
\end{equation}
Optionally impose one of the following conditions,
where $\lambda$ stays in a compact subset of $(0,\infty)$,
and $\phi$ is arbitrary as in \eqref{eq:phase},
\begin{align}
   |F(w)\exp(-eT_\sigma-\ii\phi)-1|
        &\le\lambda q_\sigma ,\label{eq:mobiledisc}\\
   \dist(\arg F(w)-\phi,2\pi\Z)
        &\le\lambda q_\sigma .\label{eq:mobilearc}
\end{align}
Use the label \eqref{eq:label} with $\ell_\sigma$.
Write $\rho_r(I)$ for the frequency on branch $r$
and $\rho_r^\phi(I)$ for that with either phase test.

Define
\[
 J^*_{r,\sigma}=J_{r,\sigma}(y_{r,\sigma}),\qquad
                 K_\sigma=K(\sigma),\quad
                 \beta_\sigma=\beta(\sigma).
\]
With $I_\sigma(A)$ denoting \eqref{eq:IA} at $\beta_\sigma$,
the densities to be integrated are
\begin{align}
 f_r(\sigma)
   &=\frac{\sqrt{N_\sigma}\exp(-J^*_{r,\sigma})}
        {(2\pi)^{3/2}\beta_\sigma^{3/2}\sqrt{\det K_\sigma}},
                                              \label{eq:fr}\\
 f_r^\phi(\sigma)
   &=\frac{I_\sigma(\lambda R_\sigma)}
               {(2\pi)^2\sqrt{\det K_\sigma}}
       \sum_{y\in\cL_{r,\sigma}}\exp(-J_{r,\sigma}(y)).
                                              \label{eq:fphi}
\end{align}
These are the right sides of \eqref{eq:equiv} and
\eqref{eq:equivphi} multiplied by $\beta_\sigma D_\sigma$.
The factor removes the integration in depth from
the fixed edge.

\begin{thm}[Moving threshold]\label{thm:adaptive}
In height for $D=o(L)$, and in the random model for
all $D\to\infty$, uniformly in the above choices,
\begin{equation}\label{eq:integrated}
  \rho_r(I)\sim\int_I f_r(\sigma)\dd\sigma,\qquad
  \rho_r^\phi(I)\sim\int_I f_r^\phi(\sigma)\dd\sigma.
\end{equation}
All endpoint conventions give the same equivalents.
For each fixed $\epsilon>0$ there is $\kappa>0$ such
that both ratios in height are within $\epsilon$ of
one for $D\le\kappa L$ and sufficiently large $D,Y$.
In these ranges the selection in \eqref{eq:choose}
holds, with the equal split for small values without
a phase test in the ranges of the equivalents.
One may restrict both counts to simple zeros.
\end{thm}

\subsection{Choosing the distribution of the real parts}

It is possible to compensate for the variation of
the cost with $\sigma$ directly in the threshold.
Fix $c>0$, a positive $C^1$ function $G$ on $\cI_0$
and one of the surviving branches $r$ in
\eqref{eq:choose}. Determine $d_D$ by
\begin{equation}\label{eq:prescribe}
        f_r(\sigma)=G(\sigma)\sqrt N\exp(-cN)
                                   \qquad(\sigma\in \cI_0).
\end{equation}
In this equation $f_r$ is computed from \eqref{eq:fr},
so only the random model is used in choosing the
threshold, even for $\zeta$. In the case of two
surviving branches the two equations are identical.

\begin{thm}[Prescribed density]\label{thm:prescribe}
For large $D$, \eqref{eq:prescribe} has a unique
solution near $d_D(\sigma)=c/C(\sigma)$, with convergence
to this function in $C^1(\cI_0)$. In the ranges of
the equivalents in Theorem~\ref{thm:adaptive}, the
frequency without a phase test on each surviving
branch satisfies
\begin{equation}\label{eq:profilecount}
             \rho_r(I)\sim\sqrt N\e^{-cN}\int_I G(\sigma)\dd\sigma.
\end{equation}
In particular for $G=1$ on $\cI_0$ the limiting
distribution of the real part is uniform.

For small values and $k\ge2$ the limiting phase on
$\cI_0$ without a phase test is uniform and independent
of the limiting real part. For either phase test
one has uniformly in $\phi$ on each surviving branch
\begin{align}
 \rho_r^\phi(\cI_0)
    &\sim\frac{\lambda}{\pi}\sqrt N\e^{-cN}
                         \int_{\cI_0}G(\sigma)q_\sigma\dd\sigma
                                                  \label{eq:arc1}\\
    &\sim\frac{\lambda}{\pi R}\sqrt N\e^{-cN}
                               G(s_0)q_{s_0}.     \label{eq:arc2}
\end{align}
The conditional law of $R(\sigma-s_0)$ then tends to
the exponential law of mean one. The two surviving
branches give equal limiting fractions also under
either phase test.
\end{thm}

For example, set $G=1$ and count the small values at
zeros of $\zeta''$ on $\cI_0$. The two branches together
give frequency asymptotic to $2|\cI_0|\sqrt N\e^{-cN}$.
Of these points a proportion asymptotic to
$\lambda q_{s_0}/(\pi R|\cI_0|)$ pass the arc test.
The factor $1/R$ arises because the arc itself narrows
exponentially in $R(\sigma-s_0)$. No averaging over
the choice of the threshold is needed.

\section{Which part of a strip contributes?}\label{sec:bands}

First keep $d_D=1$. By \eqref{eq:fr} the leading
cost per unit of $N$ at $\sigma$ is $C(\sigma)$.
A larger cost makes a zero less frequent. We give
a rule that also resolves equal costs at the ends.

\begin{thm}[Maximum of the cost]\label{thm:peak}
The function $C(s)$ of Section~\ref{sec:constants}
has just one stationary point $s_*$ in $(1/2,1)$.
It is strictly increasing up to $s_*$ and strictly
decreasing afterwards, with $C''(s_*)<0$. One has
\[
                         0.59<s_*<0.65 .
\]
Write $P_*(x)=\beta(x-b_*)$ and define
\begin{equation}\label{eq:B}
 B(s)=-\beta b_*-\int_\R x\e^{-x}
                         f_0(\e^{sx}|P_*(x)|)\dd x .
\end{equation}
Then $(-B/C)'(s)>0$ throughout $(1/2,1)$.
\end{thm}

The first correction $B$ is the flat correction
of \cite[Section~22]{PoulyExtreme} for a pair.
The maximum here concerns variation in the abscissa
at fixed $D$. The comparison of two types of cluster
in that paper involves another difference of costs.
Section~\ref{sec:enclosure} gives a more precise
location of $s_*$, about $0.61077227$.

\begin{thm}[Endpoint rule]\label{thm:edges}
Let $d_D=1$ and take either count of
Theorem~\ref{thm:adaptive} on a fixed interval $[a,b]$
of positive length, on one branch. Write $f$ for
the corresponding density \eqref{eq:fr} or
\eqref{eq:fphi}. Choose $v=a$ if $C(a)<C(b)$
and $v=b$ otherwise. In the ranges of the equivalents
the frequency is asymptotic to
\[
                          \frac{f(v)}{N|C'(v)|}.
\]
The law of $N|C'(v)|\,|\sigma-v|$ tends to the
exponential law of mean one. Concentration at this
same endpoint holds also for $D\le\kappa L$ with
$\kappa$ sufficiently small.
\end{thm}

Thus at equal leading costs it is the right edge
that contributes. Section~\ref{sec:window} locates
an interval of width of order $1/N$ for the right
endpoint in which both edges contribute. It also
describes the distribution in a window of width
of order $1/\sqrt N$ about the maximum of the
finite cost. The centre of each window has a
correction of order $1/R$, much larger than its width.

\subsection{Which neighbours also pass the test?}

Now allow all of \eqref{eq:scaleprofile}. Consider
a point of \eqref{eq:adaptive}, with or without
a phase test, on a surviving branch. The local
picture \eqref{eq:model}--\eqref{eq:neighbour}
will still apply. For a neighbour $w_t$ ask only
for the modulus test
\begin{equation}\label{eq:pass}
      F(w_t)\ne0,\qquad e\log|F(w_t)|\ge T_{\Re w_t}.
\end{equation}
Use the same function $d_D$ at every order. Extend
it linearly at the two ends of $\cI_0$ over sufficiently
small fixed margins for this test. We do not require
the neighbour to be in $I$ or to pass a phase test.

\begin{thm}[Orders and separation]\label{thm:orders}
In the ranges of Theorem~\ref{thm:adaptive}, including
$D\le\kappa L$ for sufficiently small $\kappa$, the
following hold.
\begin{enumerate}
\item Theorem~\ref{thm:geometry} up to and including
\eqref{eq:neighbour} holds in units $\ell_\sigma$.
For $e=-1$, \eqref{eq:horizontal} holds with its
left side replaced by $R_\sigma T_\sigma(\Re w_t-\sigma)$.
\item On a surviving branch $r$, with probability
tending to one, for each fixed list of orders $d$
and $t\in\cR_d$ other than $(d,t)=(k,r)$,
the rule for \eqref{eq:pass} is
\begin{equation}\label{eq:crossorder}
  \begin{array}{c|c}
      e &\text{necessary and sufficient condition}\\ \hline
      1 & t<r\\
     -1 & (t-r)(2t+5r)+4(d-k)>0 .
  \end{array}
\end{equation}
Consequently every fixed higher order has a neighbour
passing the test. No other local zero of the same or
a lower order passes it.
\item For a uniform index of the entire count for
one sign, the spacing assertion of
Theorem~\ref{thm:distance} holds with
\[
      \min\{(D^{s_0} R^2)^{1/(2+2s_0)}, R D^{(1-s_1)/2}\}
\]
in place of $\cD(s,D)$. When $e=1$ or $k=1$ one may
omit the second term without a phase test or replace
it by $D^{1-s_1}/R^2$ with one. The same improvement
under RH applies.
\end{enumerate}
\end{thm}

For instance, for $k=2,e=-1,r=1$ the other zero of
order two has a value of asymptotically the same
modulus. It fails \eqref{eq:pass}. The threshold
there for the negative logarithm has increased by
$1/2+o_{\PP}(1)$. At order three the root $\sqrt3$
passes, while $0$ and $-\sqrt3$ fail. For the last
root the sign to check is that of $5-3\sqrt3$.

\section{Earlier estimates and route to the proofs}\label{sec:prior}

\subsection{Critical values and higher derivatives}

Gonek and Montgomery \cite{GonMont} studied the extreme
values of $\zeta$ at zeros of $\zeta'$ to the right
of one. In the critical strip, for each $1/2<\sigma_1<1$
and $\eps>0$, Chorge \cite[Theorems~2 and 4]{Chorge}
gives, for either sign, infinitely many critical points
$\sigma+\ii t$ with $\sigma_1<\sigma<1$ and
\[
   \pm\log|\zeta(\sigma+\ii t)|
            \gg_{\sigma_1,\eps}
             \frac{(\log t)^{1-\sigma}}
                  {(\log\log t)^{5-3\sigma+\eps}} .
\]
For a fixed limiting abscissa $s$ between $\sigma_1$
and one, \cite[Theorem~4.4]{PoulyExtreme} obtains
the power two in the denominator and counts the points
at the leading exponential rate, including an accuracy
of order $q$ for the phase. This is the $k=1$ case of
the rate in \eqref{eq:many}. For $k=1$ we evaluate the
frequency up to relative error $o(1)$ in \eqref{eq:fine}
and give an additive error $O(R)$ in its logarithm in
\eqref{eq:wide}. The asymmetry between the two tails
already has a nonzero term for this order, calculated
in Section~\ref{sec:selection}.

For $k\ge2$, several slopes can make $F^{(k)}$ vanish
even after fixing the full logarithm of the value.
Karabulut and Y{\i}ld{\i}r{\i}m \cite{KarYil}
study averages of $\zeta^{(j)}$ and of the factor in
the functional equation at the nontrivial zeros of
$\zeta^{(k)}$. For results
on the positions of zeros of higher derivatives see
Das and Pujahari \cite[Theorem~1]{DasPuj}, who bound
sums of horizontal distances from the critical line
on short intervals. Nakamura
\cite[Theorem~1.1 and Corollary~1.2]{Nakamura} gives
linear lower bounds in fixed strips for zeros of
differential polynomials under hybrid universality.
Nagoshi \cite[Theorem~9]{Nagoshi} gives simultaneous
conclusions on simple points of $\zeta$ and its
derivatives in discs, for fixed targets. Here the
derivative vanishes at the point where the value
is tested. We let the modulus of the value grow or
decay and may impose a shrinking relative error.

Under RH, \cite[Theorems~1 and 3]{Chorge} bounds
both signs of $\log|\zeta|$ at critical points in
a compact part of $1/2<\sigma<1$ by a constant
times $(\log t)^{2-2\sigma}/\log\log t$.
Section~\ref{sec:point} gains a factor $1/\log\log t$
for any fixed order and controls the complex logarithm.
Section~\ref{sec:gap} gains more factors in the presence
of several nearby zeros and relates the required radius
to a problem on polynomials of degree $\lceil m/k\rceil+1$
when $m$ zeros are specified. The powers of $\log t$ in
these upper bounds and in \eqref{eq:many} still differ.
All claims using RH retain that hypothesis. For context
on recent work on RH see the announcement by
Alp\"oge \cite{AlpogeRH} and the statements for
Dedekind zeta functions in OpenAI
\cite[Theorem~1.1]{OADedekind} and Liu
\cite[Theorem~1.1]{LiuDedekind}, taking the field
to be $\Q$.

\subsection{From a large logarithm to a zero count}

For the distribution of a large projection of the
logarithm on a vertical line see Lamzouri
\cite[Theorem~1.1 and Remark~1]{Lam}. The circular
integral for constant polynomials in \eqref{eq:functional}
is related to his rate constant by a change of variable.
Lamzouri, Lester and Radziwi\l\l\
\cite[Theorems~1.1 and 2.1]{LamLR} compare distributions
in height and on a random Euler product. For the
derivative itself, Najnudel and Wei
\cite[Theorem~1.3 and Proposition~1.5]{NajWei} compare
moments of $|\zeta'|$ at fixed real part with those
of the derivative of the random product. Their
comparison for powers $2u$ holds for $0<\Re u<2$,
and for $\Re u>0$ under the Lindel\"of hypothesis.
They also prove a Gaussian limit for the logarithmic
derivative of the product as the real part decreases
to $1/2$, under a tilt by a fixed positive power of
the modulus of the product. Our tilt grows with the
threshold at real parts bounded away from $1/2$.
We choose its mean on the constraint and need to
locate a zero on the scale $D^{-1}$ while prescribing
the value.

The point of departure for this calculation is
\cite[Sections~7--11 and 35--44]{PoulyExtreme}.
The shift $(\partial+R)$ replaces the multiplier
$-\log p$ by $\log(D/p)$ for a prime $p$, keeping the
coordinates of the Taylor data distinct after taking
limits. For the first derivative the constraint
$g'=0$ gives two prescribed coordinates, $g$ and
$(\partial+R)g=Rg$. For higher derivatives the
second of these coordinates changes with the remaining
ones. Freezing them at approximate means before evaluating
the cost could change a frequency by a large factor.

Here is the order of the argument after the pointwise
bounds.
\begin{enumerate}
\item Sections~\ref{sec:cells}--\ref{sec:roots} reduce
the equation to one of finitely many simple equations
in $g'$. The norm of the derivative of each equation
controls the area that represents one zero.
\item Sections~\ref{sec:tilt}--\ref{sec:cost} solve
\eqref{eq:system}. An exponential change of measure
gives a density close to Gaussian. Tangency cancels
the linear term in the exponent when the free
coordinates are integrated out.
\item Sections~\ref{sec:selection}--\ref{sec:moving}
compute the costs to the orders needed for selection
and for competition between two phases. The exact
costs are kept in the relative estimates.
\item Sections~\ref{sec:area}--\ref{sec:integral}
evaluate the counts on the random product.
Sections~\ref{sec:heights}--\ref{sec:fraction} pass to
height. The relative comparison uses a positive kernel.
The same method with a thicker set gives the two
logarithmic bounds.
\item Sections~\ref{sec:track}--\ref{sec:window} study
the threshold evaluated at the zero itself. The first
step makes a displacement of the zero cancel a change
in the value. The preference between two real parts
will turn on an inequality for the variational problem
\eqref{eq:functional}.
\item Sections~\ref{sec:geometry}--\ref{sec:distance}
locate the neighbouring zeros and prove separation.
The first step resolves distances much smaller than
one. In Section~\ref{sec:inverse} the nearby positions
themselves become data for estimating the logarithm.
The last steps use the phases of primes to exclude
a return over a much longer interval. In particular
Sections~\ref{sec:frullani}--\ref{sec:return} give
a simultaneous approximation bound independent
of the counting problem.
Section~\ref{sec:enclosure} is an optional numerical
refinement of the maximum in Theorem~\ref{thm:peak}.
\end{enumerate}

\section{A pointwise bound under RH}\label{sec:point}

This section and the next are independent of averaging.
Let $J_0$ be a compact subinterval of $(1/2,1)$.
Here alone and in Section~\ref{sec:gap} use the scales
\[
 w=\sigma+\ii t,\qquad \sigma\in J_0,\quad
 X=(\log t)^2,\quad R=\log X,\quad H=X^{1-\sigma}/R
\]
as $t\to\infty$. Write $g=\log\zeta$ on the branch from
the right and $X_j=(\partial+R)^jg$. The point of the
shift is that it acts on a function bounded on a disc
of fixed radius, even though the bound for $g$ itself
changes rapidly with the abscissa.

\begin{thm}\label{thm:point}
Assume RH. For each fixed integer $k\ge1$,
\begin{equation}\label{eq:nearzero}
 |\log\zeta(w)|\ll_{J_0,k}
       \frac{(\log t)^{2-2\sigma}}{(\log\log t)^2}
        +\frac{|\zeta^{(k)}(w)/\zeta(w)|^{1/k}}{\log\log t}.
\end{equation}
In particular only the first term is needed at any
zero of $\zeta^{(k)}$.
\end{thm}

\subsection{A complex bound on a disc}

We give the input for the shift, including the dependence
on the real part. For the use of smoothing in this
problem see \cite[Lemma~4 and its proof]{Chorge}.
Under RH, uniformly for $v$ with $|\Im v-t|\le2$
and $\Re v$ in a slightly larger compact subinterval
of $(1/2,1)$, we have
\begin{equation}\label{eq:gclassic}
                         |g(v)|\ll X^{1-\Re v}/R.
\end{equation}

Here are details of the contour estimates, also useful
in Section~\ref{sec:distance}. There are
$O(\log(2+|b_0|))$ nontrivial zeros of $\zeta$ with
ordinate within one of $b_0$. For $|b_0|$ large this
follows by Jensen on a disc centred at $2+\ii b_0$,
where $|\zeta|$ is bounded below by the Euler product.
On a disc of radius seven about the same point, $\zeta$
has polynomial growth by Euler--Maclaurin summation.
Thus even the number in radius six has this bound.
To see the bound for the logarithmic derivative on
horizontal segments, take a radius between five and
six avoiding zeros. Divide out the Blaschke factors
of the zeros inside, using the disc of this radius.
The log modulus of the quotient is bounded above by
$O(\log |b_0|)$ by the maximum principle and bounded
below at the centre. The derivative of its logarithm
on the concentric disc of radius four is $O(\log|b_0|)$
by the real-part bound for analytic functions and
Cauchy's inequality. Each removed factor contributes
$1/(v-\rho)+O(1)$ there. It follows that horizontal
lines can be chosen at arbitrarily large positive
and negative heights $b$ with
\[
   |\zeta'/\zeta|\ll \log^2 |b|\quad
                (-1\le \Re v\le4,\ \Im v=b).
\]
Indeed in each distant interval of length one remove
intervals of radius a sufficiently small constant
times $1/\log|b|$ around the zero ordinates.
On the line $\Re v=-1$ the functional equation and
Stirling's formula give $O(\log(2+|\Im v|))$.

Write $\Lambda_0(n)$ for the von Mangoldt function.
For $1/2+\epsilon_1\le\Re v\le2$ with fixed
$\epsilon_1>0$ and $|\Im v-t|\le2$, start with the vertical integral of
\[
       -\frac{\zeta'}{\zeta}(v+u)\,
       \frac{(2X)^u-X^u}{u^2\log 2}\,\frac{du}{2\pi\ii}
                        \qquad(\Re u=2).
\]
By Mellin inversion of the positive part of a logarithm
this equals
$\sum_{n\le2X}\Lambda_0(n)n^{-v}w_X(n)$,
where $w_X=1$ up to $X$ and then decreases linearly
in $\log n$ to zero. Move to $\Re(v+u)=-1$ using
the preceding bounds. The residue at $u=0$ gives
$-\zeta'(v)/\zeta(v)$. The pole at one, the nontrivial
zeros and the new line contribute in absolute value
at most a constant times
\[
     X^{1-\Re v}t^{-2}
     + X^{1/2-\Re v}\log t+X^{-1-\Re v}\log t .
\]
Here RH and the local count give
$\sum_\rho|\rho-v|^{-2}\ll_{\epsilon_1}\log t$.
In particular these errors are $O(X^{1-\Re v})$.
On a compact interval below one the same estimate
holds for the weighted prime sum by partial summation
from $\sum_{n\le x}\Lambda_0(n)\ll x$.

Integrate horizontally from $\Re v=2$, where $g$ is
bounded. To the right of a fixed abscissa strictly
between our enlarged interval and one, bound the prime
sum absolutely at that abscissa. The resulting term is
absorbed by the fixed separation. Integrating
$X^{1-\Re v}$ over the rest gives \eqref{eq:gclassic}.

Choose $\delta>0$ small enough in terms of $J_0$.
By \eqref{eq:gclassic} the function
\begin{equation}\label{eq:bounded}
        A(u)=\exp(Ru)g(w+u)
\end{equation}
has modulus $O(H)$ on $|u|\le2\delta$. In particular
\begin{equation}\label{eq:cauchyshift}
       |X_j(w+u)|\ll H\e^{-R\Re u}j!\delta^{-j}
                 \qquad (|u|\le\delta,\ j\ge0).
\end{equation}
For $k=1$, the identity $Rg=X_1-g'$ already proves
\eqref{eq:nearzero}.

\subsection{The highest power of the slope}

\begin{proof}[Proof of Theorem~\ref{thm:point}]
Put $B=|g(w)|+H/R$. Binomial inversion of
\eqref{eq:cauchyshift} gives
$|g^{(j)}(w)|\ll_j R^j B$ for fixed $j\ge1$.
In $\zeta^{(k)}/\zeta$ the term $(g')^k$ has coefficient
one. In a term with $k-d$ factors of $g'$ and $d>0$,
the other factors have total order $d$ and each has
order at least two. Their product is $O_k(R^d B^{d/2})$
since $B\to\infty$. Thus, if
$|g'|>C_k R\sqrt B$ with $C_k$ sufficiently large,
the leading term has modulus at least twice the sum of
the moduli of all other terms. In either case
\[
   |g(w)|\le |X_1(w)|/R+|g'(w)|/R
     \ll H/R+\sqrt B+|\zeta^{(k)}(w)/\zeta(w)|^{1/k}/R .
\]
Absorb the square root using $H/R\to\infty$.
\end{proof}

For comparison, if $g$ takes one value $z$ at $m$
points of $|u|\le c/R$ about $w$ with multiplicities,
$0<c<1$, then
\[
         |z|\ll H(m-1)!\left(\frac{C_1}{R}\right)^{m-1}
\]
with constants independent of $m$. Indeed the divided
differences of order $m-1$ of $A$ and $z\e^{Ru}$
agree on the nodes. The contour formula on $|u|=\delta$
bounds the first by $O(H(2/\delta)^{m-1})$.
The second is $zR^{m-1}/(m-1)!$ times the average
of $\e^{Ru}$ over convex combinations with uniform
simplex weights \cite[(9.3)]{PoulyExtreme}. The real
part of the average is at least $\e^{-c}\cos c$.
This argument requires equality of the logarithms.
For zeros of a higher derivative we need a different
way of using the multiplicities.

\section{The radius of a group of derivative zeros}
\label{sec:gap}

How close must $m$ zeros be to give $m$ savings in
powers of $1/R$? A single quadratic model can already
produce $k$ zeros of the $k$th derivative. The number
of groups of size at most $k$ that are needed to
account for $m$ zeros will determine the radius.
Use the notation of Section~\ref{sec:point} and put
\[
       h=\lceil m/k\rceil,\qquad
       B_j=H/R^j,\qquad L_j=B_j^{1/(j+1)} .
\]
In particular $R L_j=(\log t)^{(2-2\sigma)/(j+1)}$.
Count all zeros with their multiplicities.

\begin{thm}\label{thm:multiple}
Assume RH and fix positive integers $k,m$.
If the disc about $w$ of radius $C_1/R$ contains
at least $m$ zeros of $\zeta^{(k)}$, then
$|\log\zeta(w)|\ll_{J_0,k,m,C_1} B_h$ for each
fixed $C_1>0$.

There exists $c>0$ depending only on $J_0,k,m$ such
that if the disc about $w$ of radius $c/(R L_h)$
contains at least $m$ such zeros, then
\begin{equation}\label{eq:multiple}
  |\log\zeta(w)|\ll_{J_0,k,m} B_m
             =\frac{(\log t)^{2-2\sigma}}{(2\log\log t)^{m+1}},
     \qquad |g^{(j)}(w)|\ll_{J_0,k,m}R^j L_m^j
                       \quad(1\le j\le m).
\end{equation}
If $h=m$, any fixed $c>0$ is allowed with constants
depending also on $c$. The centre need not be a zero.
\end{thm}

The proof uses just the bound $|A|\ll H$ on the
fixed disc in \eqref{eq:bounded}. Thus the conclusions
hold for an analytic logarithm with this bound, using
the zeros of $(\exp g)^{(k)}$ and allowing dependence
on the radius and the implied constant.

\begin{lem}\label{lem:nogap}
Let $P$ be a nonconstant complex polynomial of degree
$d$. No $d$ consecutive Taylor coefficients of $\exp P$
at zero vanish.
\end{lem}

\begin{proof}
Subtract the constant term of $P$. Write $p_j=[v^j]P$
and $c_j=[v^j]\exp P$. The equation
$(\exp P)'=P'\exp P$ gives, for $n\ge0$,
\[
         (n+d)c_{n+d}=\sum_{j=1}^d j p_j c_{n+d-j}.
\]
If $c_{n+1},\ldots,c_{n+d}$ all vanish, this forces
$d p_d c_n=0$. Iteration contradicts $c_0=1$.
\end{proof}

\subsection{Two rescalings with the same degree bound}

Write
\begin{equation}\label{eq:groupseries}
   G(u)=g(w+u/R)=\e^{-u}\sum_{j\ge0} b_j u^j/j!,
   \qquad
   a_i=G^{(i)}(0),\qquad b_j=\sum_{i=0}^j\binom ji a_i .
\end{equation}
Thus $b_j=X_j(w)/R^j$ and
$|b_j|/j!\ll H/(\delta R)^j$ by \eqref{eq:cauchyshift}.
For a holomorphic function $P$ in one variable set
$\mathcal E_k(P)=\e^{-P}(\exp P)^{(k)}$.
If $P_\nu/M_\nu\to P$ locally uniformly with
$M_\nu\to\infty$, then
\[
             M_\nu^{-k}\mathcal E_k(P_\nu)\to(P')^k
\]
locally uniformly. Indeed the only product of $k$
derivatives of $P_\nu$ is $(P_\nu')^k$.

\begin{proof}[Proof of Theorem~\ref{thm:multiple}]
First suppose there are $m$ zeros in $|u|\le C_1$.
We bound all the coefficients $b_j$ with $j<h$.
If $M=\max_{0\le j<h}|b_j|$ is not $O(B_h)$, take
a sequence with $M/B_h\to\infty$. In \eqref{eq:groupseries}
the sum starting at $j=h$ costs $O(B_h)$ on any fixed
disc. On a subsequence $G/M\to\e^{-u}Q(u)$ for a nonzero
polynomial $Q$ of degree at most $h-1$. The resulting
limit $\e^{-ku}(Q'-Q)^k$ of $M^{-k}\mathcal E_k(G)$
has at most $k(h-1)<m$ zeros in the plane. This is
impossible by Rouch\'e on a circle of radius greater
than $C_1$ avoiding the limiting zeros. Thus in fact
$G=O(B_h)$ on each fixed disc, proving the first assertion.

Next suppose there are $m$ zeros in $|u|\le C_1/L_h$.
Put $M_1=\max_{1\le j\le h}|a_j|/L_h^j$. If
$M_1\to\infty$ on some sequence, pass to a subsequence on
which
\[
              (G(v/L_h)-G(0))/M_1
\]
converges to a nonconstant polynomial $P$ of degree
at most $h$. Indeed the terms past degree $h$ before
division are $O(B_h/L_h^{h+1})=O(1)$ on fixed discs,
by the preceding bound and Cauchy's inequality.
Again $(P')^k$ has at most $k(h-1)$ zeros, whereas
the approximating functions after applying $\mathcal E_k$
to $G(v/L_h)-G(0)$ and dividing by $M_1^k$ have
$m$ in $|v|\le C_1$. This proves $M_1\ll1$.
For $h<j\le m$ we already have $|a_j|\ll B_h$.
Consequently
\begin{equation}\label{eq:lambda}
        \lambda=\max_{1\le j\le m}|a_j|^{1/j}
                    \ll L_h,\qquad
        |a_0|\ll B_m+1+\lambda^m .
\end{equation}
For the second inequality use $b_m=O(B_m)$.
This finishes the case $h=m$.

For $h<m$ it remains to prove $\lambda\ll L_m$
for a sufficiently small choice of $C_1=c$.
If this fails for every $c$, take a sequence with
$c\to0$, $t\to\infty$ and $\lambda/L_m\to\infty$.
Use \eqref{eq:lambda} with $C_1=1$. Consider
\[
                P_\lambda(v)=G(v/\lambda)-G(0).
\]
Its first $m$ derivatives at zero are bounded by one
in modulus and at least one has modulus one. For $j\le m$
use $|b_j|\ll B_m+1+\lambda^m$ in \eqref{eq:groupseries}.
For $j>m$ use the original Cauchy bound. Thus the
tail beyond degree $m$, including terms from multiplying
by the exponential, is bounded on each fixed disc by
a constant times
\[
             (B_m+1+\lambda^m)/\lambda^{m+1}
                           +H/(R\lambda)^{m+1}=o(1).
\]
After passage to a subsequence $P_\lambda$ tends to a
nonconstant polynomial $P$ of degree at most $m$.
The derivatives of order $k$ of the exponentials have
at least $m$ zeros in $|v|\le c\lambda/L_h=o(1)$.
Their limit has a zero of order at least $m$ at zero
or is identically zero, by Rouch\'e. Either conclusion
makes the coefficients of $\exp P$ of orders
$k,\ldots,k+m-1$ vanish, contradicting
Lemma~\ref{lem:nogap}. This proves \eqref{eq:multiple}.
\end{proof}

\subsection{The radius measured using the central value}

For $m>h$ the small constant has a geometric
interpretation. For a polynomial
\[
            P(v)=\sum_{j=1}^h A_j v^j/j!-v^{h+1}/(h+1)!
\]
let $r_m(P)$ be the $m$th smallest modulus of a zero of
$\mathcal E_k(P)$, a polynomial of degree $kh\ge m$.
Put $r_{k,m}=\inf_{A\in\C^h}r_m(P)$.

\begin{prop}\label{prop:radius}
For $m>h$ the infimum is attained and positive.
Let $Z=|g(w)|$ and suppose $Z/B_{h+1}\to\infty$.
Under the analytic bound on \eqref{eq:bounded}, if
$\rho_m$ is the $m$th smallest distance from $w$ to a
zero of $(\exp g)^{(k)}$ in the fixed disc, or infinity
if there are fewer, then
\begin{equation}\label{eq:centralradius}
       \liminf R Z^{1/(h+1)}\rho_m\ge r_{k,m}.
\end{equation}
For any such $Z=O(B_h)$ there are analytic logarithms
obeying the bound for which the rescaled distance tends
to $r_{k,m}$.
\end{prop}

\begin{proof}
The function $r_m(P)$ is continuous by continuity
of polynomial roots with multiplicities. If
$M=\max|A_j|\to\infty$, a subsequential limit of $P/M$
is nonconstant of degree at most $h$. The argument
with the $k$th power of its derivative gives
$r_m(P)\to\infty$. Thus a minimum is attained.
A zero minimum would contradict Lemma~\ref{lem:nogap}
since $m\ge h+1$.

For the inequality work along a sequence on which
$R L'\rho_m$ stays bounded, with $L'=Z^{1/(h+1)}$.
Write $M=\max_{1\le j\le h}|a_j|/(L')^j$.
In \eqref{eq:groupseries} we have
$|b_j|\ll Z+M(L')^h$ for $j\le h$ and the remaining
sum is $O(B_{h+1})=o(Z)$ on each fixed disc in $u$.
Thus the tail past degree $h$ of $G(v/L')-G(0)$
is $O(1+M/L')$ on fixed discs in $v$. If $M$ were
unbounded, division along a subsequence with
$M\to\infty$ would give the same degree contradiction.
Hence $M\ll1$.

Extract $a_0/Z\to\e^{\ii\alpha_0}$. Since
$b_{h+1}=o(Z)$ and $a_j=o(Z)$ for $1\le j\le h$,
we have $a_{h+1}/Z\to-\e^{\ii\alpha_0}$.
The tail past degree $h+1$ is now $O(1/L')$.
Rotating $v$ by $-\alpha_0/(h+1)$ and extracting
again gives a limit polynomial $P$ of the prescribed
form. The zeros pass to the limit in any slightly
enlarged disc whose boundary is free of limiting
zeros. This proves \eqref{eq:centralradius}.

For attainment take a minimizing $P$ and set
$a_0=Z$, $a_j=A_j(L')^j$ for $1\le j\le h$.
Use \eqref{eq:groupseries} with $b_j$ computed from
these data up to $h$ and zero thereafter.
The bound on $A$ holds since $ZR^h\ll H$.
Now $G(v/L')-G(0)\to P(v)$ and the same argument
with circles on both sides of $r_{k,m}$ proves
the asserted limit.
\end{proof}

For $2\le m\le k$, $h=1$, the zeros are the Hermite
roots $\xi_1<\cdots<\xi_k$ translated and reflected.
The least radius about an arbitrary centre covering
$m$ of them is
\[
             r_{k,m}=\tfrac12
                  \min_{1\le j\le k-m+1}(\xi_{j+m-1}-\xi_j).
\]
For example $r_{2,2}=1$ and $r_{3,2}=\sqrt3/2$.
More generally taking $Z=B_h$ in the construction shows
why for $m>h$ a sufficiently large constant in the
radius $c/(R L_h)$ can preclude a bound by $B_m$.
This example makes no existence assertion about groups
of zeta zeros or derivative zeros.

\section{A logarithm with controlled derivatives}\label{sec:cells}

We return to the counting problem and use
\eqref{eq:scales} from now on. Fix any finite number
of derivatives needed in the argument. The following
input makes it possible to work with logarithms even
in a count of very small values.

Consider the translate $w\mapsto F(w+\ii t)$ on a
rectangle of bounded height with fixed margins.
For height averages take $t$ uniform on
$[U-C_2,U+Y+C_2]$, writing $\PPt,\EEt$ for probability
and expectation. We can enlarge by any fixed $C_2$.
In \eqref{eq:torus} we may use stationarity instead.
Use absolute convergence to put the right boundary
of the region of interest at a fixed large $\sigma_1$.
We make the rectangle large enough for the discs
below and give it a small fixed margin to the left of
$s$, still to the right of $1/2$.
At the translated centre let
\[
        \theta_p=f(p)p^{-\ii t}\quad\text{in height},
   \qquad \theta_p=\omega_p p^{-\ii t}
                 \quad\text{in the random model}.
\]
For $\zeta$ set $f(p)=1$. Suppress the translation in
the argument of $g$ and put
\begin{equation}\label{eq:short}
         j_Z(w)=\alpha\sum_{p^d\le Z}
                          \frac{\theta_p^d}{d p^{dw}} .
\end{equation}

\begin{lem}\label{lem:cells}
Take arbitrary fixed $A_1,B_1>0$ and $0<\epsilon_1<1$.
Outside a set of translations or outcomes of probability
$O(\e^{-A_1 N})$ there is a holomorphic logarithm $g$
on the required rectangle, normalized from the right,
with $\sup|g|\ll N$. For some fixed $B_2$ we have,
on a slightly smaller rectangle and also after the
specified differentiations,
\begin{equation}\label{eq:precision}
                  g=j_{D^{B_2}}+O(D^{-B_1}).
\end{equation}
There are constants $C_3,C_4$ such that for all the
specified orders $i$,
\begin{align}
      |X_i(w)|&\le C_3 H &&(\Re w\ge s-1/R),\label{eq:good}\\
      |X_i(w)|&\le\epsilon_1 H &&(\Re w\ge s+C_4/R).
                                                       \label{eq:far}
\end{align}
These assertions hold in the random model and in
height for $D=o(L)$. For \eqref{eq:wide} they hold for
the given finite selection of conditions on reducing
$\kappa$ if necessary.

The number of indices of zeros of $F^{(k)}$ in a cell
of bounded height to the right of $s-1/R$ has bounded
second moment before any exclusions. On the indicated
good rectangles it is $O(N)$.
\end{lem}

\begin{proof}
For the logarithm we specify the inputs from
\cite[Sections~35--36 and 39.3]{PoulyExtreme}.
For some fixed $0<\delta<1/2$, $\delta_1>0$ and
$X_0=Y^\delta$, one needs one of
\begin{align}
 \EEt\sup |F(w+\ii t)-P_{X_0}(w+\ii t)|^2
                         &\ll Y^{-\delta_1},\label{eq:direct}\\
 \EEt\sup |g(w)-j_{X_0}(w)|^2
                         &\ll Y^{-\delta_1},\label{eq:logarithm}
\end{align}
on a fixed rectangle with a margin. Here $P_{X_0}$
is the section in \eqref{eq:section} with cutoff $X_0$.
In \eqref{eq:logarithm} a holomorphic logarithm on
that rectangle is part of the input.

For clarity, for \eqref{eq:section} take
$\delta<\min(\eps,1/2)$. For $\sigma\ge s_0$ with
$s_0<s$ sufficiently close to $s$, the mean square
of the omitted terms with the supremum is
\[
     \ll_{\epsilon_2} X_0^{1-2s_0+\epsilon_2}
                     +Y^{-1}X^{2-2s_0+\epsilon_2}.
\]
Use the area submean inequality on a larger rectangle
with left edge $s_0$, $d_\alpha(n)\ll_{\alpha,\epsilon_2}
n^{\epsilon_2}$ with a smaller exponent, and
\begin{equation}\label{eq:mean}
  \EEt\left|\sum b_j j^{-\ii t}\right|^2
              \ll \sum (1+j/Y)|b_j|^2 .
\end{equation}
Indeed one can majorize the interval measure by a
constant times a translated squared sinc function
of integral one at scale $Y$. Only pairs with
$|\log(j/l)|\ll 1/Y$ occur after integration, giving
the bound by $2|b_j b_l|\le |b_j|^2+|b_l|^2$.
The restrictions on $X,Y$ give the power saving.
For $\zeta$ with $U=Y$, Euler--Maclaurin with
$X=\lfloor U^{1+\epsilon_3}\rfloor$ approximates it by
the section with a power saving. The integral term
is $O(X^{1-\sigma}/U)$ and the remainder at order
$2j$ is $O_j(X^{1-\sigma}(C_5 U/X)^{2j})$.
Take $\epsilon_3>0$ small, then $j$ large, and use
the same truncation. For \eqref{eq:cut} we have
\eqref{eq:logarithm} with zero error.

In the other intervals \cite[Section~35.2]{PoulyExtreme}
gives \eqref{eq:direct} in cases (a), (b) and (d)
and \eqref{eq:logarithm} in case (c) of
Section~\ref{sec:intervals}. The underlying estimates
are \cite[(36.1)--(36.3) and Section~37]{PoulyMax}.
In case (a), the mean square bound there uses
\cite[Theorem~3]{BouWatt}, with
$(\nu+\epsilon_2)/(2\nu(1-s)+\eps)<1/(2(1-s))$
for sufficiently small $\epsilon_2$. For case (c),
choose $s_0$ so that $B>4(1-s_0)/(2s_0-1)$.
This leaves room for the fixed losses in the contour
estimate for the logarithm. Case (d) uses the fixed
exceptional set from the approximation, before testing
any derivatives.

Here is how the precision follows. In \eqref{eq:direct}
multiply $P_{X_0}$ by the corresponding section of
exponent $-\alpha$. Its product minus one and
$P_{X_0}'-j_{X_0}'P_{X_0}$, with translation understood,
have coefficients zero through $X_0$ by the local
Euler identities. The remaining indices are at most
$X_0^2<Y$ and the coefficients are $O_{\epsilon_2}
(n^{\epsilon_2})$ before the factor $n^{-w-\ii t}$.
By \eqref{eq:mean} the two errors have power savings
in squared supremum on a smaller rectangle. The
section of exponent $-\alpha$ has bounded second
moment there, so outside a power-saving set we can
divide by $P_{X_0}$ at an arbitrarily small fixed
power loss. Integrate its logarithmic derivative
from the right, where absolute convergence gives
a power saving. The ratio of the translated $F$ to
$P_{X_0}$ is close to one with a power saving there
and on the smaller rectangle, by \eqref{eq:direct}
and Markov's inequality. Thus, as also follows from
\eqref{eq:logarithm} in the other case, $g=j_{X_0}$
up to a power saving outside a power-saving set.

For $D=o(L)$ apply \cite[(36.3)--(36.4)]{PoulyExtreme}
with auxiliary parameter $Z_+\asymp D$ there. One may
take $Z_+=D$ directly in that proof, since only
$N+\log D\asymp N$ and $D=o(L)$ are used for this step.
In a dyadic block $P<p\le2P$ beyond $D^{B_2}$, take
the $\lceil C_6 N/\log P\rceil$th power of the first
harmonics in \eqref{eq:mean}. The degree is chosen
so that the length is at most $2P\exp(2C_6 N)\ll Y$
when $P\le X_0$. Prime factorization gives for the
$2l$ norm of the supremum a bound
$O(\sqrt l\,P^{1/2-s_0})$, with $l$ this degree.
On the torus orthogonality removes the length
restriction. Take $C_6$ sufficiently large for the
exceptional probability and $B_2$ sufficiently large
for the precision. More explicitly the norm is at most
$P^{-3\gamma}$ for small fixed $\gamma>0$ and the sum
of the thresholds $P^{-\gamma}$ can be made smaller
than $D^{-B_1}$. Higher powers have an absolutely
summable tail with a power saving. The same method
at degree $\lceil N\rceil$ for the whole short sum
gives norm $O(\sqrt N)$, hence the stated bound for
$\sup |g|$. Cauchy's inequality allows any specified
finite collection of derivatives.

For \eqref{eq:good}--\eqref{eq:far} use
\cite[Lemma~9.1 and Section~39.3]{PoulyExtreme} with
the same $R,q,N,H$ and fixed orders. The torus bound
uses the log moment of $\Re(\omega X_i)/q$ for
fixed $\omega$. It is $O(N)$ and becomes arbitrarily
small compared with $N$ on moving $C_4/R$ to the right
for large fixed $C_4$. The submean inequality for
exponentials of real parts on discs of radius $1/R$
then gives both assertions. In height the same argument
uses positive convex Taylor polynomials of even degree
for the exponential of the short sum, as detailed for
other linear tests in Section~\ref{sec:heights}.
For the extension to \eqref{eq:wide} apply the fixed
inequality observation in Section~\ref{sec:fraction}
to the single bound on the probability of the union
of the failures, after fixing the constants.

Finally take a disc centred at a sufficiently large
fixed real part $\sigma_1$, at the height of the cell.
The term with index two in $F^{(k)}$ has modulus
$\alpha(\log2)^k2^{-\sigma_1}$ and dominates the
remainder uniformly by absolute convergence. This
also holds for \eqref{eq:cut} since on the right its
Dirichlet coefficients are bounded in modulus by
$d_\alpha(j)$. There are no zeros further right.
Fix $\delta_2>0$ with $s-3\delta_2$ still allowed
in the analytic input. Use concentric discs of radii
$\sigma_1-s+\delta_2$ and $\sigma_1-s+2\delta_2$.
For a cell of fixed half-height $b_1$, the squared
distance to a left corner is at most
$(\sigma_1-s+1/R)^2+b_1^2$, smaller than the squared
inner radius for $\sigma_1$ sufficiently large and
then $D$ large. Take the rectangle for the input to
include the outer disc with a fixed margin in both
directions. Its height is still bounded. Jensen's
bound uses $\log^+|F^{(k)}|$ there, controlled by a
constant times $1+\sup |F|$ in \eqref{eq:direct},
or $1+\sup |g|$ in \eqref{eq:logarithm} and on the torus,
by Cauchy's inequality with a margin. The second
moments are bounded by the input and \eqref{eq:mean}
or orthogonality. On good rectangles use $\sup|g|\ll N$.
\end{proof}

In particular, indices lacking a good neighbourhood
of any required fixed height contribute
$O(\exp(-A_1N/2))$ per unit height, by Cauchy--Schwarz.
To see this with continuous translations, enclose
each index for a set of translations of length one
in a cell with the required margins. If none of these
translations is good, integrate the bad-cell counts.
This also works at the endpoints because we enlarged
the interval of translations. In the random model use
stationarity. The right normalization gives the same
$g$ on overlapping good rectangles. We always choose
$A_1$ large enough that these errors are negligible
beside the individual frequencies being evaluated.

\section{Replacing the derivative by an equation in the slope}
\label{sec:roots}

On a good rectangle use the variables in \eqref{eq:X}
at a single point, always taking enough additional
orders in the bounds of Lemma~\ref{lem:cells}. For
$j\ge2$, binomial inversion gives
\begin{equation}\label{eq:b}
 b_j=\ell^j g^{(j)}
   =\eta^{j-2}\left((1-j)(-1)^jz+j(-1)^{j-1}\eta v+
       \sum_{i=2}^j\binom ji(-1)^{j-i}\frac{U_i}{R^{i-1}}\right).
\end{equation}
For example $b_2=-z-2\eta v+U_2/R$.
We have
\begin{equation}\label{eq:bell}
    \ell^k F^{(k)}/F
     =k!\,[t^k]\exp\left(vt+\sum_{j=2}^k b_j t^j/j!\right).
\end{equation}
This is a monic polynomial in $v$ of degree $k$.
Indeed each $b_j$ is affine in $v$, but its weight
in the expansion is $j$. Only the term $v^k$ uses
$k$ factors.

When $b_2\to-z$ and $b_j\to0$ for $j\ge3$,
the limiting polynomial for fixed $z\ne0$ is
$z^{k/2}\He_k(v/\sqrt z)$. Another occurrence of
Hermite polynomials in the study of zeta is the
limit of rescaled Jensen polynomials in Griffin,
Ono, Rolen and Zagier \cite[Theorem~3 and (3)--(5)]{GORZ}.
Their normalization is $H_k(x)=2^{k/2}\He_k(x/\sqrt2)$.
Here the polynomial is in the logarithmic slope at
the point being counted, and we will need the
perturbations of its individual roots.

\begin{lem}\label{lem:compact}
On a good rectangle a zero counted in \eqref{eq:tails}
has $|z|+|v|\ll1$ and $0\le R(\Re w-s)\le C_4$.
On bounded sets of $z,W$ with $e\Re z\ge1/2$ the
roots of \eqref{eq:bell} are simple for large $D$
and are given by holomorphic functions
\begin{equation}\label{eq:branch}
         v=V_r(z,W)=r\sqrt z+O(\eta+1/R),
                             \qquad r\in\cR_k ,
\end{equation}
where the square root is continued from $\sqrt e$.
In this expression and in \eqref{eq:b} one may treat
$\eta$ as a separate parameter $\xi$ near zero.
For $i\ge2$ each derivative in $U_i$ gains a factor
$\xi^{i-2}/R^{i-1}$, with no loss for a fixed number
of $z$ derivatives. For $k=1$ take $V_0=0$.
\end{lem}

\begin{proof}
Binomial inversion of \eqref{eq:good} gives
$|g^{(j)}|\ll_j R^j(T+|g|)$ for each needed $j\ge1$.
As in the proof of Theorem~\ref{thm:point}, the leading
power of $g'$ in \eqref{eq:bell} cannot dominate at
a zero. Thus $|g'|\ll R\sqrt{T+|g|}$ and
\[
                  |U_1-z|\ll\eta\sqrt{1+|z|}.
\]
Since $|U_1|$ is bounded, so is $|z|$, and therefore
$|v|$ is bounded. Now $|z|\ge1$ excludes the region
in \eqref{eq:far}, taking $\epsilon_1<1/2$.

On compact sets of the indicated variables the
limiting polynomial is
\[
     \Hez_k(v,z)=k!\,[t^k]\e^{vt-zt^2/2}
                    =z^{k/2}\He_k(v/\sqrt z).
\]
The recurrence $\He_{j+1}(x)=x\He_j(x)-j\He_{j-1}(x)$,
starting with $1,x$, gives strict interlacing and
simplicity by induction. At successive roots of $\He_j$
the values of $\He_{j+1}$ have alternating signs,
and monicity gives one further root on each side.
Thus the limiting roots are uniformly separated on
our sets. For the perturbation, first take
$\xi^{i-2}U_i/R^{i-1}$ as independent variables.
In \eqref{eq:b} their remaining multipliers use only
nonnegative powers of $\xi$. Use Rouch\'e on disjoint
small circles, followed by the implicit function theorem
on slightly enlarged compact sets. Uniqueness in each
disc identifies the local solutions on overlaps.
Differentiating in the rescaled variables proves the
claimed bounds.
\end{proof}

The root label from this lemma agrees with
\eqref{eq:label} when $z$ is sufficiently close to $e$.
We shall show separately that all other locations of $z$
have negligible frequency on the scale of every branch.

\begin{lem}\label{lem:slope}
On the indicated compact sets put
\begin{equation}\label{eq:A}
          A_r=g'-R\sqrt T\,V_r(z,W).
\end{equation}
If $|A_r|\ll Rq$, within each fixed multiple of
$R/D$ of the point, with a margin for the compact
sets, one has
\begin{equation}\label{eq:Aprime}
   A_r'=-Dqz+O\big(Dq(\eta+R^{-1})\big),\qquad
                            |A_r''|\ll R^3 H .
\end{equation}
Every counted zero on a good rectangle is simple.
\end{lem}

\begin{proof}
Initially $v$ is bounded since $\ell Rq=o(1)$.
It stays bounded on these discs by the crude derivative
bounds of \eqref{eq:good} and $R/D\ll\ell$.
Indeed $|g''|\ll R^2 H$ there and
$\ell R^3 H/D=o(1)$. We have $z'=O(R\eta)$,
$U_i'=U_{i+1}-R U_i=O(R)$ and
\[
 g''=H U_2-2Rg'-R^2 T z
       =-Dqz+O(Dq(\eta+R^{-1})).
\]
The other term in $A_r'$ costs
$O(R\sqrt T(R\eta+1))$ by Lemma~\ref{lem:compact}.
One more differentiation uses $U_i''=O(R^2)$,
$z''=O(R^2)$ and $g'''=O(R^3 H)$, which suffice.
The factorization of \eqref{eq:bell} into its simple
linear factors shows that at a zero on this branch
$F^{(k)}$ has the same multiplicity as $A_r$.
Its derivative in \eqref{eq:Aprime} is nonzero there.
\end{proof}

For counting, $A_r$ has a useful advantage over
$F^{(k)}$. At fixed $z,W$ a small disc in $A_r$ is
exactly a disc in $U_1$, with the same conversion
factor on all branches. No derivative of a Hermite
polynomial will enter the density constant.

\section{A polynomial selected by the primes}\label{sec:tilt}

From here to Section~\ref{sec:integral} the probability
space for Taylor data is \eqref{eq:torus}. We recall
the calculation in \cite[Lemma~7.1 and Section~7.2]{PoulyExtreme}
in the two coordinates that determine our constants.
For $v\ge0$,
\begin{equation}\label{eq:bessel}
  0\le f_0(v)\le\min(v,v^2/4),\qquad
   \mu(v)\ll\min(v,1),\qquad 0<\mu'(v)\ll(1+v)^{-2}.
\end{equation}
Indeed the series for $I_0(v)$ is bounded by the
series for $\exp(v^2/4)$. The derivatives of $f_0$
are the mean and variance of a cosine under the
corresponding exponential weight. On $[-\pi,\pi]$,
$1-\cos u\asymp u^2$, so its tilted second moment
is $O((1+v)^{-2})$. This comparison also gives
$f_0(v)/v\to1$ at infinity.

The two bounds on $f_0$ give integrability in
\eqref{eq:functional}, with polynomial factors, on
the positive and negative half-lines respectively.
The gradient is continuous by the corresponding
bounds for $\mu$. Strict convexity follows from the
positive variance of every nonconstant real projection
of the circle and the fact that distinct polynomials
differ almost everywhere. For polynomials of coefficient
norm one, $\cF(tP)/t$ increases as $t\to\infty$ to
$\int_\R \e^{-(1-s)x}|P(x)|\dd x=\infty$.
Monotonicity and compactness make this divergence
uniform. Thus every linear functional minus $\cF$
has a unique maximizer.

At the target $(0,1)$ call this maximizer $P_*$.
It is real by conjugation. Its coefficient $\beta$
is positive since
$\nabla\cF(P_*)\cdot P_*>0$ by strict convexity
and $\nabla\cF(0)=0$. Hence $P_*$ is affine of
degree one. For any $b_0\in\R$, translating a
polynomial by
$P(x)\mapsto \e^{s b_0}P(x+b_0)$ multiplies
$\cF(P)$ by $\e^{b_0}$. Differentiate this identity
at zero for $P_*$ to get $\cF(P_*)=s\beta$.
The same substitution and complex rotation give
\begin{equation}\label{eq:power}
 \sup_{P\text{ affine}}\{P\cdot(0,z)-\cF(P)\}
          =C|z|^\gamma,\qquad
    C=(1-s)\beta,\qquad \gamma=1/(1-s).
\end{equation}
Indeed translation multiplies the linear coefficient
by $\e^{s b_0}$, so the target must be multiplied by
$\e^{(1-s)b_0}$.

\subsection{Variances in the two directions}

At $P_*$ the real and imaginary coordinates give
separate blocks of $K$. With $v=\e^{sx}|P_*(x)|$,
the respective entries are
\begin{equation}\label{eq:K}
 \int_\R x^{i+j}\e^{(2s-1)x}\mu'(v)\dd x,\qquad
 \int_\R x^{i+j}\e^{(2s-1)x}\frac{\mu(v)}v\dd x,
                       \qquad 0\le i,j\le1 .
\end{equation}
Use the continuous value $1/2$ at zero. The two
eigenvalues in this formula come from differentiating
$f_0(|z|)$ radially and tangentially. Differentiation
near $P_*$ among affine polynomials is justified by
\eqref{eq:bessel} and $|P(x)|\gg |x|$ for large $|x|$.
Both matrices are positive definite by integration
against their positive weights.
The entries in the last position on the diagonal of
their inverses are, respectively,
\begin{equation}\label{eq:inverse}
                   (\gamma-1)\beta,\qquad \beta .
\end{equation}
This follows by differentiating \eqref{eq:power} twice
at $z=1$ in the two directions, since the derivative
of the inverse gradient is the inverse Hessian.
Write $K^{[J]}$ for the positive definite matrix
obtained by allowing $0\le i,j\le J$ in \eqref{eq:K},
with $P_*$ unchanged.

\subsection{The finite function}

Identify $P=(p_0,\ldots,p_J)$ with
$\sum p_j x^j$. At $\sigma=s+a/R$ let
\[
  Y_p=\left(\sum_{d\ge1}
      \frac{\omega_p^d}{d}\,
        \e^{s x_d-a d\log p/R} x_d^j\right)_{0\le j\le J},
       \qquad x_d=R-d\log p,\quad x=x_1 .
\]
Then $N U=X/q=\sum_p Y_p$, with $X$ denoting the
vector of shifted derivatives. On the torus
\begin{equation}\label{eq:cumulant}
     \cF_a(P)=\frac1N\sum_p\log\EE\exp(P\cdot Y_p).
\end{equation}
The subscript $D$ is suppressed. Under the change
of measure
\begin{equation}\label{eq:tilt}
             \frac{d\PP_P}{d\PP}
                =\exp\big(N(P\cdot U-\cF_a(P))\big)
\end{equation}
the phases remain independent. The gradient is the
mean of $U$ and the Hessian is $N$ times its covariance.
For each fixed $D$ these facts for finite products
pass to the limit by square summability in the tail
of the suprema of the centred prime contributions.
For example a prime contributing mean zero before
tilting gains a second factor of the size of the
prime term in its tilted mean by integration of the
covariance along the segment from zero tilt. The
moments of every fixed positive power of the density
are bounded for fixed $D$ by the same argument.

The first harmonic of $P\cdot Y_p$ has amplitude
$\e^{sx-a+ax/R}|P(x)|$. On bounded intervals of $x$,
the number of primes divided by $N$ converges weakly
to $\e^{-x}\dd x$ by the prime number theorem.
This explains why the limiting function for an
affine $P$ is $\cF(\e^{-a}P)$. We need derivatives
of this assertion along a family in which the
limiting polynomial has degree one even though $J$
can be large.

\section{Derivatives of the logarithmic moment at a lower degree}
\label{sec:smooth}

The difficulty is at primes much smaller than $D$.
An arbitrary small change in the coefficient of $x^J$
could cancel the linear term at large $x$. The family
that occurs in \eqref{eq:system} has much smaller
coefficients in those positions. This also permits us
to differentiate in $R$ when a phase is moving.

\begin{lem}\label{lem:smooth}
Let $a,p_0,p_1$ stay bounded, with $|p_1|$ bounded
below by a positive constant. Suppose, for a fixed
$C_7$, that
\begin{equation}\label{eq:family}
           |p_j|\le C_7(\epsilon_2/R)^{j-1}
                         \quad(2\le j\le J)
\end{equation}
with $\epsilon_2>0$ sufficiently small.
For any fixed orders of real differentiation in
$a,s$ and in all the coefficients of $P$, the derivatives
of \eqref{eq:cumulant} equal, up to $o(1)$, the
corresponding integrals obtained as follows.
Differentiate the integrand
\begin{equation}\label{eq:integrand}
              f_0(\e^{sx-a}|P(x)|)\e^{-x},
\end{equation}
set $p_j=0$ for $j\ge2$, then integrate over $\R$.
The statement includes order zero. With one further
partial derivative in $R$ at fixed $a,P$, all these
derivatives of \eqref{eq:cumulant} are $o(1)$.
The errors are uniform in the indicated sets.
\end{lem}

\begin{proof}
We give the details for higher orders, extending the
first and second derivative calculation of
\cite[Lemma~8.1]{PoulyExtreme}. We allow $s$ in any
fixed compact subinterval of $(1/2,1)$. Its derivatives
insert powers of $x_d$ in the $d$th harmonic. These
are covered by the polynomial bounds below, also after
an $R$ derivative. On a compact interval
of $x$ the terms $d\ge2$ are $o(1)$ in every indicated
norm, including fixed angular derivatives. With $p$
held fixed, differentiation in $R$ of the first harmonic
amounts on this interval to differentiation in $x$ of
its limiting expression, up to $o(1)$. Indeed $x'=1$
and the derivative of $-a\log p/R$ is $O(1/R)$.
The compact-interval assertions follow from the prime
number theorem, uniformly by equicontinuity.

For $x\le B$ with $B$ fixed, suprema of the prime
coordinates, including fixed derivatives, are
\[
     O\left((1+|x|)^{C_8}\exp(sx+C_8|x|/R)\right).
\]
For the higher powers the geometric decay absorbs
the extra powers of $\log p$ after the first power
is factored out. Since all linear terms in the angular
average vanish, in the far negative tail the local
log integral and its specified derivatives are bounded
by the square of such a bound. This follows also
by expanding the exponential absolutely on that tail.

For $x\ge B$ large, $x\le R$ implies
$|P(x)|\asymp 1+x$ by \eqref{eq:family}. Put
$v_p=\e^{sx-a+ax/R}|P(x)|$. After division by $v_p$
the local exponent as a function of angle is bounded
in every fixed $C^j$ norm. For large $p$ the first
harmonic is a translated cosine and the higher
harmonics tend to zero in these norms. In fact
\[
           \frac{|P(x_d)|}{|P(x)|}\ll
               \left(1+\frac{d\log p}{1+x}\right)^J
\]
by expanding \eqref{eq:family} at $x$, and the other
factors give a geometric majorant in $d$ with ratio
$p^{-s-a/R}$. For each fixed $p$ the displayed ratio
before taking moduli tends to one for fixed $d$,
uniformly, since $P$ has bounded derivative on
$[0,R]$. The complex curve whose real projection gives
the normalized exponent then approaches, up to rotation,
\[
          -\frac{\log(1-p^{-s}\e^{\ii\theta})}{p^{-s}} .
\]
Its velocity is bounded above and away from zero.
The tangent angle has derivative
$\Re(1-p^{-s}\e^{\ii\theta})^{-1}>0$
and turns once. Each unit real projection has one
maximum with strictly negative second derivative there.
The loss from the maximum is comparable to squared
circular distance. These bounds persist under small
$C^2$ perturbations, by the second derivative near
the maximum and the strict gap outside. Using the
cosine estimate above a large fixed prime and this
argument below it gives uniform constants.

For differentiating at a given point keep the divisor
$v_p$ fixed at its value there. Write $H_p(\theta)$
for the divided exponent, allowing the parameters to
vary locally. All mixed derivatives required are bounded
by powers of $1+x$ by the same geometric estimates.
Thus on a sufficiently small neighbourhood with radius
a fixed inverse power of $1+x$ times a small constant,
the uniform maximum bounds persist. The maximizer
$\theta_0$ has derivatives bounded by powers of $1+x$
by implicit differentiation. Write
\[
        h_p(\theta)=H_p(\theta+\theta_0)-H_p(\theta_0).
\]
Every parameter derivative of $h_p$ vanishes together
with its first angular derivative at zero. It is
therefore $O((1+x)^{C_9}\theta^2)$ on $[-\pi,\pi]$.
In the integral
\[
            \sqrt{v_p}\int_{-\pi}^\pi
                       \exp(v_p h_p(\theta))\dd\theta
\]
all derivatives cost at most polynomial factors in
$1+x$, since every resulting power of $v_p\theta^2$
can be integrated against $\exp(-c v_p\theta^2)$.
The integral is bounded below. Restoring the maximum
shows that the log integral, including its derivatives,
is $O(v_p(1+x)^{C_{10}})$.

For $x\le R/2$, intervals of unit length with left
endpoint $x$ contain $O(N\e^{-x})$ primes. Thus both
tails just bounded have uniformly small contribution
after division by $N$ outside a sufficiently large
fixed interval, since $2s>1$ and $s<1$. For $p<\sqrt D$
even summing the positive-tail bound over integers
gives $O(R^{C_{11}}D^{-(1-s)/2})$ after division.
This proves the claimed convergence without a derivative
in $R$. For that derivative let $h(x)$ denote any
limiting differentiated integrand without the weight
$\e^{-x}$. The derivative of $1/N$ contributes the
factor $-1+1/R$ and the limit is
\[
                   \int_\R (h'(x)-h(x))\e^{-x}\dd x=0 .
\]
The bounds just proved, also valid for the cosine
integrals themselves, justify integration by parts.
\end{proof}

We will apply the lemma only at the specified coefficients.
It does not require uniform differentiability of a
limiting functional in a full neighbourhood in the
higher-dimensional space. In particular we first
differentiate the finite function, with its sum over
primes, and then use the integral limits.

\section{Uniform Gaussian bounds after tilting}\label{sec:density}

The density near the mean gives the constant in the
counts. For the unconstrained coordinates we also
need an integrable estimate away from the mean after
removing the weight. We prove both bounds in the
same units.

\begin{prop}\label{prop:density}
Under the assumptions of Lemma~\ref{lem:smooth} and
measure \eqref{eq:tilt}, put
\[
            Z_P=\sqrt N(U-\EP U).
\]
Its density $p_P$ on $\C^{J+1}$ satisfies
\begin{equation}\label{eq:gauss}
 p_P(x)\le C_{12}\exp(-c|x|^2),\qquad
 \sup_x |p_P(x)-\varphi_{\nabla^2\cF_a(P)}(x)|=o(1),
\end{equation}
where $\varphi_K$ denotes the centred real Gaussian
density with covariance $K$. For every real linear
form represented by $t$,
\begin{equation}\label{eq:subg}
            \log\EP\exp(t\cdot Z_P)\le C_{13}|t|^2 .
\end{equation}
At $a\to0$, $P\to eP_*$ the covariance tends to
$K^{[J]}$ of \eqref{eq:K}.
\end{prop}

\begin{proof}
For $x=\log(D/p)$ sufficiently large the angular density
at prime $p$ is bounded by a constant times
\[
    \sqrt{1+v_p}\exp(-c(1+v_p)\dist(\theta,\theta_0)^2)
\]
by the two quadratic bounds in Lemma~\ref{lem:smooth}.
Here $\dist$ denotes circular distance. The Lipschitz
bound on $Y_p$ shows that each unit projection of
$Y_p-\EP Y_p$ has tail at $u b_p$ bounded by
$C_{14}\exp(-c u^2)$, $u\ge0$, where one may take
\[
 b_p=C_{15}\frac{\e^{sx}(1+x)^J}{\sqrt{1+v_p}} .
\]
In detail, first compare to $Y_p(\theta_0)$ and then
integrate the bound to replace it by the mean. For $x$
bounded above take
$b_p=C_{16}(1+|x|)^J\exp(sx+C_{16}|x|/R)$
by the absolute bound. The prime estimates in the
last proof give
\[
         \sum_p b_p^2\ll N,\qquad
         \max_p b_p\ll D^{s/2}R^{C_{17}}=o(\sqrt N).
\]
For a centred projection its log moment at a real
argument $t$ is at most $C_{18}t^2 b_p^2$. For
$|t|b_p\le1$ expand to first order and bound the
remainder by integrating the tail, and for
$|t|b_p>1$ integrate the exponential directly.
Summation proves \eqref{eq:subg}, also for any
subset of the primes with its own mean subtracted.
It gives Gaussian tail bounds for the norm by using
the finitely many real coordinates.

We recall the Fourier argument for the density, as
in \cite[Lemma~11.1 and Proposition~11.2]{PoulyExtreme}.
Use primes in any fixed nondegenerate bounded interval
of $x$. On this block the angular densities are bounded
below with uniformly bounded $C^1$ norm. In a unit
direction the first harmonic amplitude of the projection
of $Y_p$ is $\e^{sx-a+ax/R}$ times the modulus of
a polynomial with coefficient norm one. Interpolation
at $J+1$ distinct interior points gives a uniform lower
bound on one of finitely many subintervals, using
the derivative bound on the polynomial. There are
$\gg N$ primes there and all remaining harmonics
are $o(1)$ in angular $C^2$.

For a Fourier argument $\lambda$ put $b_0=|\lambda|/\sqrt N$.
For these primes the modulus of each characteristic
factor is bounded by
\[
   \begin{cases}
     1-c_5 b_0^2,& 0\le b_0\le c_6,\\
     1-c_7,& c_6\le b_0\le C_{19},\\
     C_{20}b_0^{-1/2},& b_0\ge C_{19}.
   \end{cases}
\]
Use the positive variance in the first range.
In the second range the uniform component of the
angular density gives a strict gap by compactness.
For the last bound, delete intervals of length
$O(b_0^{-1/2})$ around the two stationary points of
the perturbed cosine and integrate by parts. Its
derivative away from these points is bounded below
in modulus by a constant times the distance to them,
so the integrated derivative of the reciprocal costs
$O(\sqrt{b_0})$. Choose $C_{19}$ large enough that
$C_{20}/\sqrt{C_{19}}<1/2$.
Multiplying the bounds proves uniform integrability
of the characteristic functions with any fixed
polynomial weight, with tails tending to zero in
the limit superior. In particular each block gives
a bounded density after the normalization in $Z_P$.

For the normalized centred terms the third absolute
moments sum to $O(N^{-3/2}\sum b_p^3)=o(1)$.
Expansion of the characteristic factors now gives
the Gaussian approximation on compact frequency
sets. The covariance is uniformly positive definite
by the block just used, and bounded by the second
moment estimates. Fourier inversion proves the second
assertion of \eqref{eq:gauss}. The covariance limit
follows from Lemma~\ref{lem:smooth}.

Finally split the primes into two sets each containing
a smoothing block. Both partial sums have bounded
densities and Gaussian tails. In their convolution
at $x$, one of the two arguments has norm at least
$|x|/2$. Integrate its density on that tail and bound
the other density by its supremum. This proves the
first bound in \eqref{eq:gauss}.
\end{proof}

\section{The tangent choice of the mean}\label{sec:cost}

Write $P=(p_0,p_1,P_{\high})$, where the last part
starts at degree two. Replace $\eta$ by an auxiliary
real parameter $\xi$ in \eqref{eq:b} and in the map
$B_r$. The scales in the law of $U$ are unchanged.
Use $j_r(a,z;\xi)$ for the resulting cost, with
\eqref{eq:j} understood at $\xi=\eta$.

\begin{prop}\label{prop:system}
For $a$ near zero, $z$ near $e$ and $\xi$ near zero,
\eqref{eq:system} has a unique solution near the
following limiting one. Let $Q$ be the affine
maximizer in \eqref{eq:power} at $\e^a z$. Take
$(p_0,p_1)$ to be the coefficients of $\e^a Q$,
$P_{\high}=0$ and $W_*$ the higher means given by
the gradient integrals of Lemma~\ref{lem:smooth}
there. At finite $D$,
\begin{equation}\label{eq:extra}
         |p_j|\ll (|\xi|/R)^{j-1}\qquad(2\le j\le J).
\end{equation}
The reduced solution and the cost have uniformly
bounded derivatives of each fixed order in $a,z,\xi,s$.
As $D\to\infty$, $\xi\to0$ they have limits through
each such derivative, obtained by differentiating
the reduced equations and using Lemma~\ref{lem:smooth}.
One further partial derivative in $R$ tends to zero.
In particular
\begin{equation}\label{eq:costlimit}
              j_r(a,z;\xi)=C|\e^a z|^\gamma+o(1)
\end{equation}
with convergence through fixed derivatives in $a,z,s$.
\end{prop}

\begin{proof}
Eliminate the higher coefficients by tangency,
\begin{equation}\label{eq:tangent}
    P_{\high}=-\xi(D_W V_r(z,W_*))^{\ts}p_1 ,
\end{equation}
where $p_1$ on the right is a real two-vector.
Lemma~\ref{lem:compact} gives \eqref{eq:extra}.
As functions of $(p_0,p_1,W_*,z,\xi)$ the eliminated
coordinates have uniformly bounded derivatives of
every fixed order. Indeed $p_j$ contains the factor
$(\xi/R)^{j-1}$ times a smooth function with uniformly
bounded derivatives. Their explicit $R$ dependence
comes from inverse powers of $R$. At fixed $\xi$,
the constraint and the eliminated coefficients have
no explicit $s$ dependence. The same smooth
bounds hold for the constraint.

The remaining equations are the means in
\eqref{eq:system}. For $\xi\to0$, the first two have
limiting left side $\e^{-a}\nabla\cF(\e^{-a}(p_0,p_1))$
and target $(0,z)$. The other equations equate
the higher means to $W_*$. By Lemma~\ref{lem:smooth}
the limiting Jacobian in the unknowns
$(p_0,p_1,W_*)$ is block triangular with first block
the positive definite Hessian of
$\cF(\e^{-a}(p_0,p_1))$ and second block $-I$.
The inverse has uniformly bounded norm on the compact
parameter sets in question. The reduced equations have
uniformly bounded second derivatives near these
solutions for small fixed $|\xi|$ by
\eqref{eq:extra} and the same lemma.
On sufficiently small balls about the limiting
solutions, subtracting the equations multiplied by
the inverse limiting Jacobian is a contraction of
the ball into itself for large $D$ and small $|\xi|$.
This proves existence and local uniqueness. Implicit
differentiation of the reduced equations proves all the
derivative statements. Here one takes limits at
$\xi\to0$ after differentiating, so terms linear
in $\xi$ can contribute. Formula \eqref{eq:power}
gives \eqref{eq:costlimit}.
\end{proof}

By the two equations in \eqref{eq:system}, when
differentiating the cost one need only vary the explicit
parameters in $P\cdot B_r-\cF_a(P)$ with $P,W_*$
held fixed. In particular, writing $x=e\Re z$ and
$u=\Im z$, at $a\to0$, $z\to e$ we have
\begin{equation}\label{eq:derivatives}
       \partial_a j_r\to\beta,\qquad
       \partial_x j_r\to\beta,\qquad
       \partial_u^2 j_r\to\beta .
\end{equation}
At $\xi=0$ reflection makes the first derivative
in $u$ vanish at $u=0$. Thus at $\xi=\eta$ it is
$O(\eta)$ there. In a fixed small neighbourhood
the three derivatives in \eqref{eq:derivatives} are
bounded below by $\beta/2$, and $J_r$ has its unique
minimum there at $y_r/T=O(\eta)$. Here the location
in the $u$ coordinate is $y_r/T$.

\subsection{Integration along the free coordinates}

Let $p_U$ denote density under the original law.
For fixed $z,W$ take a point
\begin{equation}\label{eq:tube}
        b=B_r(z,W)+(0,\delta,0),\qquad |\delta|\le\tau/N ,
\end{equation}
where $\tau\to0$. We work on a fixed compact ball in
$W$ containing $W_*$ with an interior margin. The
centres are bounded by Proposition~\ref{prop:system},
so such a ball can be fixed and enlarged as needed.
With $P$ at $a,z$ given by \eqref{eq:system},
\begin{equation}\label{eq:cancel}
  N(P\cdot b-\cF_a(P))
         =N j_r(a,z)+O(\tau)+
                        O(N\eta R^{-2}|W-W_*|^2).
\end{equation}
The constant and linear terms in the Taylor formula
for $B_r$ use the mean and tangency equations respectively.
The second derivatives of $V_r$ in $W$ are $O(R^{-2})$
on the ball by Lemma~\ref{lem:compact}.

Put $w'=\sqrt N(W-W_*)$. The tilted density at $b$
is at most $C_{21} N^{J+1}\exp(-c|w'|^2)$
by Proposition~\ref{prop:density}. The quadratic
remainder of \eqref{eq:cancel} can be absorbed in
this Gaussian. For bounded $w'$ the two low coordinates
of $\sqrt N(b-B_r(z,W_*))$ tend to zero. Consequently
as $a\to0$, $z\to e$,
\begin{equation}\label{eq:marginal}
   \int p_U\big(B_r(z,W)+(0,\delta,0)\big)\dd W
       \sim \frac{N^2\e^{-N j_r(a,z)}}{(2\pi)^2\sqrt{\det K}} .
\end{equation}
Indeed the Jacobian for the $J-1$ complex free
coordinates is $N^{-(J-1)}$, and the Gaussian integral
is the marginal density of the low coordinates at
zero. Uniformly in the small fixed neighbourhood
the right side also gives an upper bound up to a
constant factor. Under the normalized integral
\[
          \sqrt N(W-W_*)\law\Gamma_{2:J},
\]
where $\Gamma_{2:J}$ is the centred Gaussian of
covariance $K^{[J]}$ conditioned on the coordinates
of orders zero and one vanishing, with only the
free coordinates retained. Equivalently its covariance
is the Schur complement of $K$ in $K^{[J]}$.

\subsection{A linear upper bound valid off the mean}

For the comparison in height we need a linear test
at \emph{every} $W$ in the compact set, including
those too far away to neglect the last term in
\eqref{eq:cancel}. Set
\begin{equation}\label{eq:test}
       \widetilde P=P+(0,0,\lambda_0 R^{1-J}(W-W_*))
\end{equation}
with $\lambda_0>0$ small and fixed. By \eqref{eq:subg}
the increment of $\cF_a$ above its tangent at $P$
is at most $C_{13}|\widetilde P-P|^2$.
At \eqref{eq:tube} the increment in the linear objective,
after subtracting that tangent, is
$\lambda_0 R^{1-J}|W-W_*|^2$. Since $\eta$ decays
faster than any inverse power of $R$, we obtain
\begin{equation}\label{eq:witness}
 N(\widetilde P\cdot b-\cF_a(\widetilde P))
   \ge N j_r(a,z)+c_8 N R^{1-J}|W-W_*|^2-O(\tau) .
\end{equation}
The higher coefficients of this test are $O(R^{1-j})$
at order $j$. We only use the moment bound at the
original tangent tilt to prove \eqref{eq:witness}.
The modified coefficients need no regularity result
of the kind in Lemma~\ref{lem:smooth}.

\section{Which Hermite root is selected?}\label{sec:selection}

Let $\cJ_e=N j_r(0,e;0)$. At auxiliary parameter
$\xi=0$ the map in the first two coordinates is
$(z/R,z)$, independent of $r$. Thus $\cJ_e$ is
the Legendre cost of prescribing $g=eT$ and $g'=0$
at $s$. Write $p_1^e,w_2^e$ for the linear coefficient
and the mean of $U_2$ in \eqref{eq:system} at this
parameter and value. Both are real. Put
\begin{equation}\label{eq:bd}
          b_D=p_1^+\sqrt{1-w_2^+/R}\longrightarrow\beta,
                \qquad A_{k,r}=(2r^2+k-1)/3 .
\end{equation}
The exact coefficient $b_D$ is needed in the first
order term because $1/R$ is much larger than $\eta$.

\begin{prop}\label{prop:select}
Uniformly for bounded real $u$ we have
\begin{align}
 j_r(0,1+\ii\eta u)
   &=\cJ_+/N+\eta r b_D
      +\eta^2\beta\left(A_{k,r}+
               \tfrac12(\gamma-1) r^2+\tfrac12 u^2\right)
                 +o(\eta^2),\label{eq:large}\\
 j_r(0,-1+\ii\eta u)
   &=\cJ_-/N+
      \eta^2\beta\left(\tfrac12(u+r/2)^2
                         -\tfrac7{24}r^2-\tfrac{k-1}3\right)
                    +o(\eta^2).\label{eq:small}
\end{align}
\end{prop}

\begin{proof}
First differentiate $V_r$ in $\xi$ at zero with
$z,W$ fixed. There $V_r=r\sqrt{z-U_2/R}$.
As $R\to\infty$ the first perturbations at fixed
$v$ in \eqref{eq:b} are $-2v$ in $b_2$ and $2z$
in $b_3$. All higher ones tend to zero.
Writing $H_j=\Hez_j(v,z)$ at $v=r\sqrt z$, the
limiting derivative of $V_r$ is
\begin{equation}\label{eq:cubicbranch}
    v(k-1)\frac{H_{k-2}}{H_{k-1}}
          -\frac z3(k-1)(k-2)\frac{H_{k-3}}{H_{k-1}}
                 =r^2-\frac{r^2-k+1}{3}=A_{k,r}.
\end{equation}
Indeed the derivative in $v$ in the limiting
equation is $kH_{k-1}$. The recurrence
$H_j=vH_{j-1}-(j-1)z H_{j-2}$ gives both ratios
using $H_k=0$. For $k=1$ the derivative is zero,
and for $k=2$ the equation $v^2-z-2\xi v+U_2/R=0$
gives one.

Vary $\xi$ from $0$ to $\eta$ with $z=e+\ii\xi u$.
In the envelope derivative the order one change
of the second coordinate at zero is
$\ii u+r\sqrt{e-w_2^e/R}$. Its scalar product with
$p_1^e$ gives $r b_D$ for large values and zero
for small ones. The first coordinate contributes
zero by reality. For the next order we may take
limits of the derivatives, by Proposition~\ref{prop:system}.
The coefficient of $\xi^2$ in the second coordinate
tends to
\[
                    A_{k,r}+\frac{\ii r u}{2\sqrt e}.
\]
In this limit the implicit motion of $W_*$ contributes
zero by $D_W V_r=O(1/R)$. More explicitly, in the
first derivative of the cost we pair the low coefficients
with the explicit derivative of the low coordinates at
fixed $W_*$. Upon a second differentiation the derivative
of this last vector in $W_*$ is $O(1/R)$, and the
derivatives of $P_{\high}$ from \eqref{eq:tangent}
are $O(1/R)$. The variation of the low coefficients
therefore tends to the inverse low Hessian applied
to $(0,\ii u+r\sqrt e)$.

For $e=1$ the linear coefficient tends to $\beta$,
so the second order cost from the explicit change is
$\beta A_{k,r}$. The two inverse Hessian terms are
given by \eqref{eq:inverse}. This proves \eqref{eq:large}.
For $e=-1$ the linear coefficient tends to $-\beta$.
Dividing the second order expression by $\beta$ gives
\[
   \frac{(u+r)^2}{2}-\frac{r u}{2}-A_{k,r}
       =\frac{(u+r/2)^2}{2}-\frac{7r^2}{24}-\frac{k-1}{3}.
\]
This proves \eqref{eq:small}. The uniform Taylor
remainders follow from the bounded derivatives of the
reduced system.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:selection} assuming the counts]
For $e=1$ conjugation fixes the branch, so the unique
minimum is at zero. For $e=-1$ conjugation interchanges
$r$ and $-r$ by our choice of square root. Their
minimum costs agree exactly. By \eqref{eq:derivatives}
all minima occur with $u$ bounded in
\eqref{eq:large}--\eqref{eq:small}. Equation \eqref{eq:small}
gives $u=-r/2+o(1)$ there. The minimizers over the
branches and the cost gaps now follow from
Proposition~\ref{prop:select}. Restricting to the
lattice adds at most $O(N/T^2)$ by \eqref{eq:derivatives},
since some lift lies within $\pi$ of $y_r$.
This is $o(N/T)$, and $R=o(N/T)$ as well.
Use Theorem~\ref{thm:counts} and sum over the finite
set of roots. For the two equal minima the prefactors
in \eqref{eq:equiv} agree.
\end{proof}

\subsection{A contribution of the prime powers}

The two signs have different costs even before the
choice of a Hermite root. The difference comes from
the higher powers of small primes.

\begin{prop}\label{prop:sign}
As $D\to\infty$,
\begin{equation}\label{eq:sign}
          \cJ_--\cJ_+
              \sim \alpha\beta\log\zeta(2s)\,\frac Rq .
\end{equation}
For $k=1$ the log ratio of the large-value frequency
to the small-value frequency, without a phase restriction,
is therefore asymptotic to $\beta D^s R\log\zeta(2s)$
in either range.
\end{prop}

\begin{proof}
Let $P(x)=p_0+p_1x$ be real with $p_0$ bounded and
$p_1\to\beta$. Compare the log integrals $N\cF_0(P)$
and $N\cF_0(-P)$. At each prime change $\omega_p$ to
$-\omega_p$ in the second integral. Only the even
powers affect the difference. After multiplication
by $q/R$ its absolute value is at most
$C_{22}(1+\log p)p^{-2s}$, by the uniform bound for
the difference of the exponents. At a fixed prime
the original two exponents times $q/R$ converge
uniformly to
\[
                \pm\alpha\beta\Re
                     \sum_{d\ge1}\frac{\omega_p^d}{d p^{ds}} .
\]
The corresponding scaled log integrals converge to
the maxima, by restriction to fixed small arcs about
maximizers and the trivial upper bounds. Their difference
is $-\alpha\beta\log(1-p^{-2s})$. Summing by dominated
convergence gives $\alpha\beta\log\zeta(2s)$.
The two Legendre targets are opposite. Testing with
the large-value maximizer and with the negative of the
small-value maximizer bounds the cost difference on
both sides by the log integral differences just
evaluated. This proves \eqref{eq:sign}. For $k=1$ the
equation has no perturbation and $J_0(0)=\cJ_e$.
The conclusion follows by Theorem~\ref{thm:counts}.
\end{proof}

\begin{cor}\label{cor:ratio}
For the fixed threshold, let $\rho_+,\rho_-$ denote
the total frequencies for the two signs. One may
independently impose a phase test on either sign
in its applicable range. With $h=h_k$ and $b_D$
as in \eqref{eq:bd},
\begin{equation}\label{eq:ratio}
 \log\frac{\rho_+}{\rho_-}
  = h b_D\frac{N}{\sqrt T}+
    \beta\frac NT
     \left(\alpha\log\zeta(2s)
       -\left(\frac\gamma2+\frac{11}{24}\right)h^2
       -\frac{2(k-1)}3+o(1)\right).
\end{equation}
\end{cor}

\begin{proof}
Subtract the minimum for large values from the
minimum for small values in
\eqref{eq:large}--\eqref{eq:small}, with the choices
in \eqref{eq:choose}. The phase restrictions cost
$O(N/T^2)$, and the logarithms of all prefactors
and the errors in the logarithmic estimates are
$O(R)$. Both are $o(N/T)$. Use \eqref{eq:sign}
and $N/T=R/q$.
\end{proof}

For $k=1$ only the term from prime powers survives
in the coefficient of $\beta N/T$. For $k\ge2$
this coefficient changes sign exactly once as $s$
increases. Indeed $\log\zeta(2s)$ decreases strictly
from infinity to a finite value, and $\gamma$
increases strictly to infinity. The first term
of \eqref{eq:ratio} keeps the full log ratio positive
for large $D$ at each fixed $s$.

\section{The cubic term at the moving minimum}\label{sec:moving}

We prove the assertions of Section~\ref{sec:phase}
assuming the counts and the laws of depth and value.
Take $e=-1$ and $r=h_k>0$. Let
\[
      f_R(u,\xi)=j_r(0,-1+\ii u;\xi),\qquad
                  u_r=y_r/T .
\]
In this section derivatives denoted by primes on
$f_R$ act on $u$. With $\xi=0$ the function is even
in $u$. Proposition~\ref{prop:system} gives the limits
\begin{align}
 f_R(u,0)&\longrightarrow
           (\beta/\gamma)(1+u^2)^{\gamma/2},\label{eq:f0}\\
 \partial_\xi f_R(u,0)&\longrightarrow
       \beta r(1+u^2)^{(\gamma-1)/2}
                         \Re\sqrt{-1+\ii u} .\label{eq:f1}
\end{align}
Both hold through any fixed number of derivatives near
zero. For the second use the envelope derivative.
The linear coefficient of the limiting tilt at $z$
is $\beta|z|^{\gamma-2}z$ by \eqref{eq:power},
and the change in the second coordinate is $r\sqrt z$.

\begin{proof}[Proof of Theorem~\ref{thm:moving}]
Let $u_R(\xi)$ be the zero of $f_R'(u,\xi)$ close to
zero. It is smooth with all the derivative bounds in
Proposition~\ref{prop:system} by \eqref{eq:derivatives}.
In particular $u_R(0)=0$ and
\[
       u_r/\eta=\int_0^1\partial_\xi u_R(t\eta)\dd t
                                      \longrightarrow-r/2.
\]
The total derivative of the integral in $R$ tends
to zero, since the partial derivatives in $R$ of
the integrand at fixed $\xi$ tend to zero and
$d\eta/dR=O(\eta)$. As $v=\sqrt T$ satisfies
$v^{-1}dv/dR=(1-s)/2-1/R$, differentiating
$y_r=v(u_r/\eta)$ gives $dy_r/dv\to-r/2$.

The centre passes continuously through all sufficiently
large negative values. By \eqref{eq:marks} and
$T/\sqrt N\to0$ the unwrapped random imaginary part
concentrates at that centre on branch $r$, and at
its negative on branch $-r$. The branch probabilities
tend to $1/2$ each. Compactness of the circle and
the freedom to choose thresholds prove
\eqref{eq:phaseweak} in both directions.

For the last assertion every nonzero integer linear
combination of the chosen centres has derivative
tending to a nonzero algebraic constant, by
Theorem~\ref{thm:galois} below. Its mean exponential
over $[V,2V]$ tends to zero. Indeed change variables
to the combination itself, replacing the inverse
absolute derivative by its limit with a uniform
$o(1)$ error. The integral of the exponential in
the new variable is bounded. Trigonometric approximation
gives joint uniformity of the centres modulo $2\pi$.
In the integer version, translating the sum of
exponentials by one changes its average by $O(1/V)$
and multiplies each summand by a quantity tending to
the exponential of $\ii$ times this constant. This
limit differs from one by the transcendence of $\pi$.
Thus the integer averages also tend to zero.
Any independent choices of signs preserve that law,
and the errors in the counting laws tend to zero
uniformly in this range.
\end{proof}

\begin{lem}\label{lem:third}
The transverse third derivative at the minimum satisfies
\[
               f_R'''(u_r,\eta)
                    =\big(\tfrac98\beta r+o(1)\big)\eta .
\]
\end{lem}

\begin{proof}
At $(0,0)$ the derivative vanishes exactly by symmetry.
By \eqref{eq:f0} the fourth derivative there tends to
$3\beta(\gamma-2)$. Our square root gives
\[
        \Re\sqrt{-1+\ii u}=u/2-u^3/16+O(u^5).
\]
Taylor expansion to first order in $u_r,\eta$ and
\eqref{eq:f1} give, after division by $\eta$,
the limit
\[
     \beta r\left(-\tfrac32(\gamma-2)
                    +6\left(\frac{\gamma-1}4-\frac1{16}\right)\right)
                  =\tfrac98\beta r .
\]
In particular the term depending on $\gamma$ cancels.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:phase}]
For $|c|\le c_4$ with $c_4$ small in terms of $\phi$,
the two specified nearest lifts are each separated
in squared distance from all their competitors by
a fixed positive gap. By \eqref{eq:derivatives} their
cost advantages are $\gg\Lambda$ over the other
terms of \eqref{eq:equivphi}. Conjugation and
\eqref{eq:equivphi} give \eqref{eq:odds}.

For brevity write $\delta=\delta_n$. The arguments
of $f_R$ in the two costs are $u_r+(\pm\delta-c)/T$.
At $c=0$ the linear and the even terms of the Taylor
difference vanish. Through degree four this gives
\[
    \Delta=\frac{N\delta^3}{3T^3}f_R'''(u_r,\eta)
                                    +O(N/T^5).
\]
Since $N/T^5=o(N/T^{7/2})$, Lemma~\ref{lem:third}
gives \eqref{eq:cubic}.

It remains to locate equality, allowing the threshold
itself to move. By Theorem~\ref{thm:moving} the
coordinate $c$ traverses the fixed interval strictly
monotonically for each sufficiently negative $n$.
We have $dR/dc=O(T^{-1/2})$ and the same bound for
the logarithmic derivatives of $N,T$ in $c$.
Uniformly on this interval,
\begin{equation}\label{eq:slope}
       \Delta=-2\delta c\frac N{T^2} f_R''(u_r,\eta)
                           +O(\Lambda/T),\qquad
       \frac{d\Delta}{dc}=-(2\delta+o(1))\Lambda .
\end{equation}
For the derivative use the integral third-order
remainder about $u_r$. Each displacement and its
$c$ derivative is $O(1/T)$, and the third derivative
in the integral and its $c$ derivative are bounded
by Proposition~\ref{prop:system}. Thus the remainder
after differentiation is still $O(\Lambda/T)$.
The derivative of $f_R''(u_r,\eta)$ is $O(T^{-1/2})$.

Now the endpoint signs in \eqref{eq:slope} are opposite
and the derivative has constant strict sign.
Also $\Lambda$ and $T$ each vary by a relative
$o(1)$ on the interval. The mean value theorem applied
between zero and $c_*$ gives \eqref{eq:shift} by
\eqref{eq:cubic}. Applied between $c_*$ and $c$ it
gives $\Delta\to-x$ under the last hypothesis of
Theorem~\ref{thm:phase}. The logistic law follows by
\eqref{eq:odds} and selection.
\end{proof}

\section{Independence of the positive Hermite roots}
\label{sec:galois}

We supply the arithmetic fact used in averaging the
phases. It permits even the simultaneous averaging of
the centres of all positive branches of any finite
list of distinct orders. We first separate the signs
within one order. We then have to distinguish two
successive orders having the same number of positive
roots.

\begin{thm}\label{thm:galois}
The family indexed by $k\ge2$ and $r\in\cR_k$ with
$r>0$, with entry $r$ at $(k,r)$, is linearly
independent over $\Q$.
\end{thm}

\subsection{The squares}

Use $k=2n$ for $\epsilon=-1$ and $k=2n+1$ for
$\epsilon=1$. The squares of the positive roots are
the roots of
\begin{equation}\label{eq:squared}
  P_{n,\epsilon}(X)
   =\sum_{j=0}^n(-1)^{n-j}\binom nj X^j
                    \prod_{i=j+1}^n(2i+\epsilon)
   =(-2)^n n!\,L_n^{(\epsilon/2)}(X/2).
\end{equation}
Indeed $\He_{2n}(x)=P_{n,-1}(x^2)$ and
$\He_{2n+1}(x)=xP_{n,1}(x^2)$ by their coefficients.
The last expression in \eqref{eq:squared} uses
generalized Laguerre polynomials in the normalization
of \cite[p.~8]{Laishram}. By \cite[Theorem~1.1]{Laishram}
the Galois group over $\Q$ on the $n$ squares is
$S_n$, with no exceptions for these two parameters.
In particular $P_{n,\epsilon}$ is irreducible.
This statement about squares avoids a normalization
issue with the original polynomial, already visible
in $\He_2=x^2-1$.

\subsection{A simultaneous cycle}

For $n\ge2$, let $n<p\le2n-1$ be an odd prime.
We claim that there is a single Galois element acting
on the roots of $P_{n,\epsilon}(x^2)$, for each
$\epsilon$, by one cycle of length $2l$, fixing the
other roots individually, where
\[
                         l=(p-\epsilon)/2 .
\]
In $P=P_{n,\epsilon}$ the coefficients of indices
below $l$ have valuation one at $p$, and the others
are units by \eqref{eq:squared}. Here $p>n$ and
$2n+1<3p$. All nonzero roots modulo $p$ are simple.
In fact the coefficients give
\[
              2X P''+(2+\epsilon-X)P'+nP=0 .
\]
At a nonzero multiple root the lowest term from
$2XP''$ could not cancel since the multiplicity
is at most $n<p$.

Set $m=\lcm(p+1,p-1)$ and take $\pi_0^m=p$ over
a finite unramified extension of $\Q_p$ containing
the $m$th roots of unity and large enough to split
the separable residue polynomials used below.
This is possible by extending the finite residue
field and using $p\nmid m$. By Eisenstein there is
an automorphism fixing this unramified part and
taking $\pi_0$ to $\zeta_m\pi_0$ for a primitive
$m$th root of unity $\zeta_m$. The roots of
$P(x^2)$ of nonzero reduction are already in the
unramified part by Hensel's lemma. Put
$\varpi=\pi_0^{m/(2l)}$. Then
\[
         p^{-1}P(\varpi^2 Z^2)\equiv u+v Z^{2l}
                                      \pmod{\pi_0}
\]
with $u,v$ units, since $\varpi^{2l}=p$.
The $2l$ nonzero simple residue roots lift to give
the remaining roots $\varpi Z$. Under the automorphism
the reductions of these roots divided by $\varpi$
are permuted by multiplication by the reduction
of $\zeta_m^{m/(2l)}$, of order $2l$.
This proves the claimed action for both signs at
once. Restrict to the splitting field of the pair
over $\Q$ in this local realization. The automorphism
can be extended to any common splitting field under
consideration.

The $l$th power on this family changes $l$ signs
and fixes all the squares. Indeed negation on the cycle
commutes with the cycle and acts there as its unique
power of order two.

\subsection{Signed permutation representations}

Work in a common splitting field for any finite
collection of orders. For one order let $x_i>0$ be
its positive roots. On a formal rational basis $e_i$
use the signed permutation representation corresponding
to the action on $\pm x_i$. We show irreducibility
by finding a diagonal action with both signs for
$n\ge2$.

For $n\ge4$ choose $n<p<2n-1$, so the power just
constructed changes a nonempty proper set of signs.
For $n\ge26$ one can take $n<p<6n/5$ by
Nagura \cite[p.~177]{Nagura}. For $4\le n\le25$
take the first prime exceeding $n$, one of
$5,7,11,13,17,19,23,29$.
For $n=2,3$ we give reductions modulo primes where
the polynomial of squares splits completely. The last
column gives the quadratic characters of those roots.
\begin{center}
\begin{tabular}{rrrll}
\toprule
$n$&$\epsilon$&$p$&roots of $P_{n,\epsilon}$&signs\\
\midrule
2&$-1$&19&$8,17$&$-,+$\\
2&$1$&13&$11,12$&$-,+$\\
3&$-1$&23&$2,6,7$&$+,+,-$\\
3&$1$&29&$2,20,28$&$-,+,+$\\
\bottomrule
\end{tabular}
\end{center}
These entries follow by substitution and raising to
the power $(p-1)/2$ modulo $p$. Frobenius in the
unramified extension containing the lifted square
roots acts by the displayed signs, by simplicity of
the reduction.

The kernel of the action on the squares acts diagonally.
Its characters on the $n$ axes are pairwise distinct
since conjugation by $S_n$ gives all permutations of
a sign pattern with both signs. Averaging against each
character projects onto its axis. Any nonzero invariant
subspace thus contains an axis, hence all by transitivity.
The map $e_i\mapsto x_i$ into the splitting field is
equivariant and nonzero, so is injective. This also
holds in dimension one.

\begin{proof}[Proof of Theorem~\ref{thm:galois}]
The representations of different dimensions are
inequivalent. For the two of the same dimension $n\ge2$
the simultaneous cycle has orders of action $p+1$
and $p-1$, taking $p=3,5$ when $n=2,3$ respectively.
The order of a signed permutation matrix is its order
on the signed basis vectors. In dimension one the
positive roots $1,\sqrt3$ afford distinct characters.
Thus all the irreducible images form a direct sum.
Indeed if a new image met a previous direct sum
nontrivially it would be contained in that sum,
and projection onto some summand would give an
isomorphism. This proves the independence.
\end{proof}

\section{Measuring a zero by a small area}\label{sec:area}

A density of Taylor data in height is unavailable.
We therefore first replace the count itself by
inequalities on a finite vector at a single point.
The same replacement will work for the random product
and in height.

\subsection{Removing points far from the minimum}

Fix a small neighbourhood of $a=0,z=e$ in which
the preceding cost results apply. On good rectangles
any counted point has, by Lemma~\ref{lem:compact},
\[
   0\le a\le C_4,\qquad e\Re z\ge1,\quad |z|\ll1,\qquad
                   (U_0,U_1)=(z/R,z+O(\eta)).
\]
Outside the neighbourhood the frequency of such points
is $O(\exp(-(C+c_9)N))$ for some $c_9>0$.
Here is the argument on the torus. The low linear
test corresponding to $\e^a$ times the affine
maximizer at $\e^a z$ in \eqref{eq:power} has, at
these coordinates, value minus log integral at least
\[
          N\big(C|\e^a z|^\gamma-o(1)\big).
\]
Indeed the test is $N P\cdot U$ with all higher
coefficients zero. Its coefficients are bounded and
its linear coefficient is bounded away from zero
uniformly on this compact set. Apply Lemma~\ref{lem:smooth}.
There is a fixed gap in $|\e^a z|$ above one.
A grid of mesh $D^{-3}$ in position and in $z$ on
a cell costs only a power of $D$. Moving to the grid
changes $U_i$ by $O(RD^{-3})$ for $i=0,1$ by
$X_i'=X_{i+1}-RX_i$, and the limiting tests and
objectives vary uniformly continuously. Apply Markov's
inequality to the exponentials at the grid points.
The bound $O(N)$ for the cell count absorbs any
multiplicities and the probability of a bad cell can
be chosen with a larger rate. In height we justify
this argument for the same tests in
Section~\ref{sec:heights}. It will apply also in
\eqref{eq:wide}.

Thus we may count on the exact solution branch
of Lemma~\ref{lem:compact} within the neighbourhood.
The rule \eqref{eq:label} agrees there after shrinking
the neighbourhood. All errors just discarded have
a fixed gap in exponential rate even in comparison
with a specified term of \eqref{eq:equivphi} at a
lift in $\cL_r$.

\subsection{The local change of area}

Take $\tau>0$ tending to zero slowly with $\tau^{-1}$
bounded by a fixed power of $D$. In height we will
choose its rate in Section~\ref{sec:transfer}.
Near a zero of $A_r$, consider the condition
\begin{equation}\label{eq:smallA}
                           |A_r|\le\tau q .
\end{equation}
By Lemma~\ref{lem:slope} the map $A_r$ is injective
on a disc of any sufficiently large fixed multiple
of $\tau/D$ about that zero. Indeed the variation of
the derivative there is $o(Dq)$ and integrating along
a segment compares increments with those of the
linear map. By Rouch\'e the image contains the disc
in \eqref{eq:smallA}. Conversely at any point satisfying
\eqref{eq:smallA} in the indicated compact sets the
same estimates give a unique zero within $C_{23}\tau/D$.
Use the estimates on a larger fixed multiple of this
disc so that two zeros cannot share a point of
\eqref{eq:smallA}. The area of the local inverse image
is, with $z$ at the zero,
\[
               (1+o(1))\frac{\pi\tau^2}{D^2|z|^2}.
\]
Indeed the real Jacobian of $A_r$ is $|A'_r|^2$.
The change of $g$ between the centre of measurement
and the zero is
\begin{equation}\label{eq:valuemargin}
       O(\tau R\sqrt T/D)=O(\tau\eta\, T/N),
\end{equation}
using the bound for $v$. The changes of $a$ and the
$U_j$ are $O(R\tau/D)=O(\tau/N)$.

Consequently the frequency, up to a relative $o(1)$
in the area weights and an exponentially smaller
additive error, is bounded above and below by
integrating
\begin{equation}\label{eq:area}
          \frac{D^2 |z|^2}{\pi\tau^2}\,
              \one_{\{|A_r|\le\tau q\}}
\end{equation}
over $\sigma$ and averaging over height or on the
torus, with the tests at the point of integration.
The following conventions specify the bounds.
\begin{itemize}
\item Enlarge the strip by $C_{23}\tau/D$ for the
upper bound and shrink it by that amount for the lower.
For \eqref{eq:tails} move the boundary in $\Re z$ by
$O(\tau\eta/N)$ in the favourable or adverse direction.
For \eqref{eq:phase} the change of the relative
radius is $O(\tau\eta\,T/N)$, since the quotient
is bounded there. Use only the lifts under consideration
when restricting to a given lift.
\item Keep fixed interior and exterior neighbourhoods
of the minimum and compact balls for $W$. For an upper
bound the ball must contain all the good-cell values
with a margin. For a lower bound it need only contain
the means with a margin. The control constants can
be fixed first to give the required exceptional rate.
The equations in Section~\ref{sec:cost} apply on the
neighbourhood of their bounded limiting solutions,
independently of the final enlargement of the ball for
the integral. The root estimates on each fixed ball
then hold for all sufficiently large $D$.
\item In height enlarge and shrink the ordinate
interval by fixed margins. For the upper bound every
zero with one sufficiently enlarged good neighbourhood
contributes its full inverse area. For the lower
bound integrate only at good centres. The inverse areas
used for the same zero are all contained in its one
local inverse image, since their centres are within
$C_{23}\tau/D$ of the zero and the logarithms agree.
One may drop the good-centre restriction for the
resulting tests on bounded data at a cost of at most
a power of $D$ times $\e^{-A_1N}$ in the average.
Indices without a good neighbourhood have the
second-moment bound after Lemma~\ref{lem:cells}.
The change in normalization from the enlarged interval
is $1+O(1/Y)$, and even an absolute error polynomial
in $D$ divided by $Y$ is negligible since $N=o(L)$.
On the torus integrate over a long interval and use
stationarity, then let its length tend to infinity
at fixed $D$.
\end{itemize}

These bounds also apply with restrictions on the
coordinates recording depth, excess and imaginary
part, moving their boundaries by the same errors.
For $\sqrt N(W-W_*)$ the change is $o(1)$ by
Proposition~\ref{prop:system}. The constant multiplying
$\tau q$ in \eqref{eq:smallA} may be changed to
$1+o(1)$ with only a relative $o(1)$ effect on the
area normalization.

\section{Evaluation of the count on the random product}
\label{sec:integral}

We evaluate the area bounds of Section~\ref{sec:area}.
At fixed $z,W$ the condition \eqref{eq:smallA} is
a disc in $U_1$ of radius $\tau q/H=\tau/N$ about
$z+\eta V_r(z,W)$. The change $U_0=z/R$ brings the
factor $R^{-2}$. Thus the volume of the disc times
the change of area times the weight in \eqref{eq:area}
is just $|z|^2$ since $D=RN$. By \eqref{eq:marginal}
the resulting density in $\sigma,z$ near the minimum is
\begin{equation}\label{eq:base}
    (1+o(1))\frac{N^2}{(2\pi)^2\sqrt{\det K}}\,
               \exp(-N j_r(a,z))\dd\sigma\area(z)
               \qquad(a\to0,\ z\to e).
\end{equation}
On the whole fixed neighbourhood it is bounded by a
constant times this expression. We use $dA$ for planar
Lebesgue measure. Keeping the free coordinates on
their central scale also gives the conditional Gaussian
in Section~\ref{sec:cost}.

\subsection{No phase restriction}

In \eqref{eq:base} make the three changes of variables
in \eqref{eq:marks}. By \eqref{eq:derivatives} the cost
minus $J_r(y_r)$ tends on compact sets to
$x_1+x_2+x_3^2/2$ in these three variables. Indeed
one may first decrease $a$ to zero, then $e\Re z$
to one, and then use the vanishing transverse derivative
at the minimum. The same path bounds the exponential
relative to its maximum by
$C_{24}\exp(-c(|x_1|+|x_2|+x_3^2))$ on the domain
with the small margins. The first two lower endpoints
change by $o(1)$ under these margins. The integral
therefore contributes
\[
         \frac{1}{\beta D}\frac{1}{\beta N}
                         \sqrt{\frac{2\pi}{\beta N}} .
\]
Together with \eqref{eq:base} this gives \eqref{eq:equiv}
and \eqref{eq:marks}. The restriction $\sigma\le s+R/D$
places the upper endpoint of $x_1$ at $\beta R$
and makes no difference.

\subsection{A phase and its lifts}

For a lift $y\in\phi+2\pi\Z$ write
\[
       T z=e(T+uT/N)+\ii(y+vT/N).
\]
Then $u\ge0$ and, up to factors $1+o(1)$ on the radius,
\eqref{eq:phase} gives $u^2+v^2\le A^2$. Indeed
$\log(1+w)=w+O(|w|^2)$ for small complex $w$,
and $A T/N\ll q\to0$. In the bounds of
Section~\ref{sec:area} one also allows a change of
$o(1)$ in the lower bound on $u$. The discs of different
lifts are disjoint.

For $y\in\cL_r$ the centre is within $2\pi$ of $y_r$.
In the cost at depth zero and on $e\Re z=1$ the change
due to $v$ is $O(A/T+A^2/N)=o(1)$ by
\eqref{eq:derivatives}. Moving inwards in the other
two coordinates gives on bounded sets of
$D(\sigma-s),u$ the excess
$\beta D(\sigma-s)+\beta u+o(1)$ uniformly in $v$.
Throughout, the exponential is dominated relative
to $\exp(-J_r(y))$ by a constant times
$\exp(-c(D|\sigma-s|+|u|))$. After integration
in $v$ the bound acquires a factor $O(A)$.
Since $I(A)\asymp A$ for $A\ge c_0$ and
$I(A)\sim2A/\beta$ as $A\to\infty$, the tails and
the small changes to the disc and half-plane are
negligible in relative terms. For unbounded $A$ one
can also see this by using $v/A$ as a variable.
Thus each of these two lifts contributes the factor
\[
                      \frac{I(A)}{\beta D N^2}
\]
in addition to the value of the density in
\eqref{eq:base} at its centre. This proves the individual
equivalents and the laws conditional on each lift.

For the remaining lifts choose the neighbourhood so
that the second derivative along the transverse line,
in units $N/T^2$ for $J_r$, lies between
$3\beta/4$ and $5\beta/4$. There is a retained lift
at distance at most $\pi$ from the minimum and every
omitted lift is at distance at least $2\pi$. The
radius in the same units of imaginary part of $g$
is $o(1)$. Thus all omitted lifts have an extra cost
$\gg N/T^2$ compared with the best lift, also with
the margins. This dominates the logarithm of any
polynomial factor, including the number of lifts,
since $N/T^2=D^{2s-1}R^3/\alpha^2$. Outside the
neighbourhood the rate has a fixed gap as shown in
Section~\ref{sec:area}. This proves \eqref{eq:equivphi}
and the remaining conclusions of Theorem~\ref{thm:marks}
on the torus. In both calculations the conditional
Gaussian of the free coordinates is independent of
the displayed limiting variables, by the same dominated
integrals with bounded continuous tests.

In particular the logarithmic estimates follow on
the torus and the leading cost is $CN+o(N)$ by
\eqref{eq:costlimit}. All the counted zeros on good
rectangles are simple. This completes the proof
of Theorem~\ref{thm:counts} in the random model.

\section{Polynomial weights on a height interval}\label{sec:heights}

We give the comparison in height for the tests needed
here. We work first with $D=o(L)$. After an exponential
change of measure, even the small sets used for a
relative count can be compared with polynomial accuracy.
It is important to make the change using an integrable
positive weight whose average in height we can compute.

\subsection{Coordinates and tests}

Take $B_4>1$ fixed, and put
\[
      L_0=\min(L,D^{B_4}),\qquad R_0=\log L_0,\qquad
      B=1+|R_0-R| .
\]
Let $j=j_{D^{B_2}}$ in \eqref{eq:short}. At a real
centre $\sigma$ after translation take
\begin{equation}\label{eq:data}
     \cU=((\partial+R_0)^i j(\sigma))_{0\le i\le J},
     \qquad \Omega=q\sqrt N.
\end{equation}
The shift by $R_0$ allows the same Fourier radius
in every coordinate. Converting the first derivative
back to the shift by $R$ will cost only a factor $B$.
We use these data at $s-O(1/R)\le\sigma\le s+O(1/R)$.
Denote their laws in height and on the torus by
$\mu_{\rm ht},\mu_{\rm tor}$ respectively. To avoid
changing notation for each projection we may take
any larger fixed $J$ in these data, appending zeros
to linear forms.

The basic real tests $Q$ are
\begin{equation}\label{eq:linear}
             Q=\frac1q P\cdot\big((\partial+R)^i
                             j(\sigma)\big)_{0\le i\le J}
\end{equation}
with bounded coefficients. For $P$ in
\eqref{eq:extra} at $\xi=\eta$, in \eqref{eq:test},
or supported on the first two indices, the norm
of the form in \eqref{eq:data} is $O(B/q)$.
Indeed a change of size $h$ in \eqref{eq:data}
changes $(\partial+R)^i j$ by $O(B^i h)$ by the
binomial theorem. We have $B\ll R$ and
$|p_i|\ll R^{1-i}$ for $i\ge1$.
For estimates at frequency zero we can use any
$\sigma$ in the control rectangle with
$\sigma\ge s-C_{25}/R$. We can shift the centre
by any bounded imaginary part, rotating the phases
by the corresponding prime powers. This includes
the linear tests for the bounds of Lemma~\ref{lem:cells}.

For any fixed $B_3$ we may choose $B_2$ and the
precision in Lemma~\ref{lem:cells} so that
\begin{equation}\label{eq:psi}
         \Psi=\log\EE_{\rm tor}\exp Q
                      =N\cF_a(P)+O(D^{-B_3})
\end{equation}
for \eqref{eq:linear}, with the analogous estimate
on the required derivatives in $P$.
Here $\EE_{\rm tor}$ is expectation for the short
data with independent prime phases. This is
\cite[(38.3) and its proof]{PoulyExtreme} at a
single point. To see the estimate directly, bound
local suprema and their fixed derivatives by
$C_{26}R^{C_{27}}p^{-s_0}/q$ with $1/2<s_0<s$
after a small fixed decrease in the exponent.
On the omitted powers $p^d>D^{B_2}$ decrease the
exponent again to gain an arbitrarily large negative
power of $D$. This gives an arbitrarily small sum
of squared local errors. When differentiating a
log integral along the segment from one test to the
other, use the zero mean of each local error at zero
tilt and integrate the covariance from zero.
Cauchy--Schwarz over primes proves the claim.
Further fixed derivatives use products of local
suprema, with at least one error and, for first
derivatives of a log integral, a second factor by
the same centring. All bounds persist for fixed
multiples of the test. On good cells replacing the
true logarithm by $j$ in the test also costs
$O(D^{-B_3})$ by \eqref{eq:precision}.

\subsection{Positive approximation}

Set
\begin{equation}\label{eq:weight}
 \begin{aligned}
  l&=\lceil K_0 N\rceil,\qquad
              E_{2l}(x)=\sum_{i=0}^{2l}x^i/i!,\\
  d\nu_{\rm ht}&=\e^{-\Psi}E_{2l}(Q)\dd\mu_{\rm ht},
       &d\nu_{\rm tor}&=\e^{Q-\Psi}\dd\mu_{\rm tor}.
 \end{aligned}
\end{equation}
The same formulas apply before projection to the data.
Here $K_0$ is sufficiently large and fixed.
The polynomial is positive for real arguments by
Taylor's theorem for negative arguments. Its second
derivative is positive as well. On $|x|\le C_{28}N$,
for any fixed $C_{28}$ specified first, it agrees
with $\e^x$ to exponentially small relative error,
by the factorial bound for the remainder.

On the torus, with constants independent of $K_0\ge1$,
\begin{equation}\label{eq:mom}
   \EE_{\rm tor}\e^{4|Q|}\le\e^{C_{29} N},\qquad
         \|Q\|_{8l+4}\ll (1+\sqrt{K_0})N .
\end{equation}
In the first harmonics the sum of local suprema up
to $D$ is $O(N)$ and the sum of their squares above
$D$ is $O(N)$, by the prime bounds in
Lemma~\ref{lem:smooth} before tilting, using
$\exp(sx+O(|x|/R))(1+|x|)^J$ as majorant.
The higher powers cost $O(R^J/q)=o(N)$ absolutely.
Each independent centred variable bounded by $b_0$
has moment generating function at $t$ bounded by
$\cosh(t b_0)\le\exp(t^2 b_0^2/2)$ by convexity.
Integrate the tail bound for the sum above $D$ to
obtain \eqref{eq:mom}. The same proof works for
additional prime terms with total absolute bound
$O(N)$.

Fix the coefficient bounds, the range $C_{28}$ needed
for tests on the events, and the desired rate $A_2>0$
before choosing $K_0$. Increasing $K_0$ gives
\begin{equation}\label{eq:expapprox}
   \|E_{2l}(Q)-\e^Q\|_2
       \le\|\e^{|Q|}\|_4\,
          \frac{\|Q\|_{8l+4}^{2l+1}}{(2l+1)!}
                       \ll\e^{-A_2 N}
\end{equation}
on the torus. We use $\Psi\ge0$ by Jensen's inequality.
For the additional tests in Section~\ref{sec:alignment}
the untilted mean is nonnegative and the same argument
applies.

\subsection{Height and torus Fourier transforms}

Put
\begin{equation}\label{eq:frequencies}
      l_0=\lfloor c_{10} L_0/R\rfloor,\qquad
                  M=c_{11}L_0^s ,
\end{equation}
where $c_{10}>0$ is sufficiently
small and then $c_{11}>0$ sufficiently small.
We have $l_0/N\to\infty$, $\log L_0\asymp R$.
For the Fourier transform with phase $\exp(\ii\lambda
\cdot\cU)$ we claim
\begin{equation}\label{eq:compare}
 \sup_{|\lambda|\le M}\left|
      \widehat\nu_{\rm ht}(\lambda)
           -\widehat\nu_{\rm tor}(\lambda)\right|
                           \ll \e^{-A_2 N}.
\end{equation}

For the polynomial comparisons below, each factor
in $Q$ and $\lambda\cdot\cU$ is a sum of frequencies
$\log(a/b)$ with positive integer $a,b$, and both
the indices and the sums of absolute coefficients
are bounded by fixed powers of $D$. Through degree
$2l_0+4l$ both bounds are at most
$\exp(C_{30}(l_0+l)R)\le Y^{1/4}$ including the
polynomials used below, for small $c_{10}$.
For $a=b$ the term equals its torus average by unique
prime factorization. Each other term has mean
$O(Y^{-3/4})$ before multiplication by its coefficient,
since $|\log(a/b)|\gg Y^{-1/4}$. Thus the total error
is $O(Y^{-1/2})$. In particular the normalized polynomial
weight has $L^2$ norm at most $\exp(C_{31}N)$ in either
measure by \eqref{eq:mom}--\eqref{eq:expapprox}.
At frequency zero this already proves \eqref{eq:compare}
and the mass bound $\nu_{\rm ht}(\R^{2J+2})\le2$.

In either measure
\[
                     \|\cU\|_{2l_0}\ll L_0^{1-s}/R .
\]
For first powers up to $L_0$ sum absolutely using
\[
  \sum_{p\le L_0} p^{-\sigma}(1+\log(L_0/p))^J
                           \ll L_0^{1-s}/R.
\]
This follows by partial summation or dyadic division
above $\sqrt{L_0}$ with the smaller terms bounded
trivially. The loss from $\sigma\ge s-O(1/R)$ is
bounded since $R_0\asymp R$. Above $L_0$ apply
\eqref{eq:mean} to the $l_0$th power, or use
orthogonality on the torus, giving a bound
\[
 C_{32}\sqrt{l_0}
       \left(\sum_{p>L_0}p^{-2\sigma}
                 (1+\log(p/L_0))^{2J}\right)^{1/2}
                               \ll L_0^{1-s}/R .
\]
Here we used the multinomial bound $l_0!$ times the
$l_0$th power of the sum of squared coefficients.
Higher powers cost $O(R^J)$ absolutely, also acceptable.
The $L^2$ error of
the Taylor polynomial for $\exp(\ii\lambda\cdot\cU)$
of degree $l_0-1$ is therefore bounded by
\[
          (C_{33} M L_0^{1-s}/R)^{l_0}/l_0!
                                           \le 4^{-l_0}
\]
for $c_{11}$ small enough. Apply Cauchy--Schwarz with
the polynomial weight, use the comparison of polynomials,
then \eqref{eq:expapprox} to restore the torus weight.
This proves \eqref{eq:compare}.

For the grid in Section~\ref{sec:area} only frequency
zero was needed. Where the grid test applies,
$|Q|\ll N$ by the data bounds. Its positive normalized
weight is at least a constant times
$\exp((C+c_9)N)$, decreasing $c_9$ if necessary.
The sum over the grid, followed by the good-cell count
bound, proves the promised exclusion in height.
The proof of \eqref{eq:good}--\eqref{eq:far} uses
the same mass comparison for single coordinates.
Apply the area submean inequality to the positive
convex polynomial of a real part, using monotonicity
on the positive axis and its value at the threshold.

\section{A comparison at the required resolution}\label{sec:kernel}

For an ordinary discrepancy estimate an absolute error
small compared with an inverse power of $D$ might
be enough. Here the probability itself is of order
$\exp(-(C+o(1))N)$. We record the form of
\cite[Lemma~37.1]{PoulyExtreme} that preserves this
factor when removing the positive weight.

For a set $E$ of data write $E^h$ for its open
$h$-neighbourhood in the real Euclidean coordinates
\eqref{eq:data}. In this section $h$ is a smoothing
radius. Let $h,h^{-1}$ be bounded by fixed powers
of $D$ with $Mh\to\infty$.

\begin{lem}\label{lem:kernel}
Suppose $E$ lies in a ball about the origin of radius
at most a fixed power of $D$. Suppose that at every
$y\in E^h$ a test \eqref{eq:linear} with bounded
coefficients is available such that
\begin{equation}\label{eq:need}
    |Q(y)|\ll N,\qquad Q(y)-\Psi\ge W_0-O(R),
                   \qquad \|Q\|_{\rm op}\,h=o(1).
\end{equation}
Here $W_0$ is common to the set and the operator norm
is in \eqref{eq:data}. Assume $D=o(L)$ and
$\sigma=s+O(1/R)$. For every fixed $A_3>0$,
\begin{align}
   \mu_{\rm ht}(E)&\le(1+o(1))\mu_{\rm tor}(E^{2h})
                  +O(D^{-A_3}\e^{-W_0}),\label{eq:kernel1}\\
   \mu_{\rm tor}(E)&\le(1+o(1))\mu_{\rm ht}(E^{2h})
                  +O(D^{-A_3}\e^{-W_0}).\label{eq:kernel2}
\end{align}
For a single fixed test on $E$, the corresponding
inequalities for the two measures $\nu$ of
\eqref{eq:weight} hold with error $O(D^{-A_3})$
without requiring \eqref{eq:need}. On the left one
may use outer probabilities.
\end{lem}

\begin{proof}
On each fixed interval of $x=\log(D/p)$ the local
exponent in \eqref{eq:linear} is bounded in angular
$C^1$ and the local sum retains its first harmonic.
The omitted higher harmonics are negligible in $C^2$.
The block estimate in Proposition~\ref{prop:density}
therefore applies under $\nu_{\rm tor}$ at the scale
$\Omega$ in the shifted coordinates of the short sum.
The linear change to \eqref{eq:data} and its inverse
have norms bounded by a fixed power of $R$. Hence
the torus density $p$ in \eqref{eq:data}, of real
dimension $d_0=2J+2$, satisfies
\[
     \|\nabla^l p\|_\infty
        \ll_l R^{C_{34}(1+l)}\Omega^{-d_0-l}
                \ll_l D^{C_{35}}(M D^{-c_{12}})^l
\]
for fixed $l$, since $M\Omega\gg\sqrt N$.
The constants $C_{35},c_{12}>0$ are independent of $l$.
This verifies the smooth density hypothesis of the
comparison lemma. The Fourier hypothesis is
\eqref{eq:compare} and the weights agree locally with
the true exponential by \eqref{eq:need}.

For completeness, the local argument explaining the
resolution condition is as follows. Use a nonnegative
Schwartz function $K_0$ of integral one, positive
near zero, with smooth Fourier transform supported
in the unit ball. One obtains it from the squared
modulus of the Fourier transform of a smooth bump.
Set $K_M(x)=M^{d_0}K_0(Mx)$ and truncate at $|x|\le h$.
The truncated kernel lies between
$K_M(x)(1-|x|^2/h^2)$ and $K_M(x)$.
Both full kernels have Fourier support in the ball
of radius $M$ and Fourier $L^1$ norms $O(M^{d_0})$.
At $y$ the integrals of either full kernel against
the two tilted measures agree up to any prescribed
inverse power of $D$ by \eqref{eq:compare}.
For the torus density the difference of the two
bounds is
\[
         (Mh)^{-2}\int |x|^2 K_0(x)p(y+x/M)\dd x .
\]
The integral without the prefactor is bounded by
a fixed multiple of the local truncated convolution
plus $O(D^{-A_4})$ for arbitrary fixed $A_4$.
Indeed take the Taylor polynomial of $p(y+x/M)$
of degree $l-1$. The remainder is
$O_l(D^{C_{35}-c_{12}l}|x|^l)$. For such polynomials
the integral of the absolute value against $|x|^2 K_0$
is bounded by a constant times the integral against
$K_0$ on $|x|\le1$, by equivalence of norms in
finite dimension. Return to the nonnegative density
in the second integral and take $l$ large.
Since $Mh\to\infty$, this gives a relative $o(1)$
error plus an arbitrary polynomial saving for the
two truncated convolutions.

For a fixed test one may already integrate over
$y\in E^h$ to compare the weighted measures. For
varying tests first remove the weights in each
truncated convolution. They are uniformly equivalent
to $\exp(Q(y)-\Psi)$ there, whose reciprocal is
at most a polynomial times $\exp(-W_0)$. The resulting
inequality at $y$ no longer depends on the choice of
test. Integrate over $E^h$, absorbing its volume in
the polynomial saving. Points of $E$ contribute
$1+o(1)$ of the kernel mass, and points off $E^{2h}$
contribute zero. This proves the two assertions,
also for arbitrary sets on the left using the integrated
kernel as a measurable majorant.
\end{proof}

We will also use the inequalities with bounded
positive factors in place of $1+o(1)$ when $Mh$ is
a sufficiently large fixed constant. Indeed the
relative error before removing the weights is
$O((Mh)^{-2})$, which we can make smaller than $1/4$
after fixing the polynomial savings and Taylor degree.
The truncated mass is then bounded below by a positive
constant. The hypothesis on the variation of $Q$
will still hold.

\section{Transferring the areas and the marks}\label{sec:transfer}

We can now prove the relative estimates in height.
Assume \eqref{eq:fine}. With \eqref{eq:frequencies}
we have $Mq/R\to\infty$, including when the cap
$L_0=D^{B_4}$ applies. Choose $\tau\to0$ slowly
enough that $M\tau q/R\to\infty$, then take
\begin{equation}\label{eq:resolution}
                 Mh\to\infty,\qquad h=o(\tau q/R).
\end{equation}
We may require $h^{-1},\tau^{-1}$ to be bounded by
fixed powers of $D$. All powers of accuracy in
\eqref{eq:precision} and \eqref{eq:psi} can be fixed
before the small constants in \eqref{eq:frequencies},
since $M$ is bounded by a known power of $D$.

\subsection{How far can the Taylor data move?}

Work at fixed $\sigma$ in the small neighbourhood of
Section~\ref{sec:area}. For good cells with short data
within $2h$ of one another the corresponding changes
in the untruncated data are
\begin{equation}\label{eq:changes}
   |\Delta z|=O(h/T)=o(\tau/N),\qquad
   |\Delta U_i|\ll B^i h/H=o(\tau R^{i-1}/N),
          \qquad |\Delta g'|\ll Rh .
\end{equation}
The same bounds hold when one of the points is itself
calculated from short data. They follow from the binomial change of shift after
\eqref{eq:linear}, $B\ll R$ and \eqref{eq:precision}. The branch equation now gives
\begin{equation}\label{eq:changeA}
       |\Delta A_r|
           \ll Rh+R\sqrt T\left(h/T+
           \sum_{i=2}^k\frac{\eta^{i-2}}{R^{i-1}}
                         \frac{R^i h}{H}\right)
                    \ll Rh=o(\tau q).
\end{equation}
Thus the tube \eqref{eq:smallA} changes only by
a relative $o(1)$ of its radius. The changes of
the lower threshold and the boundary for a specified
lift are $o(1/N)$ in the $z$ coordinate. They are
admissible in the integrals of Section~\ref{sec:integral},
also when $A$ stays bounded. In particular an
enlargement may change the lower boundary there by
$o(1)$ in $u$, whether or not it is as small as the
original error in \eqref{eq:valuemargin}.

\subsection{A uniform exponent for the comparison}

Use the test \eqref{eq:test} at the data before
perturbation. Its excess is at least $N j_r(a,z)-O(1)$
by \eqref{eq:witness}, also for the short sum by
\eqref{eq:psi} and \eqref{eq:precision}. On the
$2h$-neighbourhood the same test loses only $o(1)$
by its norm bound and \eqref{eq:resolution}. Its
absolute value is $O(N)$ throughout, by compactness
in the $U$ variables.

For the count without a phase use $W_0=J_r(y_r)$
in \eqref{eq:need}. Indeed decreasing depth and
moving to the boundary in modulus decrease the cost
up to $O(1)$ for the margins, by \eqref{eq:derivatives}.
For a given retained lift use $W_0=J_r(y)$ separately.
Its imaginary allowance changes the cost on the
boundary by $O(A/T+A^2/N)=o(1)$, as already proved.
For all other lifts together take the best retained
cost. The comparison of squared distances in
Section~\ref{sec:integral} applies before and after
the perturbation. This gives \eqref{eq:need} at
every point needed in Lemma~\ref{lem:kernel}, including
those obtained from data off their tilted means.
For the comparison the test is a function only of
the short data once its coefficients are chosen.

\subsection{The two bounds}

For the upper bound apply \eqref{eq:kernel1} to
the image in short data of the good-centre event for
the upper area integral. Apart from the bad torus
cells, its $2h$-neighbourhood satisfies the corresponding
torus tests with the small changes just proved.
For the lower bound start from the torus tests
with additional interior margins and apply
\eqref{eq:kernel2}. Take the margins large enough
to dominate \eqref{eq:changes}--\eqref{eq:changeA},
while retaining $o(1)$ changes in the scaled value
variables and in the relative tube radius. The
neighbourhood on good cells in height is then contained
in the lower area event. In both directions one may
use slightly larger and smaller fixed compact sets
for the variables away from the minimum. The error
of excluding bad cells is exponentially smaller than
the answer, even after the polynomial factor in
\eqref{eq:area}.

Integrate these inequalities in $\sigma$. Equivalently
one may bound each section of the measurable area
event by the explicit enlarged event in the other
model, using the outer form of the comparison.
The factor $|z|^2$ is bounded and tends to one
in the integrals. To justify this in height first
compare with the restriction $|z-e|\ge\epsilon$
for any small fixed $\epsilon>0$. Its torus integral
after enlargement is exponentially smaller by
\eqref{eq:derivatives}. On the complementary region
the factor is $1+O(\epsilon)$ and we may let
$\epsilon\downarrow0$. The errors $D^{-A_3}\e^{-W_0}$
are negligible by taking $A_3$ large enough for
the polynomial prefactors. This proves the two
equivalents with their constants, including the
separate terms for a retained lift.

For the laws, restrict the scaled variables in
Theorem~\ref{thm:marks} to rectangles with boundary
of limiting probability zero, shrinking or enlarging
as above. By \eqref{eq:changes} and
Proposition~\ref{prop:system}, at any fixed $J$,
\[
       \sqrt N\,|\Delta(W-W_*(a,z))|=o(1).
\]
The same comparison therefore yields in height the
joint limit of these marks and the free Gaussian in
Section~\ref{sec:cost}. Finally the upper bound
$\sigma\le s+R/D$ can be kept with the same margins,
and the simplicity assertion follows from
Lemma~\ref{lem:slope}. This proves
Theorem~\ref{thm:marks} and the relative part of
Theorem~\ref{thm:counts}.

\section{Counts up to a small fraction of the logarithm}
\label{sec:fraction}

We prove \eqref{eq:wide1}--\eqref{eq:wide2}.
For the second estimate let $A=\lambda R$ with
$\lambda$ in the stated compact set. Define $W_0$
on branch $r$ to be the corresponding minimum cost,
over the continuum or over the two lifts. The choice
$D=\kappa L$ no longer gives \eqref{eq:resolution}.
To obtain the
logarithmic precision, we thicken the small preimage
used in Section~\ref{sec:area}. The comparison now
costs a constant factor and moving the boundaries
can change the count by an exponential factor.

\subsection{A fixed inequality}

We use the observation of \cite[Section~43.3]{PoulyExtreme}.
If a fixed inequality holds eventually along every
allowed sequence with $D,Y\to\infty$ and $D/L\to0$,
there is some fixed $\kappa>0$ such that it holds
for all sufficiently large parameters with
$D/L\le\kappa$. Otherwise take failures with
$D,Y\ge j$ and $D/L\le1/j$. A finite number of
inequalities may be imposed in this way. Each must
have its constants fixed first. In particular we
do not apply this reasoning to a conclusion with a
vanishing relative error.

The probability bound of Lemma~\ref{lem:cells} is one
such inequality, with all parameters of goodness fixed,
using a slightly larger rate initially if necessary.
The mass bound by two for the measures in
\eqref{eq:weight} at frequency zero is another, taking
a supremum over all the required tests. The constant
$K_0$ has been fixed and neither the test nor its
mass uses $l_0$ or $M$. Include also the tests of
Section~\ref{sec:alignment} in this mass bound.
We will apply the same observation directly to
\eqref{eq:wide1}--\eqref{eq:wide2} with the constants
in the error bounds fixed. Thus we may prove those
bounds along sequences with $D=o(L)$.

\subsection{An upper bound retaining the cost}

We may discard the points outside a small neighbourhood
of the minimum as in Section~\ref{sec:area}.
At each remaining counted point the test
\eqref{eq:test} gives excess over the log integral at
least
\begin{equation}\label{eq:retain}
            N j_r(a,z)+c_8 N R^{1-J}|W-W_*|^2-o(1).
\end{equation}
The cost in the first term is at least $W_0-O(1)$
by \eqref{eq:derivatives} and the comparison of lifts
in Section~\ref{sec:transfer}.

To apply the mass bound, take grids of mesh $D^{-B_5}$
in the cell positions and in the real coefficients
of the test, with $B_5$ fixed sufficiently large.
There are polynomially many tests. Moving position
changes the actual shifted coordinates by
$O(RH D^{-B_5})$, by \eqref{eq:good}. The short sum
and the test may then be evaluated at the grid position
by \eqref{eq:precision}. The log integral changes
by $o(1)$ when both position and coefficients are
moved. One direct bound is that the short sum and
its first derivatives have suprema bounded by a fixed
power of $D$ by absolute summation, on the torus
as well as in height. Thus take $B_5$ larger than
the powers in this bound after including the factor
$1/q$ and the binomial coefficients. The changes
in the exponents can be made $o(1)$ uniformly and
the same holds for the log integrals. Enlarge the
coefficient bounds by fixed factors for the grids.

On the detected event the test is $O(N)$, so
$E_{2l}(Q)\sim\e^Q$ there with error depending only
on $D$. Apply the mass bound and sum over the grids.
The cell count bound is $O(N)$ and indices may be
counted by averaging over translations of a fixed
cell with margins. Including the exceptional estimate
gives the upper bound $\exp(-W_0+O(R))$ per unit
height. The same argument retains any extra lower
bound for \eqref{eq:retain} up to the grid loss.

\subsection{A thicker preimage}

Assume now $D=o(L)$ and take, in this order,
sufficiently large fixed $K_1,K_2$ and
\[
               h=K_1/M,\qquad \tau=K_2(1+Rh/q).
\]
We have $Bh/q=o(1)$ since
$(1+\log(L_0/D))(D/L_0)^s\to0$. In particular
$\tau=o(R)$, while $Rh/q\ll 1+R(D/L)^s$.
This little $o$ is used only along the present sequences.
In \eqref{eq:need}, any loss $O(\tau)$ below can thus
be bounded eventually by $R$ for every fixed choice of
$K_1,K_2$. We may fix the polynomial savings $A_3,A_4$
of the kernel argument first, then take $K_1$ large
for its bounded-factor form, and finally choose $K_2$.
Keep the upper and lower area bounds of
Section~\ref{sec:area} with this $\tau$, now bounded
below. We explain the precision in each step.

\begin{enumerate}
\item The slope estimates still hold on discs
of radius a fixed multiple of $\tau/D$, since this
is $O(R/D)$. The discs in $U_1$ have radius $\tau/N$.
The change of area still has relative error $o(1)$.
Moving from the centre to the zero requires margins
$O(\tau)$ in $D(\sigma-s)$ and $O(\tau\eta)$ in
the value variable $N(z-e)$.
\item When smoothing as in Section~\ref{sec:transfer},
the changes in $N z$ and $A_r$ are
$O(Rh/q)$ and $O(Rh)$ by the same binomial bounds.
Choose $K_2$ so the last is at most $\tau q/4$.
Thus the inner and outer discs for the area bounds
differ from the original one by at most fixed factors
in radius. The extra value margins in units $N$
are $O(\tau)$. For a phase test these margins
are $o(A)$.
\item The perturbation by the disc in $U_1$ costs
$O(\tau)$ in \eqref{eq:cancel} and \eqref{eq:witness}.
Since $\tau/\sqrt N=o(1)$, the density calculation
\eqref{eq:marginal} remains valid up to
$\exp(O(\tau))$, with both bounds near the minimum.
The lower bound follows already with $w'$ in a fixed
ball with interior and using the local limit there.
The tests on the enlarged sets satisfy
\eqref{eq:need} with the allowed loss $O(R)$.
In particular their variation on the smoothing
neighbourhoods is $O(Bh/q)=o(1)$. The bounded-factor
version of Lemma~\ref{lem:kernel} therefore applies.
\end{enumerate}

In the upper torus integral the two lower endpoints
in $D(\sigma-s)$ and $N(e\Re z-1)$ can move by
$O(\tau)$. The positive bounded derivatives in
\eqref{eq:derivatives} bound the extra factor by
$\exp(O(\tau))$ in the calculation of
Section~\ref{sec:integral}. On a retained lift the
change in the transverse cost at the edge over the
expanded diameter remains $O(R/T+R^2/N)=o(1)$.
The other lifts are negligible by the same extra
cost $\gg N/T^2$ relative to the best. All polynomial
savings in the kernel comparison can be fixed large
enough in advance, since $\exp(O(\tau))=D^{o(1)}$.

For a lower integral restrict $D(\sigma-s)$ and
$N(e\Re z-1)$ each to a unit interval starting
at $K_3\tau$ with $K_3$ sufficiently large and fixed.
These intervals meet the required interior margins
and the upper depth cutoff $R$. Take $\Im z$ within
$1/\sqrt N$ of the minimum in the free calculation.
With a phase test use the best lift $y$ and take
$|N(\Im z-y/T)|\le A/3$. Since $\tau=o(A)$ this
leaves room in the disc for all margins. Restrict the
disc in $U_1$ to half its radius. The torus integrals
on these sets are at least the respective right sides
of \eqref{eq:equiv} and \eqref{eq:equivphi} times
$\exp(-O(\tau))$, by the density estimate and the same
derivative bounds. The error terms of the comparison
and the discarded cells are again negligible.

We have proved the desired two inequalities along
every sequence with $D=o(L)$, so they hold in
\eqref{eq:wide} after fixing a sufficiently small
$\kappa$. This completes the proof of
Theorem~\ref{thm:counts}.

\subsection{Concentration at this precision}

We record what the argument still gives in the larger
range. In either setting on each branch, outside a
relative $o(1)$ of the count,
\begin{align}
    D(\Re w-s)+N(e\Re z-1)&\ll R,\label{eq:coarse}\\
              |W-W_*(a,z)|&\ll R^{J/2}/\sqrt N .
                                             \label{eq:coarseW}
\end{align}
Without the phase constraint
$|\Im z-y_r/T|\ll \sqrt{R/N}$. With the constraint
only the two retained lifts need be considered.
Indeed \eqref{eq:retain} and \eqref{eq:derivatives}
give an arbitrarily large fixed multiple of $R$
in additional cost when these bounds with sufficiently
large constants fail. This absorbs both losses of
size $O(R)$ in the log count. For omitted lifts use
the larger gap in Section~\ref{sec:integral}.
The argument for the upper bound is valid for every
$A$ in \eqref{eq:phase}. When \eqref{eq:fine} holds
the matching lower bound for that purpose follows
from \eqref{eq:equivphi} for all such $A$. On the
torus use the same grid with true exponential weights,
or the density bounds directly.

\section{The displacement of a zero and of its threshold}
\label{sec:track}

We turn to \eqref{eq:adaptive}. For this test the
position and the value should be estimated together.
When the zero moves to the right, the required
logarithmic modulus decreases. The term giving this
change also occurs in a derivative coordinate that
we can measure more accurately than the logarithmic
modulus alone.

\subsection{Uniform bounds}

Use the compact interval and margins of
Section~\ref{sec:adaptive}. Linear extension at
the ends preserves boundedness of $d_D,d_D',1/d_D$
on sufficiently small margins. In this section at
a centre with real part $\sigma$ suppress all
subscripts $\sigma$ on $D,R,N,q,H,T,\eta,\ell$.
Thus the scales in each pointwise calculation are
the local ones. Across the interval, $D,R,N$ stay
comparable to the common scales with those names.

One choice of good cells suffices on the entire
interval. Use the analytic approximation from
Lemma~\ref{lem:cells} at the left endpoint, and
take the shifted coordinate bounds on $O(R)$
strips of width $1/R$ with the corresponding
parameters at their left ends. We only need
\eqref{eq:good}, with fixed extra orders, on
these strips. There $H$ changes by at most a
constant factor and the changes of shift are
bounded, so binomial expansion gives \eqref{eq:good}
in the local units. The rates on the strips can
all be chosen larger than any fixed multiple of the
common $N$ before summing. A single cutoff for the
short sum can be used throughout, a large fixed power
of the common $D$. All bounds at a fixed power cutoff
in Sections~\ref{sec:cells} and \ref{sec:heights}
allow bounded factors in that cutoff. In particular
the cost of discarding bad cells, also with the second
moment of the count, can have any fixed exponential
rate needed below.

All the local estimates in Sections~\ref{sec:roots}--%
\ref{sec:selection} apply, at $s=\sigma,a=0$.
The limiting solutions vary smoothly with $\sigma$
by the positive Hessian and Lemma~\ref{lem:smooth}.
The bounds are uniform on the compact set. The
logarithmic derivative of the threshold, with
the parameter varying, satisfies
\begin{equation}\label{eq:derT}
  \frac{d}{d\sigma}\log T_\sigma
     =-R_\sigma+
       (1-\sigma-2/R_\sigma)d_D'(\sigma)/d_D(\sigma)
     =-R_\sigma+O(1).
\end{equation}
In particular at a displacement $b$ with $R|b|=o(1)$
\begin{equation}\label{eq:shiftT}
       T_{\sigma+\Re b}/T
             =1-R\Re b+O(|b|+R^2|b|^2).
\end{equation}
This uses only the bounded first derivative in
\eqref{eq:scaleprofile}.

\subsection{A larger disc in the slope}

For now restrict to $|z-e|\le 2R^{-2}$ and the usual
compact ball of $W$. We justify this localization in
Section~\ref{sec:profiles}. With the scales at the
point of measurement put
\begin{equation}\label{eq:offset}
       d=U_1-z-\eta V_r(z,W)=A_r/H,\qquad
                |d|\le \tau R/N ,
\end{equation}
where $\tau\to0$ slowly. Thus $|A_r|\le\tau Rq$.
When finding the zero in a disc about the measuring
point, \emph{freeze} these scales there so that $A_r$
is holomorphic. Lemma~\ref{lem:slope} supplies a unique
zero on this branch at displacement $b=O(\tau/N)$.
The zero is one of $F^{(k)}$ and the label does not
change in using the scales at that zero, since those
scales differ by factors $1+o(1)$ and the labels
have a fixed gap. Taylor expansion gives
\begin{align}
     Rb &=d/z+O(|d|/R+R|d|^2),\label{eq:db}\\
       (g(w+b)-g(w))/T&=O(\eta|d|).\label{eq:dg}
\end{align}
Indeed $|b|\ll |d|/R$ by the derivative bound with
a relative $o(1)$ variation, and the second derivative
of $A_r$ is $O(R^3 H)$. The second estimate uses
$g'=O(R\sqrt T)$ throughout the small disc.

The area assigned to the zero by \eqref{eq:offset}
is $(1+o(1))\pi\tau^2/N^2$. For the converse
inclusion, at any centre within $2\tau/N$ of a
counted zero, use the parameters at that centre.
The slope equation with these parameters still
vanishes at the given zero on the same branch.
The root estimates apply throughout the disc since
the scaled coordinates change by $o(1)$, using
the bounds on the next derivatives. Thus
$|d|=(1+o(1))R|b|$ uniformly. The measuring sets
lie between concentric discs of radii
$(1+o(1))\tau/N$, with $N$ at the zero, and
cannot overlap for different zeros on the branch
by local injectivity with frozen parameters.
This proves the area assertion without treating
a map with varying real parameter as holomorphic.
As before we use inner and outer margins for the
compact sets, good cells and height endpoints.
For $|z-e|$ we may, for example, use $R^{-2}/2$
and $2R^{-2}$ as inner and outer cutoffs.

\subsection{The coordinate that records the inequality}

Define
\[
                 \widehat z=z+\Re d .
\]
In units of $T/N$ the logarithmic excess at the zero is
\begin{equation}\label{eq:tracking}
 \frac{N}{T}\big(e\Re g(w+b)-T_{\sigma+\Re b}\big)
        =N(e\Re\widehat z-1)+O(\tau).
\end{equation}
In fact \eqref{eq:shiftT} adds $N\Re(d/z)$
to the excess at the centre to within $O(\tau)$
by \eqref{eq:db}. We used $N|d|/R\le\tau$ and
$NR|d|^2=o(\tau)$. Replacing $1/z$ by $e$ costs
$O(N|d|/R^2)$, and \eqref{eq:dg} costs
$O(N\eta|d|)=o(\tau)$, also for the imaginary part.

Thus take
\[
            u=N(e\Re\widehat z-1),\qquad
                  v=N(\Im\widehat z-y/T)
\]
for a lift $y\in\phi+2\pi\Z$. We require $u\ge0$,
with margins $O(\tau)$. For \eqref{eq:mobiledisc}
also take $u^2+v^2\le(\lambda R)^2$, and for
\eqref{eq:mobilearc} take $|v|\le\lambda R$,
with relative margins $o(1)$ on the radii.
These follow by the logarithm calculation of
Section~\ref{sec:integral} since
$q_{\sigma+\Re b}/q_\sigma=1+o(1)$.
The arc puts no upper bound on $u$.

\subsection{The cost in these coordinates}

The change from $(z,d)$ to $(\widehat z,d)$ has
real Jacobian one. The data to be tested are
\begin{equation}\label{eq:trackdata}
 U_0=(\widehat z-\Re d)/R,\qquad
 U_1=\widehat z+\eta V_r(\widehat z-\Re d,W)+\ii\Im d.
\end{equation}
Take the tangent test at $\widehat z$.
Relative to $B_r(\widehat z,W)$ the change in the
exponent, also for the modified test \eqref{eq:test},
is at most
\[
    O\big(N|d|(1/R+\eta+|\Im p_1|)\big)=O(\tau).
\]
Indeed $|\Im p_1|\ll R^{-2}+\eta$ by the symmetry at
$\xi=0,z=e$ and Proposition~\ref{prop:system}.
The change of either low coordinate after multiplication
by $\sqrt N$ is $o(1)$. Therefore \eqref{eq:marginal}
and \eqref{eq:witness} apply with the new centre.
In the area calculation the three factors
\[
           \frac{N^2}{\pi\tau^2},\qquad R^{-2},
                     \qquad \pi\tau^2 R^2/N^2
\]
multiply to one. They come from the inverse area,
the change in $U_0$ and the disc in $d$. This recovers
\eqref{eq:base} with $a=0$ and $\widehat z$ in place
of $z$.

\section{Frequencies per unit of real part}\label{sec:profiles}

Restore subscripts where needed to indicate variation
of the scales. Define $W_r(\sigma)$ as the minimum
$J^*_{r,\sigma}$ without a phase test and as
$\min_{y\in\cL_{r,\sigma}}J_{r,\sigma}(y)$ with one.
We first control the variation of these functions.
This step matters if the intervals are as short as
the position errors for the larger preimages.

\subsection{Continuous centres and discrete choices}

Use the common $N=D/R$ in estimates uniform on
$\cI_0$. At fixed $D_\sigma$ the estimates of
Proposition~\ref{prop:system} apply with derivatives
in $\sigma$. For $R_\sigma$ varying, the first
partial derivative in $R_\sigma$ there is $o(1)$,
and $\eta_\sigma'=O(R\eta_\sigma)$ by
\eqref{eq:derT}. As a result, as functions of
$(\sigma,d)$ with $D_\sigma=dD$,
\begin{equation}\label{eq:costprofile}
           J^*_{r,\sigma}/N\longrightarrow d C(\sigma)
\end{equation}
in $C^1$ on compact sets. Here the transverse
minimizer is smooth by the positive second derivative
in \eqref{eq:derivatives}, and $N_\sigma/N\to d$
with the same precision. Along \eqref{eq:scaleprofile},
\begin{equation}\label{eq:centrespeed}
     |y_{r,\sigma}|\ll \sqrt{T_\sigma},\qquad
           |y_{r,\sigma}'|\ll R\sqrt{T_\sigma}.
\end{equation}
Indeed the minimizing transverse coordinate vanishes
at $\xi=0$. Divide it by $\eta_\sigma$ using the
integral of its $\xi$ derivative as in
Section~\ref{sec:moving}. The quotient is bounded
with bounded first derivative in $\sigma$ along
the profile.

For any fixed lift $y$ within $5\pi$ of $y_{r,\sigma}$,
Taylor's formula with integral remainder gives
\begin{equation}\label{eq:liftmove}
 \frac{J_{r,\sigma}(y)-J^*_{r,\sigma}}{N}
      =O(T_\sigma^{-2}),\qquad
 \frac{d}{d\sigma}\frac{J_{r,\sigma}(y)-J^*_{r,\sigma}}{N}
      =O(R T_\sigma^{-3/2}).
\end{equation}
The displacement in transverse coordinates is
$(y-y_{r,\sigma})/T_\sigma$ with derivative
$O(R/\sqrt{T_\sigma})$. The Hessian in the integral
is bounded with bounded derivative along the segment
at fixed interpolation parameter. This proves both
estimates. We differentiate individual levels, keeping
their labels fixed. Locally the least discrete cost is
the minimum of finitely many such smooth functions
by the comparison of lifts in Section~\ref{sec:integral}.
Consequently both $W_r$ are Lipschitz with constant
$O(N)$.

The integrand in \eqref{eq:integrated} is comparable
to $\exp(-W_r(\sigma))$ times $\sqrt N$ or $R$
respectively. It follows that its integral over $I$
is at least a constant times its supremum on $I$
divided by $N$. Intervals of length $O(\tau/N)$
removed or added at the endpoints cost a relative
$O(\tau)$, since $|I|\ge c_I/N$. This covers all the
endpoint conventions.

\subsection{Localization at the actual abscissa}

On a good cell at the zero take the true local
scales. The compactness argument of
Lemma~\ref{lem:compact} applies with $a=0$.
Outside a fixed small neighbourhood of $z=e$
the affine test of Section~\ref{sec:area} costs at
least $N_\sigma(C(\sigma)+c_7)$ for some $c_7>0$.
This exceeds $W_r(\sigma)$ by $\gg N$, also if
a particular retained lift is prescribed.
In the neighbourhood the test \eqref{eq:test} gives
the cost in \eqref{eq:retain}. On $|z-e|\ge c_8'/R^2$
for any fixed $c_8'>0$, the cost exceeds
$J^*_{r,\sigma}$ by $\gg N/R^4$, by the radial
derivative, transverse second derivative and
$y_{r,\sigma}/T_\sigma=O(\eta_\sigma)$. This also
dominates the correction in \eqref{eq:liftmove}.

Apply the grid argument of Section~\ref{sec:fraction}
with the least $W_r$ on the interval. All position
errors remain polynomially controllable by
\eqref{eq:scaleprofile} and \eqref{eq:derT}.
The modified coefficients may be gridded separately.
Only polynomial factors are lost, negligible by
the integral lower bound above. In particular the
cutoffs at order $R^{-2}$ in
Section~\ref{sec:track} are harmless.

\subsection{Integrating and transferring}

On the torus use the last calculation of
Section~\ref{sec:track} and repeat the transverse
and excess integrations of Section~\ref{sec:integral}
with no depth integral. The disc gives
$I_\sigma(\lambda R_\sigma)$, while the arc gives
$2\lambda R_\sigma/\beta_\sigma$, asymptotically
the same. All errors are uniform at each abscissa.
In particular, at the edge of the modulus condition,
on a retained lift the changes in cost through the
allowed imaginary range are $O(R/T_\sigma+R^2/N)=o(1)$.
Leaving a fixed neighbourhood, or including additional
lifts there, has the negligible costs already estimated.
This yields \eqref{eq:integrated} on the torus.

Assume $D=o(L)$ in height. In the next estimates
use local scales and write $R_0=\log L_0$,
$B=1+|R_0-R|$ as in Section~\ref{sec:heights}.
We have
\[
                 Mq/B\longrightarrow\infty
\]
uniformly, since $(L_0/D)^\sigma/(1+\log(L_0/D))$
tends to infinity. Choose a common $\tau\to0$ slowly,
and a smoothing radius at each abscissa with
\begin{equation}\label{eq:smobile}
                 Mh\to\infty,\qquad h=o(\tau q/B).
\end{equation}
As before the reciprocals can be taken polynomially
bounded. In short data distance $2h$ the changes of
the coordinates satisfy
\[
 |\Delta z|\ll h/T,\qquad
 |\Delta U_i|\ll B^i h/H,\qquad |\Delta d|\ll Rh/H .
\]
For the last bound the change in $\eta V_r$ from
$W$ is $O(\eta Bh/H)$ by Lemma~\ref{lem:compact}
and $B\ll R$. In particular the radius of
\eqref{eq:offset} changes by only a fraction $o(1)$.
The essential further estimate is
\begin{align*}
 |\Delta \Re\widehat z|
    &=|\Delta\Re(U_1-\eta V_r)|
       \ll (B+\eta R)h/H=o(\tau/N),\\
 |\Delta \Im\widehat z|&=O(h/T)=o(\tau R/N).
\end{align*}
The first bound preserves the modulus test to the
precision in \eqref{eq:tracking}. The second is
sufficient on the free scale $1/\sqrt N$ and also
on the restricted scale $R/N$. The change in $W$
is $o(1/\sqrt N)$.

Apply Lemma~\ref{lem:kernel} at each $\sigma$ as
in Section~\ref{sec:transfer}. The tests have
variation $O(Bh/q)=o(1)$ and the exponent bound
\eqref{eq:need} follows from \eqref{eq:trackdata},
\eqref{eq:witness} and the transverse estimates above.
Use $W_r(\sigma)$ for the upper and lower comparisons,
or the individual cost for a specified retained lift.
The neighbourhoods with the displayed changes are
absorbed in the torus integrations in both directions.
The area factors are polynomial, and we have proved
the required control of the endpoints. This proves
the equivalents in height.

\begin{proof}[Conclusion of Theorem~\ref{thm:adaptive}]
The bounded relative errors for sufficiently small
$\kappa$ follow by the fixed inequality argument of
Section~\ref{sec:fraction}. Fix the bounds on profiles,
the interval constant and the error tolerance first.
A failure for arbitrarily small $\kappa$ and large
parameters would give a sequence with $D=o(L)$,
including any variation of the allowed profiles.
Apply this also to the simple counts. Selection holds by the uniform gaps
in Section~\ref{sec:selection} at each real part
before integration. On the two surviving branches
for small values the free densities agree identically.
This proves the theorem.
\end{proof}

Finally the concentrations of Section~\ref{sec:fraction}
hold in local units with no depth condition, in all
the corresponding ranges of Theorem~\ref{thm:adaptive}.
Indeed the grid bound retains an arbitrarily large
multiple of $R$ in excess of $W_r(\sigma)$ on failure
of the indicated bounds with sufficiently large
constants. Use the integral lower bound above. We will
use these facts in the geometry and spacing arguments.

\section{A phase that runs around the circle}\label{sec:calibrate}

To prove Theorem~\ref{thm:prescribe}, take logarithms
in \eqref{eq:prescribe}. We need
\[
 \frac{J^*_{r,\sigma}}N
 =c+\frac1N\log\frac{\sqrt{N_\sigma/N}}
   {(2\pi)^{3/2}\beta_\sigma^{3/2}\sqrt{\det K_\sigma}\,G(\sigma)}.
\]
As a function of $(\sigma,d)$ the right side tends to
$c$ in $C^1$ on compact sets with $d>0$. By
\eqref{eq:costprofile} the left side has positive
$d$ derivative bounded away from zero near the
limiting solution. The implicit function theorem
and compactness give the asserted existence, uniqueness
and convergence. Now \eqref{eq:profilecount} follows
from Theorem~\ref{thm:adaptive}.

Suppose $e=-1$, $k\ge2$, $r=\pm h_k$. Write
$y_*=y_{r,\sigma}$. By the proof of
\eqref{eq:centrespeed} and \eqref{eq:derT},
\begin{equation}\label{eq:fast}
     y_*=(-r/2+o(1))\sqrt{T_\sigma},\qquad
           y_*'=(-1/2+o(1))R_\sigma y_*.
\end{equation}
Thus $y_*$ is strictly monotone. Split $\cI_0$
at the points $y_*=\phi+(2n+1)\pi$. A full period
has length comparable to $1/(R\sqrt{T_\sigma})$,
much larger than $1/N$. On it the relative changes
of $G$, $|y_*'|$, $N_\sigma$, $T_\sigma$, $q_\sigma$
and $\beta_\sigma$ are $o(1)$ uniformly. For the
speed this uses only the second asymptotic in
\eqref{eq:fast}.

Without a phase test, apart from a relative $o(1)$
of the points,
\[
              |\Im g(w)-y_*|\ll T_\sigma\sqrt{R/N}=o(1)
\]
by Section~\ref{sec:profiles}, where the local logarithm
is used. Each fixed fraction of a period cut out by
an arc for $y_*$ therefore has, up to an arbitrarily
small enlargement and contraction of the arc, the
mass given by \eqref{eq:profilecount}. This estimate
is uniform on the full periods. The at most two end
pieces in any fixed subinterval have negligible mass,
by including them in intervals of length
$O(1/(R\min_{\cI_0}\sqrt{T_\sigma}))$. This proves
the joint weak limit.

For shrinking arcs we must compute the contribution
of a period anew. Write $z=y-y_*$ for a lift
$y=\phi+2\pi n$. On $|z|\le A_0T_\sigma/\sqrt{N_\sigma}$
for fixed $A_0$, its term in $f_r^\phi/f_r$ is
\[
 (1+o(1))\frac{2\lambda R_\sigma\sqrt{\beta_\sigma}}
                     {\sqrt{2\pi N_\sigma}}
        \exp\left(-\frac{\beta_\sigma N_\sigma z^2}
                                {2T_\sigma^2}\right).
\]
This follows from \eqref{eq:fr}--\eqref{eq:fphi},
the transverse second derivative in \eqref{eq:derivatives}
and $I_\sigma(\lambda R_\sigma)\sim2\lambda R_\sigma/\beta_\sigma$.
On the rest of the retained range the same expression
with a fixed larger prefactor and a fixed smaller
positive coefficient in the exponent is an upper
bound. Only the central lift contributes appreciably
on each period, since $T_\sigma/\sqrt{N_\sigma}\to0$.

Use $z$ as variable, freeze the scales on the period
and then let $A_0\to\infty$. The Gaussian integral
divided by the length $2\pi$ in the $z$ variable
gives the factor
\[
    \frac{2\lambda R_\sigma\sqrt{\beta_\sigma}}
            {\sqrt{2\pi N_\sigma}}\,
    \frac{\sqrt{2\pi}T_\sigma}
             {2\pi\sqrt{\beta_\sigma N_\sigma}}
                    =\frac{\lambda q_\sigma}{\pi}.
\]
Consequently we can integrate $f_r$ times this factor
over each full period with relative error $o(1)$.
A partial period contributes at most a constant times
the estimate for a full one, by the same change of
variables. After division by $\sqrt N\e^{-cN}$ this
is $o(q_{s_0}/R)$.

Finally $q_\sigma/q_{s_0}\ll\e^{-R(\sigma-s_0)}$,
with ratio to this exponential tending to one on
bounded ranges of $R(\sigma-s_0)$. This proves
\eqref{eq:arc1}--\eqref{eq:arc2}, also with the
corresponding truncation to any fixed positive range
of the rescaled variable. It gives the exponential law
and the equal limiting fractions claimed in
Theorem~\ref{thm:prescribe}.

\section{Differentiating the affine cost}\label{sec:abscissa}

We turn to Theorem~\ref{thm:peak}. The derivative
of the cost is controlled by a mean $M$. At a zero
of that mean we need a lower bound for a variance
and for one entry of the Hessian. These will come
from the two sides of the single root of $P_*$.

In this section and the next two, use local notation
\[
 \delta=1-s,\quad h=2s-1,\quad t=h/\delta,\quad
       b=b_*,\quad a=\beta\e^{sb},\quad H_{\rm c}=-B/C .
\]
Put $P=P_*=\beta(x-b)$, $v=\e^{sx}|P(x)|$ and
\[
       \dd\nu=w(x)\dd x=\frac{\e^{-x}v\mu(v)}{\beta}\dd x,
       \qquad Q=\frac{f_0(v)}{v\mu(v)}.
\]
Use the continuous value at $v=0$. Write $E$ for
expectation under $\nu$, $M=Ex$, $V=E(x-M)^2$.
We recall the degree one calculation of
\cite[Section~24]{PoulyExtreme} and then isolate
the derivative of $b$. All integrals below have
exponentially decaying tails, locally uniformly in $s$,
including after differentiation. Indeed at $-\infty$
one has decay at rate $h$ up to polynomial factors,
and at $+\infty$ at rate $\delta$ by \eqref{eq:bessel}
and the bounds of Section~\ref{sec:tilt}. The critical
point depends smoothly on $s$ by the positive Hessian.

\subsection{The normalized correction}

With $q_0=1/(x-b)$ the two optimality equations
are $\int\dd\nu=1$ and $E q_0=0$. The envelope
derivative gives
\begin{equation}\label{eq:costder}
       C'=-\beta M,\qquad (\log\beta)'=(1-M)/\delta .
\end{equation}
Also $EQ=s$ by $\cF(P)=s\beta$, and
$\partial_x(Qw)=(s+q_0-Q)w$. Integrating against
$x$, using $E(xq_0)=1$, gives $E(xQ)=1+s+sM$.
The same equality $E(xq_0)=1$ cancels $b'$ in
\begin{align*}
      (b+E(xQ))'
        &=E x^2+(\log\beta)'(M-E(xQ))\\
        &=V+1+2(M-1)/\delta .
\end{align*}
Consequently \eqref{eq:B} gives
\begin{equation}\label{eq:Hc}
   H_{\rm c}=\frac{b+1+s+sM}{\delta},\qquad
           \delta^2 H_{\rm c}'=\delta V+b+(s+2)M.
\end{equation}

\subsection{Motion of the root}

Now write $\rho=v\mu'(v)/\mu(v)$, $d=E\rho$ and
$\Delta=sd-\delta$. Integrating first $\partial_x w$
and then $\partial_x(q_0 w)$, using
$\partial_x w/w=(s+q_0)(1+\rho)-1$, yields
\begin{equation}\label{eq:delta}
        E(q_0\rho)=-\Delta,\qquad E(q_0^2\rho)=s\Delta>0.
\end{equation}
The density has a double zero at the pole, so both
integrations are valid across it. Differentiate
$E q_0=0$ in $s$. Since
$\partial_s\log v=x+(\log\beta)'-b'q_0$ away from
the root, the result is
\[
     s\Delta b'=1+d-\Delta(b+(\log\beta)'),\qquad
                 (\log a)'=(1+d)/\Delta>0 .
\]
At $M=0$ the derivative of $b+1+s+sM$ computed
above reads $sM'=V-2/\delta-b'$. Substitution gives
\begin{equation}\label{eq:upcross}
       s^3 M'=s^2 V+s b-\frac{s^2+\delta^2}{\delta}
                                 -\frac1\Delta \qquad (M=0).
\end{equation}
The point of differentiating the optimality equations
in this form is that $\Delta$ itself is an integral
of a positive function.

\section{Mass on each side of the root}\label{sec:halves}

In the variable $u=|x-b|$ introduce
\begin{equation}\label{eq:halves}
 \begin{aligned}
   L_j&=\int_0^\infty u^j\e^{\delta u}\mu(a u\e^{-su})\dd u,\\
   R_j&=\int_0^\infty u^j\e^{-\delta u}\mu(a u\e^{su})\dd u.
 \end{aligned}
\end{equation}
The two equations for the maximum are
\begin{equation}\label{eq:balance}
              L_0=R_0=A,\qquad L_1+R_1=\e^{\delta b}.
\end{equation}
Any positive solution $a$ to the first equation
determines $b$ by the second, hence $\beta$.
Conversely this gives a critical point and so the
solution is unique. The derivative of $R_0-L_0$
in $\log a$ at the crossing is
$\e^{\delta b}E(q_0\rho)=-\e^{\delta b}\Delta<0$.
Thus positive test values of $R_0-L_0$ give lower
bounds on $a$ and negative ones give upper bounds.
Also $\delta A$ increases strictly with $s$. Use
the variable $\delta u$ in $R_0$ and the increase
of $a$ proved in Section~\ref{sec:abscissa}.

For these estimates alone write
\[
 k_j=h^j L_j/A,\qquad l_j=h^j R_j/A,\qquad
           k=k_1,\quad l=l_1,\quad U=-t\log(\delta A).
\]
Here $k$ is a moment. The order of the derivative
plays no role in the proof of Theorem~\ref{thm:peak}.
We have
\begin{equation}\label{eq:kmom}
 \begin{aligned}
 hb&=t\log\frac{k+l}{h\delta}-U,\qquad
 h(M-b)=\frac{l_2-k_2}{k+l},\\
 h^2 V&=\frac{l_3+k_3}{k+l}-h^2(M-b)^2 .
 \end{aligned}
\end{equation}

\subsection{A comparison with a gamma density}

For $v>0$ we use
\begin{equation}\label{eq:mubounds}
 \max\left(1-\frac1v,\frac{v/2}{1+v^2/8}\right)
    \le\mu(v)\le\min(1,v/2),\qquad 2\mu'(v)\ge1-3v^2/8 .
\end{equation}
For the first lower bound compare at $v\ge1$ in
$\mu'=1-\mu/v-\mu^2$. At a contact the derivative
of $\mu$ would be $1/v$, larger than $1/v^2$ for $v>1$.
For the other bounds recall from
\cite[Section~25.2]{PoulyExtreme} that the Bessel
recurrence gives
\[
     \mu(v)/v=1/(2+v^2 r(v)),\qquad
                     r(v)=I_2(v)/(v I_1(v)).
\]
Indeed $I_j(v)=\sum_{i\ge0}(v/2)^{2i+j}/(i!(i+j)!)$.
The ratios of coefficients in $r$ are $1/(2i+4)$,
so pairing the terms in the numerator of its derivative
gives $r'\le0$ and $0<r\le1/4$. In particular
$\mu(v)/v\ge1/2-v^2/16$ and
$(\mu(v)/v)'\ge-v/8$. The remaining upper bound
$\mu\le1$ follows from the circle integral.

Since $u\e^{-su}\le1/(s\e)$, for any
$0<m\le(1+a^2/(8s^2\e^2))^{-1}$ we get
\begin{equation}\label{eq:lhs}
      m\frac a{2h^2}\le A\le\frac a{2h^2},\qquad
            m(j+1)!\le k_j\le (j+1)!/m .
\end{equation}
This compares the integrand for $L_0$ to
$(a/2)u\e^{-hu}$.

\subsection{An exponential with a random shift}

Normalize the integrand for $R_0$ to mass one.
This law is a sum of a nonnegative variable and
an independent exponential of rate $\delta$. Indeed,
write the increasing function $\mu(a u\e^{su})$
as an integral of indicators of half-lines. Weighting
the exponential law by each indicator and normalizing
gives the asserted shift by the memoryless property.
The tail probability at $u$ is bounded above by
$\min(1,\e^{-\delta u}/(A\delta))$, the tail for
a fixed shift $U/h$. It follows that
\begin{equation}\label{eq:rhs}
   t\le l\le U+t,\quad l^2+t^2\le l_2\le (U+t)^2+t^2,
        \quad l_3\ge l^3+3lt^2+2t^3 .
\end{equation}
For the lower moment bounds replace the shift by its
mean and use convexity.

\section{One maximum and a strictly increasing ratio}\label{sec:peak}

We now prove Theorem~\ref{thm:peak}. We give elementary
bounds with some slack to separate the two tails from
a short interval in which \eqref{eq:upcross} will
decide the question. Finite decimals in this proof are
rational numbers. The elementary numerical inequalities
can, for instance, be checked by the exponential series
through degree $40$ with the geometric tail bound
starting at degree $41$ on $[0,6]$, taking reciprocals
for negative arguments and exponentiating logarithmic
inequalities.

\subsection{The sign on the left}

At $s=.59$ try $a=.08$. Then $L_0>1.23$ by the
left comparison, and splitting the integral at $3$,
\[
 R_0\le .08\cdot9\e^{.54}/4+\e^{-1.23}/.41<1.03.
\]
Thus when $s\le.59$ one has $a<.08$ and
\eqref{eq:lhs} applies with $m=.999$. Define $y>0$
by $ay\e^{sy}=1$. On $[0,y]$ the second lower
bound in \eqref{eq:mubounds} gives
$A\ge (4a/9)\int_0^y u\e^{hu}\dd u$. Consequently
$\int_0^{hy}u\e^u\dd u\le9/8$, whence $hy<1.05$.
Inserting $a=\e^{-sy}/y$ into \eqref{eq:lhs} gives
\[
 U\le 1.05(1+t)+t\log(2.1t/m)\le1.512,\qquad
                              t\le18/41<.44 .
\]
The expression is convex, so the upper bound can
be checked at zero by a limit and at $.44$.
With $w_0=U+t$ we have $2/m+w_0<4$ and
$w_0^2+t^2-6m<0$. Hence $M<b$ and
\begin{align*}
 hM&\le t\log\frac4{h\delta}-U+
                  \frac{w_0^2+t^2-6m}{2/m+w_0}\\
   &\le t\log\frac{4(t+2)^2}{t}+t-2+
                     \frac{4/m^2+t^2-6m}{4}<0 .
\end{align*}
For the second inequality divide the quadratic by
$2/m+w_0$ and use the negative remainder. The final
bound is increasing up to $.44$, with value below
$-.24$ there. We also record
\begin{equation}\label{eq:blow}
 hb\ge-1.05+t\left(\log\frac{m(2m+t)(2+t)^2}{2.1t^2}
                           -1.05\right)\ge-1.05+2.2t.
\end{equation}
This uses \eqref{eq:kmom} and the same bound on $U$.
The fraction in the logarithm decreases up to $.44$.

\subsection{The sign on the right}

At $s=.65$ try $a=.2$. Split at $2$ and apply
the two lower bounds of \eqref{eq:mubounds} on
the upper and lower pieces respectively. We get
\[
 \delta R_0\ge \e^{-.7}-.35\e^{-2}/.4+
          \frac{.35\cdot.2}{1+(.4\e^{1.3})^2/8}>.43,
                      \qquad \delta L_0<.39 .
\]
Here $\int_2^\infty\e^{-u}/u\dd u\le\e^{-2}/2$.
Thus $\delta A>.42$ for $s\ge.65$, and $b>0$
since $\e^{\delta b}\ge A/\delta$ by \eqref{eq:rhs}.
The trials $a=1.25$ at $s=.70$ and $a=3.5$ at $s=.77$
give $L_0>1/\delta$ by the lower comparison of
\eqref{eq:lhs}. We may therefore take $m=.93$
on $[.65,.70]$ and $m=.69$ on $[.70,.77]$.
Since $h\delta\le1/8$,
\[
 hM\ge t\log(8\cdot .42(2m+t))+
          \min\left(0,\frac{2t^2-6/m}{2m+t}\right)>0.
\]
The two increasing bounds are positive already
at $t=6/7$ and $4/3$, respectively.

For $s\ge.77$ the affine polynomial can grow too
large for the left comparison. Translate instead
by $b_\lambda=-(\log\lambda_*)/s$, choosing the
constant $\lambda_*>0$ so that
$\int\e^{-x}v\mu(v)\dd x=\beta$ with $v=\lambda_*\e^{sx}$.
The integral scales as $\lambda_*^{1/s}$.
Put $y=x-b_\lambda$, $p(y)=P(y+b_\lambda)/\lambda_*$
and $a_*=\beta/\lambda_*$. Then
\[
 C_0=\beta\e^{b_\lambda}=\int_\R\e^{-\delta y}\mu(\e^{sy})\dd y,
 \qquad \delta^{-1}-1\le C_0\le\delta^{-1}+(2h)^{-1}
\]
by \eqref{eq:mubounds}. Returning to $v=\e^{sy}|p(y)|$,
use $v\mu(v)\ge v-1$ and the median of an exponential
of rate $\delta$ to get
\[
 C_0+1\ge\int_0^\infty \e^{-\delta y}|p(y)|\dd y
                         \ge a_*\log(2)/\delta^2 .
\]
Thus $b_\lambda=\delta^{-1}\log(C_0/a_*)\ge
\delta^{-1}\log(s\log(2)/\delta^2)$.

We use here the degree one Laguerre estimate of
\cite[Section~25.2, before (25.6)]{PoulyExtreme}.
For the probability measure
$\dd\nu_+=(2Q-1)\dd\nu/h$, it gives
\[
         -E_{\nu_+} y\le1+\log^+(h C_0),\qquad
                    \log^+ u=\max(0,\log u).
\]
In that calculation $n=1$, $c_0=h C_0$ and the shift
is exactly $b_\lambda$. The measure is nonnegative
because $\mu(v)/v$ decreases, and $EQ=s$ normalizes it.
Now $E_{\nu_+}x=M+2(1+s)/h$ by Section~\ref{sec:abscissa}.
Consequently
\[
 M\ge \delta^{-1}\log(s\log(2)/\delta^2)
        -1-\log(1/\delta)-2(1+s)/h>0.
\]
The last lower bound increases from a value larger than one.

\subsection{Every zero of the mean is an upcrossing}

At $s=.59$ try $a=.01$. One has $\delta L_0<.064$
and, keeping just $u>5$,
$\delta R_0\ge\e^{-2.05}-.41\e^{-5}/.05>.073$.
At $s=.65$ try $a=.5$. Then $L_0>2.75$ by the
lower comparison with its full factor, while
$R_0\le1/.35-\e^{-.35}(1-\e^{.65}/4)<2.50$ by the
loss on $[0,1]$. Hence on $[.59,.65]$ one has
$a\le.5$, $\delta A>.07$ and $m=.987$ is admissible.
In particular $b>0$ since
$\e^{\delta b}\ge .07(2m+t)/(h\delta)>1$.

From \eqref{eq:delta} and \eqref{eq:balance},
\begin{equation}\label{eq:sdelta}
 s\Delta=\frac{a}{L_1+R_1}\int_\R\e^{hy}
          \mu'(a|y|\e^{sy})\dd y\ge\frac{1.12h^2}{k+l}.
\end{equation}
Indeed the integral times $2h$ is at least
\[
  1-\frac{3(.5)^2}{8(.59)^2\e^2}
      +.18\int_0^1(1-3y^2/8)\dd y>1.12 .
\]
Keep $y<0$ and $0\le y\le1$ in \eqref{eq:mubounds},
using $.5\e^{.65}<1$. For the prefactor in
\eqref{eq:sdelta} use $A\le a/(2h^2)$.

With $m=.987$ let
\[
 Z(t,l)=\frac{6/m-l^2-t^2}{2m+l},\qquad
 \mathcal V(t,l)=\frac{24m+l^3+3lt^2+2t^3}{2/m+l}-Z(t,l)^2 .
\]
When $M\le b$, \eqref{eq:kmom}, \eqref{eq:lhs} and
\eqref{eq:rhs} give
\[
           0\le h(b-M)\le Z(t,l),\qquad h^2 V\ge\mathcal V(t,l).
\]
At a zero of $M$ we may weaken both bounds by replacing
$t$ by $t_0=3/7<18/41$. From \eqref{eq:upcross} and
\eqref{eq:sdelta}, dropping the positive term from $b$,
\begin{equation}\label{eq:polyone}
 s^2h^2M'\ge .59\mathcal V(t_0,l)-.22-(2/m+l)/1.12>0 .
\end{equation}
Here $h^2(s^2+\delta^2)/(s\delta)<.22$. To check
the last strict inequality multiply by
$(2m+l)^2(2/m+l)$ and set $l=t_0+u$. The five
coefficients in increasing powers of $u$ exceed
$.85,12,9,2,.24$, respectively. This check also
gives $\mathcal V(t_0,l)>0$, as used in replacing $s$
by $.59$. The signs already proved force one zero
and \eqref{eq:polyone} excludes any further zero.
Equation \eqref{eq:costder} gives $C''(s_*)<0$.

\subsection{The ratio of the first two coefficients}

For $s\ge.65$, both $b$ and $M$ are positive, so
\eqref{eq:Hc} suffices. If $s<.65$ and $M\ge b$ then
$s>.59$ and again $b>0$. It remains to consider
$M<b$ and $t<1$. Take $m=.987$ throughout this case.
By \eqref{eq:blow}, $thb\ge-.13$ whenever $b<0$,
since $t(-1.05+2.2t)\ge-.13$. Multiplying
\eqref{eq:Hc} by $th$ gives
\begin{equation}\label{eq:polytwo}
 th\delta^2 H_{\rm c}'\ge
       \mathcal V(t,l)-3.65\cdot.13-2.65tZ(t,l)>0 .
\end{equation}
Multiply by the same denominator as before and now
set $l=t+u$. The constant and pure linear term in $t$
sum to more than $13.6-13.6t$. All other coefficients
in $t,u$ are nonnegative, by expansion. This proves
Theorem~\ref{thm:peak}.

\section{Windows at the edges and at the maximum}\label{sec:window}

Take $D_\sigma=D$ in Theorem~\ref{thm:adaptive}
and fix any one branch. If used, $\lambda,\phi$
are the same at all real parts for given $D,Y$.
An expansion with two derivatives determines the
centres of the windows up to $O(R^{-2})$. Inside
the windows we will need the exact centres.

\subsection{First correction at fixed scale}

On any compact interval in $(1/2,1)$,
\begin{equation}\label{eq:expC}
       J^*_{r,\sigma}/N=C(\sigma)+B(\sigma)/R+O(R^{-2})
                         \quad\text{in } C^2 .
\end{equation}
Indeed, set $\xi=0$ and take $z=e$ in
Proposition~\ref{prop:system}. These changes cost
$O(R^2\eta_\sigma)$ even after two derivatives, by
that proposition and the implicit minimization in
the transverse direction. The tilt is now real and
affine at target $(e/R,e)$, with $a=0$ in \eqref{eq:cumulant}.

For clarity we give the differentiated prime
approximation, following \cite[Section~22]{PoulyExtreme}.
For any fixed $A_1$ and fixed derivative orders
in $\sigma$ and affine coefficients, truncate to
$|x|\le C_{A_1}\log R$ with error $O(R^{-A_1})$
by the tail estimates in Lemma~\ref{lem:smooth}.
On this range the higher harmonics are
$O(D^{-\sigma}R^{C_{A_1}'})$ per prime in the
exponent including the indicated derivatives.
Differentiating the log integral costs at most
additional powers of $R$, as is seen by expressing
the derivatives as tilted moments. The variation
and supremum of the first harmonic log integral
and its indicated derivatives are bounded by powers
of $R$ on this same range. Here each differentiation
in $\sigma$ inserts $x_d$ in harmonic $d$.
Partial summation with
$\pi(u)=\operatorname{li}(u)+O_j(u/(\log u)^j)$
for arbitrarily large fixed $j$ thus replaces
the finite function by
\[
    \int_\R \frac{\chi(x/R)}{1-x/R}
                 f_0(\e^{\sigma x}|P(x)|)\e^{-x}\dd x
\]
to the stated precision. The smooth cutoff equals
one on $[-1/3,1/3]$, vanishes outside $(-1/2,1/2)$
and the fraction is extended by zero. The extension
of the integral uses the same tail estimates.

The critical point varies smoothly with these
approximations since the Hessian has uniformly
bounded inverse. The first variation of the
polynomial itself cancels from the optimal value.
The target gives $-\beta b_*/R$ and the density
of primes gives the integral term of \eqref{eq:B}
divided by $R$, since the limiting polynomial
is $eP_*$. The second order remainder and its first
two derivatives are $O(R^{-2})$ by exponential
decay of the differentiated integrands with polynomial
weights. This proves \eqref{eq:expC}.

\subsection{The two ends}

To handle changes in the choice of lifts, define
$f_{\rm cut}=f$ without a phase test. With one, replace
the sum in $f$ by the sum over all lifts with a smooth
weight in $y-y_{r,\sigma}$ between zero and one,
equal to one on $[-3\pi,3\pi]$ and zero outside
$(-4\pi,4\pi)$. The relative error is
$O(\exp(-c_9 N/T_\sigma^2))$, by transverse convexity.
In differentiating this expression for $f_{\rm cut}$
the terms arising from derivatives of weights are
still negligible, by \eqref{eq:centrespeed}.
Thus \eqref{eq:expC} and \eqref{eq:liftmove} give
\begin{equation}\label{eq:cutdensity}
   -\frac1N\log f_{\rm cut}
      =C+B/R+O(R^{-2})\qquad\text{in } C^1 .
\end{equation}
The logarithm of the prefactor divided by $N$ is
$O(R/N)$ with its derivative, directly from
\eqref{eq:IA} and \eqref{eq:fr}--\eqref{eq:fphi}.

\begin{proof}[Proof of Theorem~\ref{thm:edges}]
By Theorem~\ref{thm:peak} only an endpoint with
minimum leading cost can contribute. Its inward
derivative of $C$ is positive. In a small fixed
neighbourhood of such an endpoint $v$, \eqref{eq:cutdensity}
gives, on putting $x=N|C'(v)|\,|\sigma-v|$,
\[
         f(\sigma)/f(v)\to\e^{-x}
\]
for bounded $x$, with an integrable upper bound
$O(\e^{-x/2})$ throughout that neighbourhood.
Integrating proves the contribution $f(v)/(N|C'(v)|)$
up to relative $o(1)$. This argument also applies
to moving endpoints near $v$. At equality
$C(a)=C(b)$ we have $B(b)<B(a)$ by
\eqref{eq:Hc} and Theorem~\ref{thm:peak}. The gap
of order $N/R$ eliminates $a$. Now apply
Theorem~\ref{thm:adaptive} to the whole interval
and to fixed positive ranges of $x$. Bounded factors
suffice for concentration at $v$.
\end{proof}

We record two consequences in which the second term
of \eqref{eq:expC} displaces an entire distribution.
Use the ranges of the equivalents in
Theorem~\ref{thm:adaptive}, enlarging $\cI_0$ by
a fixed small amount within $(1/2,1)$ when needed
and imposing the height conditions there.

\begin{cor}\label{cor:window}
Suppose $a<b$ and $C(a)=C(b)$. There is a unique
solution $b_D$ near $b$ of
\[
      f_{\rm cut}(b_D)/|C'(b_D)|=f_{\rm cut}(a)/|C'(a)|.
\]
It satisfies
\[
      b_D=b+\frac{B(a)-B(b)}{R C'(b)}+O(R^{-2})<b .
\]
On $[a,b_D+x/(N|C'(b)|)]$, for fixed $x\in\R$,
the proportion to the right of any fixed cut in
$(a,b)$ tends to $(1+\e^{-x})^{-1}$.
\end{cor}

\begin{proof}
Use \eqref{eq:cutdensity} for existence, uniqueness and
the expansion by the nonzero derivative at $b$.
The two endpoint contributions just proved are
equal up to relative $o(1)$ at $x=0$. For bounded
$x$ the right one is multiplied by $\e^{x+o(1)}$
by the same derivative estimate.
\end{proof}

\subsection{About the least frequent real part}

\begin{cor}\label{cor:least}
On a fixed compact interval with $s_*$ in its interior
the continuous minimum cost $J^*_{r,\sigma}$ has a
unique maximum for large $D$, at
\[
       s_D=s_*-\frac{B'(s_*)}{R C''(s_*)}+O(R^{-2})<s_* .
\]
For fixed $u<v$ the frequency on
$s_D+[u,v]/\sqrt N$ is asymptotic to
\[
         \frac{f(s_D)}{\sqrt N}\int_u^v
                  \exp\left(\tfrac12 |C''(s_*)|x^2\right)\dd x .
\]
The law of $\sqrt N(\sigma-s_D)$ tends to the law
with density proportional to this integrand on $[u,v]$.
\end{cor}

\begin{proof}
Use \eqref{eq:expC}, $C''(s_*)<0$ and $B'(s_*)<0$
from Theorem~\ref{thm:peak}. On this scale the change
in $J^*_{r,\sigma}$ is $C''(s_*)x^2/2+o(1)$.
With a phase condition, the change in the extra
cost on a fixed lift is $O(\sqrt N R/T_\sigma^{3/2})=o(1)$
by \eqref{eq:liftmove} since $s_*<.65<2/3$.
The centre moves by $o(1)$ by \eqref{eq:centrespeed},
so we may keep the lifts initially within $4\pi$,
up to a negligible error. Integration and
Theorem~\ref{thm:adaptive} give both assertions.
\end{proof}

The positive sign in the exponential reflects the
maximum of the cost. Points in this window favour
its ends, even when a phase is prescribed.

\section{The second horizontal scale}\label{sec:geometry}

We prove Theorem~\ref{thm:geometry}. With the
concentrations in Section~\ref{sec:fraction}, on a set
of probability tending to one for the chosen branch,
$z\to e$ and $v-r\sqrt z\to0$. Use
\[
   b=-\ell^2g''(w)=z+2\eta v-U_2/R,\qquad
   c=\ell^3g'''(w)/\eta
            =2z+3\eta v-3U_2/R+U_3/R^2
\]
locally in this section, with $b$ here denoting the
quadratic coefficient parameter. We keep $b$ intact,
since even a term of size $1/R$ is larger than $\eta$.
At each fixed compact set of $u$,
\begin{equation}\label{eq:germ}
   g(w+\ell u)-g(w)
          =v u-b u^2/2+\eta c u^3/6+O(\eta^2).
\end{equation}
Indeed integrate $g'+Rg=X_1$ to see that $|g|\ll T$
in a disc of radius $1/R$ and use binomial inversion
to bound $|g^{(4)}|\ll R^4 T$. The good-cell bounds
hold with the needed fixed margin in units $1/R$,
or one may use radius $1/(2R)$. Cauchy's inequality
gives the same remainder order for fixed derivatives
on smaller compact sets.

Thus the limiting ratio in \eqref{eq:model} follows
by exponentiation. The $d$th derivative of the limit
is the same exponential times
$\Hez_d(r\sqrt e-eu,e)$. Its zeros are simple, so
\eqref{eq:neighbour} follows by Rouch\'e and evaluation.
The second scale needs the cubic part of \eqref{eq:germ}.

\subsection{Expanding at both zeros}

With the quadratic coefficient held fixed, the cubic
perturbation alone gives
\begin{equation}\label{eq:localslope}
          v=r\sqrt b-\frac{\eta c}{6b}(r^2-k+1)
                                                  +O(\eta^2).
\end{equation}
This follows by the second ratio in
\eqref{eq:cubicbranch}, now at $r\sqrt b,b$, with
cubic coefficient $\eta c/6$. For the two lowest
orders the cubic term has no effect and the displayed
factor $r^2-k+1$ vanishes.

At $w+\ell u$, the new linear coefficient is
$v-bu+\eta c u^2/2+O(\eta^2)$ and the corresponding
quadratic parameter is $b-\eta c u+O(\eta^2)$.
At the zero of order $d$ associated with $t$ the first
must therefore equal
\[
       t\sqrt b-\frac{t\eta c u}{2\sqrt b}
                     -\frac{\eta c}{6b}(t^2-d+1)+O(\eta^2).
\]
In particular $u=(r-t)/\sqrt b+O(\eta)$. Substituting
this in the terms already multiplied by $\eta$ gives
\begin{equation}\label{eq:rootexpansion}
   \frac{w_t-w}{\ell}
      =\frac{r-t}{\sqrt b}
         +\frac{\eta c}{6b^2}\big((2r-t)(r-t)+k-d\big)
                                           +O(\eta^2).
\end{equation}
This uses the actual derivatives at the counted point.
The statement holds jointly on sets of probability
tending to one, with errors bounded by the good-cell
constants.

\subsection{Which zeros remain in the strip?}

For small values $\Im z/\eta\cp-r/2$ by
Theorem~\ref{thm:selection} and
Section~\ref{sec:fraction}. Indeed $\sqrt{R/N}=o(\eta)$
and a bounded shift of lift contributes $O(1/T)$.
The free means at $\xi=0$ and real $z$ are real.
Consequently $\Im U_2=O_{\PP}(\eta)$ by
Proposition~\ref{prop:system} and \eqref{eq:coarseW}.
It follows that
\[
       \Re b\cp-1,\qquad \Im b/\eta\cp 3r/2,
                  \qquad \eta^{-1}\Re(1/\sqrt b)\cp 3r/4 .
\]
For the last relation expand the real part only in
the imaginary coordinate at the negative real axis.
It vanishes on that axis and its normal derivative
at $-1$ is $1/2$ with the chosen square root.
Also $c\cp-2$ and $RT(\Re w-s)\cp0$ by
\eqref{eq:coarse}, since $R^2T/D=q$. Taking real parts
in \eqref{eq:rootexpansion} on multiplying by
$RT\ell=1/\eta$ gives
\[
 (r-t)\frac{3r}{4}-\frac{(2r-t)(r-t)+k-d}{3}
               =\frac{(r-t)(r+4t)}{12}+\frac{d-k}{3}.
\]
This proves \eqref{eq:horizontal}.

In particular for $d=k,t=-r$ the limit is $-r^2/2$.
For $d=1,t=0$ it is $(r^2-4(k-1))/12$, strictly
negative for $k\ge2$. To see the strict inequality
put $A_0=\sqrt{k-1}$. At $x\ge2A_0$ induction in
the recurrence gives
$\He_{j+1}(x)>A_0\He_j(x)>0$ for $0\le j\le k-1$.
Use $j\le A_0^2$ and the preceding strict ratio
in the subtraction. Thus $h_k<2A_0$.
For large values the surviving $r=-h_k$ gives
$r-t<0$ for every different root of the same order
and for $d=1,t=0$ when $k\ge2$. Already
\eqref{eq:neighbour} gives the side in these cases,
as $\Re w-s=o_{\PP}(\ell)$. This proves
Theorem~\ref{thm:geometry}.

\section{Which neighbouring orders qualify?}\label{sec:crossorder}

We prove the first two parts of Theorem~\ref{thm:orders}.
Put $\sigma=\Re w$ and take all units at $\sigma$.
The concentrations at the end of
Section~\ref{sec:profiles} give every input to
\eqref{eq:germ}--\eqref{eq:rootexpansion}, uniformly
in the starting real part. The proof for small values
therefore gives \eqref{eq:horizontal} with $\sigma$
as origin. This proves the first part.

The starting margin $e\log|F(w)|-T_\sigma$ is
$O_{\PP}(R_\sigma T_\sigma/N_\sigma)=o_{\PP}(1)$.
The change in $e\log|F|$ is $e(r^2-t^2)/2+o_{\PP}(1)$.
By integrating \eqref{eq:derT}, for
$\Delta=\Re w_t-\sigma=O_{\PP}(\ell_\sigma)$ we have
\[
       T_{\sigma+\Delta}-T_\sigma
           =-(1+o_{\PP}(1)) R_\sigma T_\sigma\Delta .
\]
Thus for $e=1$, $r=-h_k$, $t\ne r$, the new margin
divided by $\sqrt{T_\sigma}$ tends to $r-t$.
If $t=r$ for a different index, strict interlacing
forces $d>k$. Then \eqref{eq:rootexpansion} gives
$R_\sigma T_\sigma\Delta\cp(k-d)/3$, while the
change of log modulus tends to zero. The test fails.

For $e=-1$ the new margin converges to
\[
   \frac{t^2-r^2}{2}+\frac{(r-t)(r+4t)}{12}+\frac{d-k}{3}
                =\frac{(t-r)(2t+5r)+4(d-k)}{12}.
\]
If $d\le k$ and $(d,t)\ne(k,r)$ the last expression
is negative. Indeed for $r=h_k>0$ we have $-r\le t<r$,
and reflection deals with $r=-h_k$. For $r=0$ one
has $k=1$ and there is no such pair. For $d>k$,
choose $t$ of modulus $h_d$ with the sign of $r$,
either sign if $r=0$, to obtain strict positivity.
For $e=1$ choose $t=-h_d$. This proves the assertions
about the presence or absence of neighbours once
equality in the small-value test has been excluded.

\subsection{Ruling out zero margin}

Suppose $g_0=d-k>0$. Equality would require $r\ne0$.
Let $X=r^2$, $Y=t^2$, $n=\lfloor k/2\rfloor$ and
$m=\lfloor d/2\rfloor$. Each nonzero square is a unit
at every prime above two by the odd constant term
of \eqref{eq:squared}. Thus $t=0$ is impossible as
it would give $5X=4g_0$. Squaring
$3rt=5X-2Y-4g_0$ gives
\[
         4Y^2+(16g_0-29X)Y+(5X-4g_0)^2=0 .
\]
If $Y$ had degree two over $\Q(X)$ the relative
trace would be $29X/4-4g_0$, contradicting integrality.
So $Y\in\Q(X)$. By irreducibility in
Section~\ref{sec:galois}, $m\le n$, forcing $d=k+1$
with $k$ even.

For $k\ge4$ send $X$ to its smallest conjugate,
extending the embedding to include $r,t$. Their
images are real since all the Hermite roots are real.
The image of $X$ is at most $3-\sqrt6$, the smaller
square for $k=4$. To see this decrease, at the first
positive root $x_0$ of $\He_{2n}$,
\[
         \He_{2n+2}(x_0)=-x_0\He'_{2n}(x_0)
\]
has sign opposite to $\He_{2n+2}(0)$ by simplicity
and the alternating signs at zero. Under the embedding
the expression in \eqref{eq:crossorder} now satisfies
\[
      2(t+3r/4)^2+4g_0-\tfrac{49}{8}r^2>0
\]
since $3-\sqrt6<32/49$. Finally $k=2,d=3$ gives
$X=1,Y=3$, and $5\pm3\sqrt3\ne0$. This completes
the proof of the rule.

\section{One Gaussian perturbation for several derivatives}
\label{sec:fluctuation}

The approximation in \eqref{eq:rootexpansion} locates
the other zeros relative to the edge. To ask about
fluctuations on a much finer scale, leave the depth
$a$, the value $z$ and the branch $r$ at their observed
values and predict the higher derivatives from their
means. A second-order expansion of the predicted
locations need not be accurate enough.

Use the relative range and fix
$J\ge\max(3,k)$ so large that $R\sqrt N\,\eta^{J-1}\to0$.
Define the polynomial
\begin{equation}\label{eq:predictor}
    M_{a,z}(u)=V_r(z,W_*)u+
        \sum_{j=2}^J b_j(z,V_r(z,W_*),W_*)\,u^j/j!,
\end{equation}
where $b_j$ is from \eqref{eq:b} and $W_*$ is determined
by \eqref{eq:system}. The coefficients are the tilted
mean Taylor coefficients of the logarithmic increment
in units of $\ell$. For $t\in\cR_d$ let $\widehat u_t$
be the zero of $(\exp M_{a,z})^{(d)}$ near
$(r-t)/\sqrt e$. It exists uniquely in a sufficiently
small fixed disc there with probability tending to one.

\begin{thm}\label{thm:fluctuations}
For an index of either count on a fixed branch,
locally uniformly in the variable $u$ in distribution,
\begin{equation}\label{eq:fluctuation}
 R\sqrt N\big(g(w+\ell u)-g(w)-M_{a,z}(u)\big)
        \law \Gamma_2\left(\frac{u^2}2-\frac{ru}{2\sqrt e}\right).
\end{equation}
Here $\Gamma_2$ is the complex coordinate of index two
of the conditional Gaussian in Section~\ref{sec:cost}.
For any finite set of orders, jointly,
\begin{equation}\label{eq:fluctzeros}
          R\sqrt N\left(\frac{w_t-w}{\ell}-\widehat u_t\right)
                     \law \frac{r-t}{2e\sqrt e}\,\Gamma_2 .
\end{equation}
The same $\Gamma_2$ appears throughout and is independent
of the limits in Theorem~\ref{thm:marks}. With a phase
restriction the conclusions hold also for each retained
lift separately.
\end{thm}

\begin{proof}
Taylor's formula for the logarithmic increment through
degree $J$ has error $O(\eta^{J-1})$ on compact sets,
since $|g^{(J+1)}|\ll R^{J+1}T$ on the smaller disc
used in \eqref{eq:germ}. This error disappears in
\eqref{eq:fluctuation}. At the actual point the same
polynomial as in \eqref{eq:predictor} uses $W$ in
place of $W_*$. In the polynomial root equation
keep $U_2/R$ as an independent variable when taking
the limit. The limiting root in that variable is
$r\sqrt{e-U_2/R}$. Hence, as $z\to e$ with $W$
bounded,
\[
           R\partial_{U_2}V_r\to-\frac{r}{2\sqrt e},
       \qquad R\partial_{U_2}b_2(z,V_r,W)\to1 .
\]
All other first derivatives of these coefficients
and the higher ones in the free coordinates tend to
zero after multiplication by $R$, by \eqref{eq:b}
and Lemma~\ref{lem:compact}. The second derivatives
are $O(R^{-2})$. The joint limit for
$\sqrt N(W-W_*)$ in Sections~\ref{sec:integral}
and \ref{sec:transfer} proves \eqref{eq:fluctuation}.
For the topology of local uniform convergence one
may work on each disc of fixed integral radius with
a margin. The Taylor polynomials themselves are
entire, and on each such disc the true increments
are defined with probability tending to one and have
the indicated uniform approximation.

For the zeros take small disjoint circles for the
roots of each given order. The simple zero inside
one circle depends differentiably on the logarithm,
with a uniform quadratic error near the limiting
function. Indeed use the contour integral of
$u H'(u)/H(u)$ divided by $2\pi\ii$, where $H$ is
the derivative of order $d$ of the exponential.
The denominator stays bounded away from zero on
the circle and the derivatives are continuous from
a larger disc by Cauchy's estimate. To evaluate the
linear variation in \eqref{eq:fluctuation} use the family
\[
                  \exp\big(r\sqrt{e-v}\,u-(e-v)u^2/2\big).
\]
The derivative of its logarithm in $v$ at zero is
the polynomial multiplying $\Gamma_2$. Its zeros
of the specified derivative move as
$(r-t)/\sqrt{e-v}$, giving exactly the multiplier
in \eqref{eq:fluctzeros}. This also covers a zero
multiplier.
\end{proof}

\subsection{A joint law for the moving threshold}

For \eqref{eq:adaptive} the abscissa itself need
not have a limiting law. We specify a comparison
distribution that can vary with the parameters.
Use the range of the equivalents in
Theorem~\ref{thm:adaptive} and fix a branch.
At $\sigma=\Re w$ take $a=0$ and local units.
Write $z=g(w)/T_\sigma$ and set
\[
 X=\beta_\sigma N_\sigma(e\Re z-1),\qquad
 G=\sqrt{N_\sigma}\big(W-W_*(0,z)\big).
\]
Without a phase test set
$Z=\sqrt{\beta_\sigma N_\sigma}(\Im z-y_{r,\sigma}/T_\sigma)$.
For either phase test let $y$ be the lift nearest
to $\Im g(w)$ and put $Z=(\Im g(w)-y)/(\lambda q_\sigma)$.

\begin{prop}\label{prop:mixture}
The law of $(\sigma,X,Z,G)$ is approximated by the
following distribution.
\begin{enumerate}
\item Choose $\sigma$ on $I$ with density proportional
to $f_r$ or $f_r^\phi$ according to the test.
\item At this $\sigma$ take independently an exponential
of mean one, a real standard normal and the conditional
Gaussian $\Gamma_{2:J}(\sigma)$ of Section~\ref{sec:cost}.
For a phase test replace the standard normal by a
uniform point of $[-1,1]$. One may then include $y$,
drawn independently at this step with probabilities
proportional to $\exp(-J_{r,\sigma}(y))$ on
$\cL_{r,\sigma}$.
\end{enumerate}
The difference of expectations tends to zero uniformly
for measurable tests bounded by one with Lipschitz
constant one in the continuous variables. In $\sigma$
alone one may allow constant $N$, the common scale.
Theorem~\ref{thm:fluctuations} applies jointly in this
sense, with local units and $\Gamma_2(\sigma)$ at the
second step, taking $(1-s_1)(J-1)>1$.
\end{prop}

\begin{proof}
In the calculation of Section~\ref{sec:profiles}
keep the marks, first evaluated at the measuring centre
using $\widehat z$ of Section~\ref{sec:track}.
The integral in $G$ retains its conditional Gaussian,
since the two low coordinates move by $o(1)$ in
central units. The integrations in \eqref{eq:base}
without the depth variable give the two other laws.
On bounded sets of $X$ the interval retained in $Z$
for the disc test differs from $[-1,1]$ in length by
$o(1)$ since $\lambda R_\sigma\to\infty$. The Gaussian
and exponential bounds allow truncation to compact
sets of the marks uniformly in $\sigma$. All estimates
are relative to the density at that abscissa.

For the transfer at fixed $\sigma$, the enlargements
in Section~\ref{sec:profiles} give $o(1)$ changes of
$X,Z,G$ and preserve the numeric lift in a phase test.
On a compact set one can use a fixed mesh of boxes in
these variables with the measurable test evaluated
at the centre of each box, separately for each retained
lift. The torus integral of thin boundary strips tends
to zero in relative terms, by the bounded limiting
densities for the marks on the compact set. Thus the
two inequalities transfer the integrals on these boxes.
Integrate in $\sigma$ and then refine the mesh.

In moving to the zero, \eqref{eq:tracking} gives a
change $O(\tau)$ in $X$ on compact sets. The changes
of $\Im g$ are $o(q_\sigma)$ by \eqref{eq:dg}.
In the free test the variation of the centre by
\eqref{eq:centrespeed} contributes
$O(R\eta_\sigma\tau/\sqrt N)$ to $Z$. In the other
tests keep the observed lift fixed. No continuity
of the choice of the two candidate lifts is needed.
The changes in $W,W_*$ are $O(R\tau/N)$ by the
derivative bounds and Proposition~\ref{prop:system}.
The $O(\tau/N)$ displacement in $\sigma$ itself costs
$O(\tau)$, even with the larger Lipschitz constant.
All the parameters used for scaling have relative
changes $O(R\tau/N)$. This proves the comparison for
the marks. The Taylor and circle arguments in the
preceding proof apply uniformly at the local scales,
giving the joint conclusion for the function on each
fixed disc and the finite list of zeros.
\end{proof}

This formulation compares distributions on the whole
interval. It does not require a density for the
abscissae of the actual zeros in height.

\section{Observing more derivatives at the starting point}
\label{sec:predict}

The first fluctuation is due to $U_2$. If we observe
$U_2$ itself, the remaining uncertainty comes on a
smaller scale. We give the successive scales for
any fixed number of observations. Here and in
Section~\ref{sec:inverse} take either the fixed or
the moving threshold in the respective ranges of
equivalents, on a fixed branch. Use local units
and the comparison of Proposition~\ref{prop:mixture}
in the moving case.

Fix $m\ge2$ and choose $J\ge\max(m,k,3)$ with
$R^{m-1}\sqrt N\,\eta^{J+1-m}\to0$ uniformly.
For $2\le p\le m$ keep the observed $a,z$ and the
coordinates $U_2,\ldots,U_{p-1}$. Complete the vector
$W$ by linear prediction. Specifically, let $L_p$
be the real regression matrix of $\Gamma_{p:J}$ on
$\Gamma_{2:p-1}$ for the Gaussian in
Section~\ref{sec:cost}, using the zero map for $p=2$.
It is the cross covariance times the inverse
covariance of the observed subvector. Set
\[
  W^{(p)}_{p:J}=W_{*,p:J}+L_p(W_{2:p-1}-W_{*,2:p-1}),
       \qquad
  \Xi_p=\Gamma_p-(L_p\Gamma_{2:p-1})_p .
\]
Indices in $W$ refer to the orders in \eqref{eq:X}.
The lower part of $W^{(p)}$ is the observed one.
The $\Xi_p$ are independent nondegenerate complex
Gaussian variables, meaning Gaussian real pairs.
Indeed each is orthogonal to all preceding coordinates,
and the full covariance is positive definite. With
a moving threshold this statement holds at the
second step of the comparison distribution.

In \eqref{eq:predictor} replace $W_*$ by $W^{(p)}$,
including in $V_r$, to define $M^{(p)}$.
Write $\widehat u^{(p)}_t$ for the corresponding
predicted position at order $d$. Put $a_0=\sqrt e$,
$u_t=(r-t)/a_0$ and
\[
  A_p=R^{p-1}\sqrt N\,\eta^{2-p},\qquad
  Q_p(u)=\frac{u^p}{p!}-
       \frac{\binom{k}{p}\He_{k-p}(r)}
             {k a_0^{p-1}\He_{k-1}(r)}\,u ,
\]
omitting the linear term if $p>k$.
Let $H_0(u)=\exp(ra_0 u-eu^2/2)$. For a perturbation
$q_0$ of the logarithm define
\begin{equation}\label{eq:positiondiff}
       \mathcal V_{d,t}(q_0)
            =-\frac{(H_0 q_0)^{(d)}(u_t)}{H_0^{(d+1)}(u_t)} .
\end{equation}
This is the derivative of the position under that
perturbation, by simplicity of the limiting zero.

\begin{thm}\label{thm:innov}
Jointly for the indicated $p$, the preceding marks
and any fixed list of orders, we have
\begin{align*}
 A_p\big(g(w+\ell u)-g(w)-M^{(p)}(u)\big)
          &\law \Xi_p Q_p(u),\\
 A_p\big((w_t-w)/\ell-\widehat u^{(p)}_t\big)
          &\law \Xi_p\,\mathcal V_{d,t}(Q_p).
\end{align*}
The first assertion uses convergence on compact sets
as in Theorem~\ref{thm:fluctuations}.
\end{thm}

\begin{proof}
Take $\eta^{j-2}U_j/R^{j-1}$ as variables in the
logarithmic polynomial, as in Lemma~\ref{lem:compact}.
At the limit the variable of rank $p$ acts directly
only on $u^p/p!$, and through the slope on the
linear term. In the slope equation the direct
derivative is $\binom{k}{p}a_0^{k-p}\He_{k-p}(r)$
if $p\le k$, zero otherwise. The derivative in the
slope is $k a_0^{k-1}\He_{k-1}(r)$. Thus the full
variation is $Q_p$. Integrate the derivative on the
segment between the two sets of data. Multiplied
by $A_p$, the difference in the variable of rank
$p$ converges to $\Xi_p$. Those for higher ranks are
$O_{\PP}(\eta/R)$ or smaller, and the lower ones vanish.
The Taylor error disappears by the choice of $J$.
The same simple-root argument as in
Section~\ref{sec:fluctuation} gives \eqref{eq:positiondiff}
as the multiplier for the zeros.
\end{proof}

\subsection{Two odd orders}

There is a cancellation in \eqref{eq:fluctzeros} for
distinct odd $k,d$ with $r=t=0$. By
Theorem~\ref{thm:galois} these are the only equal
roots between distinct orders. Keeping the original
predictor but taking $R\sqrt N\,\eta^{J-2}\to0$ gives
\[
    \frac{R\sqrt N}{\eta}
       \left((w_0-w)/\ell-\widehat u^{(2)}_0\right)
            \law \frac{k-d}{6e^2}\Gamma_2 .
\]
Indeed apply \eqref{eq:rootexpansion} to the two
logarithmic polynomials. With $b,c$ as in
Section~\ref{sec:geometry}, the position equals
$\eta(k-d)c/(6b^2)+O(\eta^2)$. The remainder is
holomorphic and uniformly $O(\eta^2)$ on fixed small
neighbourhoods in the variables $U_j/R^{j-1}$ at
$z$ near $e$, by the same expansion at simple roots.
By Cauchy its change is $O_{\PP}(\eta^2/(R\sqrt N))$.
The derivative of $c/b^2$ with respect to $U_2/R$
tends to $-3/e^2+4/e^2=1/e^2$ and the term in $U_3$
has an extra $1/R$. The increased $J$ controls the
remainder for the actual logarithm.

\section{Reading the logarithm from the nearby zeros}
\label{sec:inverse}

Suppose we know the counted point and the locations
of the nearby zeros of a single higher derivative.
How much can we learn about the value of the function
without evaluating it? For an arbitrary analytic
function a constant factor is invisible to all
derivative zeros. Here the relations between the
Taylor coefficients under the counting law supply
the missing information.

For comparison, Hough \cite[Section~3, Lemma~9]{Hough}
recovers the modulus of the standard planar Gaussian
analytic function from its full zero set. Ghosh and
Peres \cite[Theorem~1.5]{GhoshPeres} give a reconstruction
up to an independent uniform phase. We use finitely
many zeros of a derivative. Our conclusion is an
estimate of the logarithm at the starting point, with
a limiting law for the error under the count.

For example, use a quadratic logarithmic increment
$b_1u+b_2u^2/2$. The second derivative of its
exponential vanishes at two points $u_1,u_2$, with
\[
        b_2=-4/(u_1-u_2)^2,\qquad
                     b_1=-b_2(u_1+u_2)/2.
\]
In the actual problem we also know
$z=-b_2-2\eta b_1+U_2/R$. We could estimate $U_2$
using its tilted mean and solve for $z$. The error
from ignoring the terms past degree two would be
too large. We will keep enough terms and estimate
all the missing shifted derivatives at once.

\begin{thm}[Reconstruction]\label{thm:inverse}
Use the ranges and units of Section~\ref{sec:predict}.
Fix $d\ge2$. Given the counting parameters, $w$ and
the $d$ positions $(w_t-w)/\ell$ of order $d$, there
are estimates $z^\circ$ and $U_j^\circ$, $2\le j<d$,
using no function or derivative value at $w$, such that
jointly with the marks
\begin{equation}\label{eq:recover}
 \begin{aligned}
    R^{d-1}\sqrt N\,(z^\circ-z)&\law-\Gamma_d,\\
    R^{d-j}\sqrt N\,(U_j^\circ-U_j)&\law-\Gamma_d
                                                &&(2\le j<d).
 \end{aligned}
\end{equation}
All limits use the same coordinate. In particular
$Tz^\circ-g(w)\cp0$.
The assertions persist with errors
$o_{\PP}(\eta^{d-2}R^{1-d}/\sqrt N)$ in the normalized
positions, keeping $w$ and the units exact.
\end{thm}

The sign is a parameter of the count. Even if the
branch is not supplied, one can identify it with
probability tending to one since the mean of the
positions tends to $r/\sqrt e$, by the zero sum of
the Hermite roots. Label the individual positions by
proximity to the distinct limits. When $d=k$ one of
the observations is zero. No observed lift of the
phase is required.

\subsection{The differential of the position map}

Put $a_0=\sqrt e$ and $u_t=(r-t)/a_0$ as before.
Consider \eqref{eq:positiondiff} for all $t\in\cR_d$
on the space of polynomials of degree at most $d$
with zero constant coefficient. Its matrix is
invertible. To see this use the basis
\[
               q_j(u)=\He_j(r-a_0 u)-\He_j(r),
                                      \qquad 1\le j\le d .
\]
Since $H_0^{(j)}=a_0^j H_0\He_j(r-a_0u)$, the entries are
\begin{equation}\label{eq:rank}
           \mathcal V_{d,t}(q_j)=
               -\frac{\He_{d+j}(t)}{a_0\He_{d+1}(t)} .
\end{equation}
The denominator is nonzero by interlacing. At the
roots of $\He_d$ the ratios $\He_{d+j}/\He_{d+1}$
are the values of the polynomials $P_{j-1}$ with
\[
 P_0=1,\qquad P_1=x,\qquad
 P_{n+2}=xP_{n+1}-(d+n+2)P_n,
\]
by the forward Hermite recurrence. These polynomials
are monic of degrees $0,\ldots,d-1$. Evaluation at
$d$ distinct points is therefore invertible.

\subsection{Completing the logarithm for trial data}

Choose $J\ge\max(k,d+1,3)$ so large that
$R^{d-1}\sqrt N\,\eta^{J-d}\to0$ uniformly.
Write $b_j=\ell^j g^{(j)}(w)$ for $1\le j\le J$,
including $b_1=v$. The exact relation is
\begin{equation}\label{eq:raw}
    U_j=R^{j-1}\left(z+\sum_{i=1}^j
                         \binom ji\eta^{2-i}b_i\right).
\end{equation}
Let $m_j(z)$ be $W_{*,j}(a,z)$ for the observed
$a$ and the chosen branch, with $a=0$ at the moving
threshold. Extend these functions to the whole plane
by a fixed smooth cutoff, retaining their values
near $e$ and uniform $C^1$ bounds. All the means
are computed using the random product.

Use the first $d$ unshifted coefficients
$b=(b_1,\ldots,b_d)$ as free variables in a fixed
small ball about $(r a_0,-e,0,\ldots,0)$.
With these trial data choose $Z=Z(b)$ by imposing
the tilted mean in \eqref{eq:raw} at order $d$,
\begin{equation}\label{eq:recoverZ}
             Z=R^{1-d}m_d(Z)-\sum_{i=1}^d
                                      \binom di\eta^{2-i}b_i .
\end{equation}
This is a contraction in $Z$, with constant $O(1/R)$.
It gives $\|Z\|_{C^1}=O(\eta^{2-d})$ on the ball.
For $i\le d$ keep $\widetilde b_i=b_i$. For
$d<j\le J$ put successively
\begin{equation}\label{eq:fill}
 \widetilde b_j=\eta^{j-2}\left(R^{1-j}m_j(Z)-Z-
             \sum_{i=1}^{j-1}\binom ji\eta^{2-i}\widetilde b_i
                                  \right).
\end{equation}
Inductively $\|\widetilde b_j\|_{C^1}\ll\eta^{j-d}$
for these higher indices. The cutoff lets us work
on a ball of fixed radius throughout this argument.

Let $\Phi_D(b)$ be the vector of zeros near $u_t$ of
the $d$th derivative of
\[
                       \exp\left(\sum_{j=1}^J
                                      \widetilde b_j u^j/j!\right).
\]
The function is holomorphic in $u$. In $b$ we use real
differentiability. On a sufficiently small fixed ball
the position maps converge in $C^1$ to the analogous
map using only the first $d$ coefficients. This follows
from the circle representation in
Section~\ref{sec:fluctuation} and the bounds after
\eqref{eq:fill}. At the centre the limiting
differential is invertible by \eqref{eq:rank}.
Thus there is an inverse on a fixed neighbourhood
of the limiting positions with uniformly bounded
Lipschitz constant. For instance subtract the position
equations multiplied by the inverse limiting
differential to obtain a uniform contraction on a
smaller fixed ball.

Apply this inverse to the observed positions to obtain
$b^\circ$. Take $z^\circ=Z(b^\circ)$ and use
\eqref{eq:raw} for $U_j^\circ$ when $2\le j<d$.
If any local construction fails use fixed values
for the estimates. This exceptional event has
probability tending to zero.

\begin{proof}[Error estimates for Theorem~\ref{thm:inverse}]
First use the true low coefficients $b$. By
\eqref{eq:raw}--\eqref{eq:recoverZ} and the bounds
on $m_d$,
\[
 R^{d-1}\sqrt N\,(Z(b)-z)
     =-\sqrt N\,(U_d-m_d(z))+o_{\PP}(1)\law-\Gamma_d .
\]
In particular the cutoff is immaterial here. Subtract
the true relation from \eqref{eq:fill} successively.
For $j>d$ we get
\[
      \widetilde b_j-b_j
             =O_{\PP}(\eta^{j-2}R^{1-d}/\sqrt N).
\]
Indeed $Z(b)-z$, $R^{1-j}(m_j(Z(b))-U_j)$ and the
differences contributed by the preceding terms in
parentheses are all $O_{\PP}(R^{1-d}/\sqrt N)$.

The true logarithmic increment has Taylor remainder
$O(\eta^{J-1})=o(\eta^{d-1}R^{1-d}/\sqrt N)$ on
each fixed disc. Thus $\Phi_D(b)$ differs from the
true positions by $O_{\PP}(\eta^{d-1}R^{1-d}/\sqrt N)$
by the simple-root estimate. The inverse gives the
same bound for $b^\circ-b$ with exact positions.
By \eqref{eq:recoverZ} this costs
$O_{\PP}(\eta R^{1-d}/\sqrt N)$ in $Z$.
Even with the allowed errors in the positions the
cost is $o_{\PP}(R^{1-d}/\sqrt N)$.
The terms in $b^\circ-b$ in parentheses in
\eqref{eq:raw} satisfy this last bound as well.
This proves the joint assertions \eqref{eq:recover}.
For the unscaled logarithm use $T/\sqrt N\to0$.
\end{proof}

The estimates recover the normalized fluctuations
$\sqrt N(U_j-m_j(z))$ for $2\le j<d$ up to
$o_{\PP}(1)$ by direct substitution. There is extra
information even at order $d$. Since
$\Re z=e+O_{\PP}(1/N)$, the real part of the order
$d$ fluctuation is estimated up to $o_{\PP}(1)$ by
$-R^{d-1}\sqrt N(\Re z^\circ-e)$. With a phase test
the lift nearest to $T\Im z^\circ$ is the true one
with probability tending to one. Then
$\Im z=y/T+O_{\PP}(R/N)$, so the same procedure
using $e+\ii y/T$ recovers the complex fluctuation.

\section{A shift of the preferred prime phases}\label{sec:rotation}

The small primes carry information about the ordinate
of a counted point. For small values with $k\ge2$
there is a systematic change of their most likely
angles as the branch varies. A single small translation
of the ordinate accounts for part of this change
simultaneously at all primes. We calculate the remaining
error using the finite cumulant, keeping all prime
powers.

In this section take $e=-1$, $a=0$ and use local
scales. In the reduced equations of Section~\ref{sec:cost}
choose $z=-1+\ii u_R(\xi)$, where $u_R(\xi)$ gives
the minimum in the transverse direction as in
Section~\ref{sec:moving}. Denote the tilt at this
minimum by $P_\xi$. Write
\[
    P_0(x)=p_0+p_1 x,\quad w_2=\EE_{P_0}U_2,\quad
              b_*'=\sqrt{1+w_2/R},\quad y=x-R,
\]
where $p_0,p_1,w_2$ are real. For polynomials let
$K_D$ be the bilinear Hessian of $\cF_0$ at $P_0$,
and set
\[
     V=K_D(\ii y,\ii y),\qquad
       l_*=\frac{r}{2b_*'R},\qquad d_*=\frac{r b_*'}{2V}.
\]
In particular $V\asymp R^2$ by convergence of the
low Hessian and its positive definiteness in the limit.

\begin{lem}\label{lem:shift}
At fixed sufficiently large $D$ the exact variation is
\begin{equation}\label{eq:rotation}
    \left.\frac{\dd P_\xi(x)}{\dd\xi}\right|_{\xi=0}
                  =\ii l_* y P_0(x)+\ii d_* y .
\end{equation}
\end{lem}

\begin{proof}
At $\xi=0$, $V_r=\ii r b_*'$ and
$\partial_{U_2}V_r=\ii r/(2Rb_*')$. By tangency
\eqref{eq:tangent}, the derivative of the quadratic
coefficient of $P_\xi$ is $\ii p_1 l_*$ and those
of higher degree vanish. The two low targets have
purely imaginary derivatives. Conjugation at $P_0$
separates the real and imaginary blocks of the Hessian.
Thus the derivatives of the low coefficients are
purely imaginary as well. Stationarity in $u$ reads
\[
 0=\Im p_0(\xi)/R+\Im p_1(\xi)+
        \xi\Re\big(\overline{p_1(\xi)}\,\ii\partial_z V_r\big).
\]
Since $\ii\partial_zV_r=r/(2b_*')$ at zero, differentiation
gives $\dot P_0(R)=0$, using also the quadratic
coefficient just computed. This proves the form
of \eqref{eq:rotation} with $d_*$ yet to be determined.

The required covariance identity is
\begin{equation}\label{eq:covrot}
 K_D(\ii y,\ii y P_0)
     =\EE_{P_0}(U_2-2RU_1+R^2U_0)= w_2+R=R(b_*')^2 .
\end{equation}
In the local exponent \eqref{eq:cumulant}, replace
$P_0(x_j)$ by $\exp(\ii t(x_j-R))P_0(x_j)$ for every
power $p^j$. This rotates the law of $\omega_p$ by
$p^{-\ii t}$. The infinitesimal change of exponent
is that of the direction $\ii y P_0$. Differentiating
the mean of $\Im(U_1-RU_0)$ at zero therefore gives
the first equality by $x_j-R=-j\log p$. One may
differentiate at each prime and sum the absolutely
convergent covariances for fixed $D$. The second
equality uses the means $U_0,U_1$ have at $P_0$.

By the slope constraint the derivative at zero of
$\EE_{P_\xi}\Im(U_1-RU_0)$ is $r b_*'$. By the form
of the variation and \eqref{eq:covrot} it is also
$l_* R(b_*')^2+d_* V$. This proves the formula
for $d_*$.
\end{proof}

At $\xi=\eta$ rotate the observed phase at $p$ by
$p^{\ii\eta l_*}$. In terms of this new phase the
coefficient $P_\eta(x_j)$ is multiplied by
$\exp(-\ii\eta l_*(x_j-R))$. For $p\le D$ we obtain
\begin{equation}\label{eq:rotated}
 \left|\e^{-\ii\eta l_*(x_j-R)}P_\eta(x_j)-P_0(x_j)\right|
      \ll R(1+j)^{J+2}(\eta/R^2+\eta^2).
\end{equation}
Indeed $|x_j|\le(1+j)R$, the first term on the right
of \eqref{eq:rotation} cancels, and $|d_*|\ll R^{-2}$.
For the quadratic remainder of $P_\eta$ use
Proposition~\ref{prop:system}, retaining the factor
$R^{1-i}$ at each degree $i\ge2$. For the rotation use
$|\e^{\ii t}-1-\ii t|\le t^2/2$.
The residual term of order $\eta/R^2$ in relative units
will enter the separation estimate.

\section{Alignment of the prime phases}\label{sec:alignment}

To prove separation we will use the phase $\theta_p$
of Section~\ref{sec:cells} at the actual ordinate of
the zero. We need information on two ranges of primes.
For small primes we can specify each phase with good
precision. For primes of size comparable to $D$ it is
the distribution over a whole interval of primes that
distinguishes one real part from another.

Use the common $D$ and put $s'=s$, $D'=D$ in the
fixed threshold problem and $s'=\sigma$, $D'=D_\sigma$
in the moving one. Write $R',N',T',\eta'$ for scales
at $s',D'$, with primes on parameters here denoting
local values. For $e=-1$ and $k\ge2$ use $l_*$ of
Section~\ref{sec:rotation} at $s',D'$ and set
$\Delta=\eta' l_*$. In all other cases set
$\Delta=0$. Put
\[
 \vartheta_p=\theta_p p^{\ii\Delta},\qquad
 \epsilon_*=\begin{cases}
   \sqrt{R/N} &\text{without a phase test if } e=1\text{ or }k=1,\\
   1/T' &\text{with a phase test if } e=1\text{ or }k=1,\\
   \eta'/R^2 &\text{otherwise}.
 \end{cases}
\]
The ranges are those of Theorems~\ref{thm:counts}
and \ref{thm:adaptive}, including their assertions
for $D\le\kappa L$ with sufficiently small $\kappa$.

\begin{prop}\label{prop:alignment}
Fix $0<\theta<1$. Apart from a relative $o(1)$
of the indices, one has simultaneously
\begin{equation}\label{eq:smallprimes}
          |\vartheta_p-e|\ll\epsilon_*+(p/D)^{s'/2}
                                     \qquad (p\le D^\theta).
\end{equation}
For dyadic $P_1=1,2,4,\ldots$ up to $D^\theta$,
with $\pi_1$ the number of primes in $(P_1,2P_1]$,
one also has
\begin{equation}\label{eq:dyadic}
 \sum_{P_1<p\le2P_1}|\vartheta_p-e|^2
       \ll \epsilon_*^2\pi_1+
              \frac{\pi_1+R}{R}(P_1/D)^{s'} .
\end{equation}
The next two assertions use the original phases.
For any fixed $\epsilon_4>0$ one can also impose,
with $M_1=\delta_1D$ for sufficiently small fixed
$\delta_1>0$,
\begin{equation}\label{eq:block}
    \sum_{M_1\le p\le2M_1}(1-e\Re\theta_p)
                       \le\epsilon_4 M_1/\log M_1 .
\end{equation}
Finally, on $0\le x\le1$ the difference of the two
complex measures
\begin{equation}\label{eq:primedensity}
  \frac1N\sum_{0\le\log(D/p)\le1}
       \theta_p\,\delta_{\log(D/p)},\qquad
  e\,\mu\big(\e^{s' x'} P_{*,s'}(x')\big)\e^{-x}\dd x,
       \quad x'=x+\log(D'/D)
\end{equation}
tends weakly to zero there, using the odd extension
of $\mu$. The polynomial is the affine maximizer
at $s'$. Neither parameter in the second measure
has to converge.
\end{prop}

\begin{proof}
Use the good cells and concentrations of
Sections~\ref{sec:fraction} and \ref{sec:profiles}
on each branch. They imply in local units
$|a|+|z-e|\ll\eta'$, with $a=0$ at a moving
threshold. For the cost test we can return to $P$
itself, since the quadratic error in \eqref{eq:cancel}
is now $O(\eta' R^{J-2})=o(1)$ by \eqref{eq:coarseW}.
Hence the test \eqref{eq:linear} at an index has
excess over its log integral at least $W_0-O(1)$
or $W_r(\sigma)-O(1)$, as appropriate.

We compare the local exponents in the rotated phases
with those of real polynomials. For $e=-1$ and $k\ge2$,
\eqref{eq:rotated} remains valid with the actual test
in place of $P_{\eta'}$, at the local scales. In fact
the difference in $a,z$ from the minimizer used there
is $O(\sqrt{R/N}+1/T')=o(\eta'/R^2)$ by concentration.
Use the same uniform derivative bounds on the
coefficients, and in the comparison include the real
weight $\e^{-a j\log p/R'}$ unchanged. For the other
cases conjugation preserves the branch, even at
$\xi=\eta'$. Here $y_r=0$ and
$|\Im z|\ll\sqrt{R/N}$ without a phase test, or
$|\Im z|\ll1/T'$ with one since both retained lifts
are bounded. Move from the real part of $z$ to $z$
in Proposition~\ref{prop:system}. Again retain the
factor $R^{1-i}$ in the coefficient of degree $i\ge2$.

For $p\le2D^\theta$ the exponent at that prime has
first harmonic amplitude
\[
     v_p=\e^{s'x'-a+ax'/R'}|P(x')|
                 \asymp R (D/p)^{s'},\qquad x'=\log(D'/p).
\]
After division by this amplitude its maximum is at
angular distance $O(\epsilon_*)$ from the phase $e$.
Indeed for the real comparison polynomial, reflection
and uniqueness place the
maximum at one of the two real phases. For large
primes it is at $e$ by the cosine approximation, and
for bounded primes by the projection of the logarithmic
curve in Lemma~\ref{lem:smooth}. The error in angular $C^2$
norm after division is $O(\epsilon_*)$, since $x'\gg R$
and the factor polynomial in $j$ in the comparison is
summable against $p^{-(j-1)(s'+a/R')}$. The truncated
powers change these norms by arbitrarily small inverse
powers of $D$. The strict curvature at the maximum
gives the stated location.

Add to $Q$ the term
\begin{equation}\label{eq:penalty}
                 c_{13}v_p(1-e\Re\vartheta_p)
\end{equation}
for small fixed $c_{13}>0$. Under the original tilt
on the torus the angular density has a Gaussian bound
about its maximum at scale $v_p^{-1/2}$ by the proof
of Lemma~\ref{lem:smooth}. Since
$1-e\Re\vartheta_p=|\vartheta_p-e|^2/2$, the increase of the
log integral is at most $O(1)+O(v_p\epsilon_*^2)$.
On failure of \eqref{eq:smallprimes} with a sufficiently
large implied constant the gain at the index exceeds
this by any prescribed fixed multiple of $R$.
Here $v_p(p/D)^{s'}\gg R$ and $v_p\ll R D^{s'}=o(N)$.
The additional test has the moment bounds in
Section~\ref{sec:heights} and the total test remains
$O(N)$ at the index.

For \eqref{eq:dyadic} add the penalties over the whole
block, replacing $v_p$ by a common
$v=c_{14}R(D/P_1)^{s'}$ small enough that $v\le v_p$
there. By independence the log integral increases by
$O(\pi_1(1+v\epsilon_*^2))$. Failing \eqref{eq:dyadic}
with a sufficiently large constant again gives excess
over this increase by any required multiple of $R$.
The total absolute bound for the added terms is
$O(vP_1)=o(N)$ since $R^2 D^{-(1-\theta)(1-s')}\to0$.

Apply the grid upper bound in Section~\ref{sec:fraction},
also summing over the individual primes or blocks.
Use the amplitude in \eqref{eq:penalty} and the
translation $\Delta\in[-1,1]$ as further grid parameters
and increase the fixed mesh exponent $B_5$.
All changes in the form and in its log integral are
$o(1)$ since the absolute coefficient and derivative
bounds are polynomial. The untilted mean of the
additional term is positive and the frequency indices
are still polynomial, so the same mass bound holds.
The grid size is independent of the implied constant
required in \eqref{eq:smallprimes}. Fix that constant
large enough to absorb the grid, the prime sum and
the $O(R)$ losses in the log counts. For the moving
threshold use the integral lower bound of
Section~\ref{sec:profiles}. This proves both
\eqref{eq:smallprimes} and \eqref{eq:dyadic}.

For \eqref{eq:block}, take $\delta_1$ small enough
that $x'$ throughout the block is large and positive.
For fixed $\delta_1$ the maxima of the local exponents
are at distance $o(1)$ from $e$, since
$P-eP_{*,s'}\to0$ and $P_{*,s'}(x')>0$ there.
The minimum first harmonic amplitude on the block
in the limit tends to infinity as $\delta_1\downarrow0$.
Under the original tilt,
\[
     \EE_P\exp(1-e\Re\theta_p)=1+O(1/v_p)+o(1)
\]
by the angular second moment and the bounded range
of $1-e\Re\theta_p$. This holds for the short sum
as well, with uniform constants for large $x'$.
Add the whole sum in \eqref{eq:block} to the test.
By independence under the torus tilt and the prime
number theorem its log integral increases by at most
$\epsilon_4 M_1/(2\log M_1)$ for fixed $\delta_1$
sufficiently small and then $D$ large. Thus failure
gives extra cost $\gg\epsilon_4 M_1/\log M_1$.
The added absolute bound is $O(N)$, with polynomial
frequency indices. Use the same grid and mass argument,
fixing $\delta_1$ before $\kappa$.

Finally on $0\le x\le1$ the tilted mean of $\theta_p$
is $e\,\mu(\e^{s' x'}P_{*,s'}(x'))+o(1)$ uniformly.
Indeed the higher harmonics tend uniformly to zero
and the first harmonic gives this mean by the circle
integral. The prime number theorem with the common
$D$ now gives the second measure in \eqref{eq:primedensity}
for the means up to weakly vanishing errors. The
functions of $x$ involved range over a compact family.

To compare with actual phases, partition $[0,1]$
into $\lceil R\rceil$ equal intervals, assigning
each boundary to just one interval. Add to the test
a real or imaginary component of the sum of phases
in one interval, times $\pm\lambda_0/R^2$ for
sufficiently small fixed $\lambda_0>0$. By boundedness
and independence the increase of the log integral
is the corresponding tilted mean of the added term
plus $O(\lambda_0^2 N/R^4)$. A deviation larger than
$N/R^2$ in either component therefore gives for one
test an additional cost $\gg N/R^4$. The same grid
estimate applies, the added terms having zero untilted
mean and absolute bound $O(N)$. The total discrepancy
of interval masses after division by $N$ is $O(1/R)$.
Both measures have bounded total variation. Uniform
approximation by step functions on these intervals
proves \eqref{eq:primedensity}, also for bounded
equicontinuous families of test functions.
\end{proof}

\section{Keeping a signed sum of logarithms away from zero}
\label{sec:frullani}

A lower bound for the first return of the prime phases
will complete the spacing argument. We first isolate
its analytic part. For a polynomial $P$ with constant
coefficient one and remaining coefficients bounded by
one, a useful question is how small it can be on a
short real interval close to one. For related estimates
on $[0,1]$ see Borwein, Erd\'elyi and K\'os \cite{BEK}
and the discussion in \cite[pp.~1--2]{ErdOrder}.
Here it is integrals of $P$, possibly with considerable
cancellation, that we must bound from below.

\begin{lem}\label{lem:last}
Let $B$ be sufficiently large, $h\le B^3$, and take
real numbers $c_0,\ldots,c_h$ of modulus at most one,
with $c_0=1$ and $\sum c_j=0$. Then for some absolute
$c>0$,
\begin{equation}\label{eq:last}
     \sup_{x\ge cB^2}
         \left|\sum_{j=0}^h c_j\log(x+j)\right|>\e^{-B}.
\end{equation}
\end{lem}

\begin{proof}
Write $P(z)=\sum c_jz^j$ and $F_0(x)=\sum c_j\log(x+j)$.
Set $n=\lfloor B/10\rfloor$, $d=\lfloor n/100\rfloor$
and $A=\alpha_0 n$, where $\alpha_0>0$ is a small
absolute constant to be fixed. Suppose
$|F_0(x)|\le\e^{-B}$ throughout $x\ge An$.

\smallskip
\noindent\emph{An integral of a square.}
For $f(u)=P(u^{1/A})$ and integers $j\ge0$,
\[
          -F_0(A(n+j))=\int_0^1 u^{n+j-1} f(u)
                                      \frac{\dd u}{-\log u}.
\]
Indeed integrate the difference of two exponentials
with measure $\dd t/t$, using $\sum c_j=0$, and set
$u=\e^{-At}$. Thus we can test the integral against
any polynomial at a cost of its coefficient $\ell^1$
norm. We use this to insert a second copy of $f$
on a central interval.

On $|u-1/2|\le3/8$ the principal branch gives a
holomorphic $f$ of modulus at most $h+1$.
Let $S$ be its Taylor polynomial of degree $d$ about
$1/2$. By Cauchy's estimate,
\[
  \|S\|_{\ell^1}\ll(h+1)4^d,\qquad
    \sup_{[1/4,3/4]}|f-S|\ll(h+1)(2/3)^d,
\]
using $\|(u-1/2)^j\|_{\ell^1}=(3/2)^j$.
Test with $(1-u)^n S(u)$. For
$W(u)=[u(1-u)]^n/(u(-\log u))$ this gives
\[
            \left|\int_0^1 W f S\dd u\right|
                       \ll(h+1)2^n4^d\e^{-B}.
\]
Off $[1/4,3/4]$ the absolute contribution is
$O((h+1)^2 4^d(3/16)^{n-1})$, since $-\log u\ge1-u$.
On that interval replacing $S$ by $f$ costs
$O((h+1)^2 4^{-n}(2/3)^d)$ and leaves a nonnegative
integrand. On $[.49,.51]$ one has $u(1-u)\ge.2499$,
so
\[
 \int_{.49}^{.51}f(u)^2\dd u
  \ll (h+1)^2\frac{8^n4^d\e^{-B}+(3/4)^n4^d+(2/3)^d}
                          {(.9996)^n}\le \e^{-.003 n}.
\]
For the slowest term use
$\log(3/2)/100+\log(.9996)>.0036$.
The bound $|f'|\ll h+1$ in the same interval gives
$|f|\le \e^{-c_1 n}$ on $[.491,.509]$ for some absolute
$c_1>0$. Indeed at a point with modulus $M_0$ one
retains at least half that modulus on an interval of
length $\gg M_0/(h+1)$.

\smallskip
\noindent\emph{Returning to the constant coefficient.}
In $|z-1/4|<3/4$ the polynomial $Q(z)=(1-z)^2P(z)$
is bounded by an absolute $C_0>1$, since
$|1-z|^2\ll1-|z|$. This factor avoids a loss depending
on $h$. Map the disc to the right half-plane by
\[
                       w=A(1-z)/(z+1/2).
\]
Write $\widetilde Q(w)=Q(z)$, so $\widetilde Q(2A)=1$.
For $z=u^{1/A}$ we have $w\to-(2/3)\log u$ uniformly
on $[.491,.509]$. The image contains $J=[.455,.465]$
for all sufficiently large $A$. On this segment
$|\widetilde Q|\le\e^{-c_1 n}$.

In the right half-plane slit along $J$ take
\[
          V(w)=\int_J\log\left|\frac{w+x}{w-x}\right|\dd x .
\]
It is positive and harmonic, continuous up to $J$
by integrability of the logarithmic singularity,
zero on the imaginary axis and tending to zero at
infinity. Write $C_2=\max_J V<\infty$. At $2A$ one
has $V(2A)\ge c_2/A$ for some absolute $c_2>0$.
The subharmonic maximum principle applied to
\[
           \log(|\widetilde Q|/C_0)+(c_1 n/C_2)V
\]
gives $\log C_0\ge c_1 c_2 n/(C_2 A)$. Choosing
$\alpha_0<c_1 c_2/(C_2\log C_0)$ contradicts this.
All these constants were independent of $\alpha_0$.
Now $c=\alpha_0/400$ suffices in \eqref{eq:last}.
\end{proof}

\section{An obstruction to a simultaneous return}
\label{sec:return}

Let a prime phase travel at angular speed $\log p$.
How well can all the phases up to a given size return
to their starting points at a large time $b_0$?
For the complementary question of finding a simultaneous
approximation to prescribed targets in every sufficiently
long interval see Korolev and Rezvyakova
\cite[Corollary~1, p.~94]{KorRez}.

\begin{thm}\label{thm:return}
There are absolute $c,C>0$ with the following property.
Take $b_0$ sufficiently large, $B=\log b_0$, $X=C B^2$
and real representatives $\epsilon_p$ of $b_0\log p$
modulo $2\pi$. Then
\begin{equation}\label{eq:energy}
          \sum_{n\le X} E(n)^2\ge c,\qquad
        E(n)=\sum_{\substack{p^\nu\mid n,\ \nu\ge1\\
                             p^\nu>\sqrt B}}\epsilon_p .
\end{equation}
In particular, possibly reducing $c$,
\begin{equation}\label{eq:return}
       \max_{p\le C B^2}\dist(b_0\log p,2\pi\Z)\ge c/B .
\end{equation}
\end{thm}

To obtain the last assertion take shortest representatives,
of maximum modulus $\epsilon$. Primes $p>B^{1/4}$
occur at most $4\log X/\log B=O(1)$ times per integer
in $E$, with multiplicity. A smaller prime can enter
only when its first power above $\sqrt B$ divides $n$.
There are $O(XB^{-1/4})$ such integers in total.
Even $O(\epsilon\log X)$ per exceptional integer gives
$\sum E(n)^2\ll X\epsilon^2$, as required.

The proof of \eqref{eq:energy} uses signed sums of
logarithms along an arithmetic progression. We want
one whose absolute value after multiplication by $b_0$
is between $1/2$ and $1$. We control the errors from
the prime factors \emph{before} finding the progression.
The construction uses approximate moment equalities,
related to the exact equalities of the Prouhet--Tarry--Escott
problem \cite[p.~2]{ErdOrder}, together with exact counts
in residue classes.

\subsection{Choosing the signs}

Put
\[
 h=\lceil50B^2\rceil,\qquad m=\lceil4B\rceil,\qquad
     C=310 a_0,\qquad S=\sum_{n\le X}E(n)^2 ,
\]
where $a_0$ is a sufficiently large absolute integer
specified below. Extend $E$ by zero outside $[1,X]$.
For each binary vector $(u_0,\ldots,u_h)$ record the
following data.
\begin{enumerate}
\item Record the number of ones in each residue class
modulo each $1\le q\le\sqrt B$. The logarithm of the
number of possibilities is $O(B\log B)=o(h)$.
\item For each $1\le i<m$ record
$\sum_{j=0}^h u_j(j/h)^i$ rounded to the nearest
multiple of $\e^{-2B}$. The logarithm of the number
of possibilities is at most $(8+o(1))B^2$, since
each sum lies in $[0,h+1]$.
\item For integers $1\le a\le a_0$ and
$-a_0h\le v\le X$ take the sums
\begin{equation}\label{eq:progressions}
             \sum_{j=0}^h (u_j-1/2)E(v+aj).
\end{equation}
Record their nearest multiples of $K_1\sqrt S$, with
$K_1$ a large constant depending only on $a_0$.
If $S=0$ record only zeros. The negative starts allow
us to drop any common initial segment of two vectors.
\end{enumerate}

The last list has length $L_1=O_{a_0}(h)$. We bound
the number of possible lists on at least half the
vectors. For uniform independent bits the expected
sum of squares of \eqref{eq:progressions} over the
list is at most $L_1 S/4$, since $j\mapsto v+aj$ is
injective. Keep the vectors with sum of squares at
most $L_1 S/2$. For $S>0$ write $z_i$ for the rounded
entries divided by $K_1\sqrt S$. Each nonzero rounding
increases the modulus by at most a factor two, so
\[
             \sum |z_i|\le\sum z_i^2\le 2L_1/K_1^2 .
\]
For $T_1=\lfloor2L_1/K_1^2\rfloor$ there are at most
$2^{T_1}\binom{L_1+T_1}{T_1}$ lists, by counting absolute
values and then signs. Using
$\binom{n}{j}\le(\e n/j)^j$ for $j>0$, take $K_1$ large
enough that the logarithm of this bound is at most
$h/10$. The total logarithm from all three records
is less than $h\log 2$ for large $B$. Thus two distinct
retained vectors have identical data.

\subsection{A last crossing}

Subtract the two vectors, drop the common prefix of
length $j_0$ and change sign if necessary to obtain
$c_0=1,c_1,\ldots,c_l\in\{-1,0,1\}$, $l=h-j_0$.
The first record gives $\sum c_j=0$. Put
$F_0(x)=\sum_{j=0}^l c_j\log(x+j)$.
For $x\ge4h$ expand $\log(x-j_0+i)$ in $i/(x-j_0)$,
using the original indices $i$. The second record gives
\[
     |F_0(x)|\le \e^{-2B}\sum_{i=1}^{m-1}3^{-i}/i
                              +2(h+1)3^{-m}<\e^{-B}.
\]
By Lemma~\ref{lem:last}, $b_0|F_0|$ exceeds one
somewhere beyond $c_3 B^2$ with $c_3>0$ absolute.
At the last crossing $x_0$ of the level one,
\[
    c_3B^2\le x_0\le4h,\qquad b_0|F_0(x)|\le1\quad (x\ge x_0).
\]

On $[x_0,2x_0]$ take the Taylor polynomial of $b_0 F_0$
of degree $\lceil2B\rceil$ at $3x_0/2$. The logarithm
expansions have ratio at most $1/3$, hence uniform
error $O(\e^B(h+1)3^{-2B})=o(1)$. The polynomial has
supremum norm at most two. Markov's polynomial
inequality gives derivative $O(B^2/x_0)=O(1)$.
This is the reason for the quadratic distance in
Lemma~\ref{lem:last}. Taking $a_0$ large enough and
$v_0=\lceil a_0 x_0\rceil$, we have
\begin{equation}\label{eq:crossing}
    1/2\le b_0|F_0(v_0/a_0)|\le1,\qquad v_0+a_0 h\le X .
\end{equation}
The constants up to the choice of $a_0$ are independent
of the recorded errors and of $a_0,K_1$. We can thus
fix $a_0$, then $K_1$, before choosing the signs.

\subsection{Factoring the integers}

Reduce $v_0/a_0=v/a$ to lowest terms.
Since the coefficients sum to zero,
\[
             F_0(v/a)=\sum_{j=0}^l c_j\log(v+aj).
\]
For any prime power at most $\sqrt B$, divisibility of
$v+aj$ is a periodic condition on $j$ modulo that power.
The first record is preserved under shifting away the
common prefix. Thus these powers give no contribution
to the signed sum of prime errors. All the others give
\[
             b_0 F_0(v/a)\equiv\sum_{j=0}^l c_j E(v+aj)
                                     \pmod{2\pi}.
\]
The sum on the right has modulus at most $K_1\sqrt S$
by the third record at $(a,v-a j_0)$. The distance
to the lattice on the left is at least $1/2$ by
\eqref{eq:crossing}. This proves \eqref{eq:energy}
and Theorem~\ref{thm:return}.

\section{From the local picture to large vertical gaps}
\label{sec:distance}

We finish the proofs of Theorems~\ref{thm:distance}
and \ref{thm:orders}. Discard a relative $o(1)$
of the indices so that the remaining ones have good
neighbourhoods, are simple and satisfy the concentrations
of Sections~\ref{sec:fraction} and \ref{sec:profiles},
selection as in \eqref{eq:choose}, and
Proposition~\ref{prop:alignment}. We may impose the
convergences of Theorem~\ref{thm:geometry} or the first
two parts of Theorem~\ref{thm:orders} for the relevant
order, with errors tending to zero sufficiently slowly.
First we separate any two remaining indices. Then we
account for possible neighbours among the discarded ones.

\subsection{The first positive gap}

Write $\xi$ for the difference of two remaining points
$w,w+\xi$ and $b_0=|\Im\xi|$. We show that $b_0\to\infty$.
A finite positive subsequential limit would give
a simultaneous period at $2,3$ by \eqref{eq:smallprimes},
since both translations $\Delta$ are $o(1)$.
This is impossible by unique factorization.

Suppose now that $b_0\to0$ on a subsequence.
At a fixed threshold $\Re\xi=o(1)$ by the depth bound.
For the moving threshold pass to limits of the two
abscissae, the two factors $D'/D$ of
Section~\ref{sec:alignment} and the unit number
$\e^{-\ii R\Im\xi}$. The empirical measures in
\eqref{eq:primedensity} differ by the multiplier
$\e^{-\ii R\Im\xi}\e^{\ii x\Im\xi}$, which tends uniformly
to a constant of modulus one. Hence the two limiting
densities have the same modulus on $[0,1]$. By strict
increase of $\mu$ on the positive half-line,
\[
       \e^{\sigma_1 x}|P_1(x)|=\e^{\sigma_2 x}|P_2(x)|
                                \qquad(0\le x\le1),
\]
with the limiting shifts absorbed into nonconstant
real affine polynomials and limiting abscissae
$\sigma_1,\sigma_2$. Squaring and continuing to all
real $x$, then letting $x\to\infty$, gives
$\sigma_1=\sigma_2$. Thus $\xi\to0$ in either case.

Use units at the first point, freezing its $R$,
and denote the units at the second by a subscript
two. Along the segment from $0$ to $\xi$,
\[
       |\e^{Ru}(\partial+R)^j g(w+u)|\ll H\qquad(j=0,1,2).
\]
At fixed threshold this is \eqref{eq:good} since
$R|\Re\xi|=o(1)$. At a moving threshold use the
bounds of Section~\ref{sec:track}. The local logarithmic
shift differs by $O(1)$ from the frozen one, and the
local $H$ is comparable to $H\e^{-R\Re u}$. Binomial
expansion gives the claim. The logarithm at the first
point suffices along this segment.

Integrate the derivative of $\e^{Ru}X_1(w+u)$ and
then that of $\e^{Ru}g(w+u)$. This gives
\begin{equation}\label{eq:fixedgap}
 \frac{\e^{R\xi}g'(w+\xi)}{H}
    = U_1(w)-z(w)-R\xi U_1(w)+O(|\xi|+R|\xi|^2).
\end{equation}
Here $U_1(w)-z(w)=O(\eta)$, $|U_1(w)|\to1$ and the
left side is $O(\eta_2)$ by the same comparison of
units. Absorbing the errors gives
$R|\xi|\ll\eta+\eta_2=o(1)$. The two $\eta$ are
therefore comparable and $|\xi|\ll\ell$.

For a moving threshold this contradicts
\eqref{eq:crossorder} at $d=k$ and local uniqueness.
For a fixed threshold take a sufficiently large
fixed disc in units of $\ell$. For $k=1$ there is
just one zero. For large values and $k\ge2$ the real
parts of all other limiting displacements are strictly
negative. The initial depth is $o(\ell)$, so no such
zero qualifies. For small values the opposite root
lies to the left by \eqref{eq:horizontal}. Every root
$t\ne\pm h_k$ has $\exp((r^2-t^2)/2)>1$ in
\eqref{eq:neighbour}, whereas the starting excess
$e\log|F(w)|-T$ is $O(RT/N)=O(q)$ by \eqref{eq:coarse}.
These zeros cannot satisfy the small-value inequality.
This rules out $b_0\to0$.

\subsection{Using the small primes}

Return to the common $D,R$ and put $s_-=s_+=s$
for fixed threshold and $s_-=s_0,s_+=s_1$ otherwise.
For this step only use
\[
       b'=|(\Im w_2-\Delta_2)-(\Im w_1-\Delta_1)|,
                    \qquad B=\log b',\qquad X=C B^2
\]
for the two points and the constant in
Theorem~\ref{thm:return}. Since $b'=b_0+o(1)$,
we still have $b'\to\infty$ and $B=\log b_0+o(1)$.
Choose $s_-/(1+s_-)<\theta<1$. We may assume
$X\le D^\theta$, since otherwise
$B\gg D^{\theta/2}\gg(D^{s_-}R^2)^{1/(2+2s_-)}$.

Choose shortest representatives $\epsilon_p$ of
$b'\log p$ modulo $2\pi$. Take
\[
 E_0=\begin{cases}
  R/\sqrt D &\text{without a phase test if } e=1\text{ or } k=1,\\
  R^2D^{-(1-s_+)}&\text{with a phase test if } e=1\text{ or } k=1,\\
  D^{-(1-s_+)/2}/R&\text{otherwise}.
 \end{cases}
\]
The ratio of the two rotated phases at $p$ is
$p^{\pm\ii b'}$. Thus \eqref{eq:smallprimes} implies
$|\epsilon_p|\ll E_0+(X/D)^{s_-/2}$ for $p\le X$.
By \eqref{eq:return}, $1\ll B(E_0+(X/D)^{s_-/2})$.
In particular $B$ exceeds a fixed positive power of
$D$, so $\log B\asymp R$.

We now use \eqref{eq:energy}. For primes $p>B^{1/4}$
the number of terms of $E(n)$ per integer is bounded.
The sum of squares of this part of $E$ is therefore
\[
  \ll X\sum_{B^{1/4}<p\le X}\frac{\epsilon_p^2}{p}
         \ll X\left(E_0^2+\frac{(X/D)^{s_-}}{R^2}\right).
\]
Indeed the number of occurrences of $p$ with multiplicity
is at most $X/(p-1)$. Use \eqref{eq:dyadic} for each
point on every dyadic block meeting the displayed range.
We have $\pi_1+R\ll P_1/R$ there. The term
$E_0^2/R$ per block occurs $O(R)$ times, and the terms
$(P_1/D)^{s_-}/R^2$ sum geometrically.
For the remaining primes the exceptional integer
bound following Theorem~\ref{thm:return} gives a sum
of squares
\[
    \ll XB^{-1/4}\log^2 X\big(E_0^2+(X/D)^{s_-}\big),
\]
absorbed in the preceding bound. Consequently
\[
  1\ll B E_0+B^{1+s_-}D^{-s_-/2}/R,\qquad
  B\gg\min\{1/E_0,(D^{s_-}R^2)^{1/(2+2s_-)}\}.
\]
This gives the unconditional spacing assertions.

\subsection{A longer gap under RH}

Let $\psi$ be smooth with compact support in $(1,2)$,
$0\le\psi\le1$, and $\widehat\psi(1)>0$, where
$\widehat\psi(z)=\int_0^\infty \psi(x)x^{z-1}\dd x$.
Fix $\epsilon_4$ small in terms of $\psi$, then
$\delta_1$ as in Proposition~\ref{prop:alignment}.
By \eqref{eq:block}, on adding the two angular losses
and using the squared triangle inequality,
\[
     \sum_{M_1\le p\le2M_1}(1-\Re p^{-\ii b_0})
                   \ll\epsilon_4 M_1/\log M_1 .
\]
For the von Mangoldt function $\Lambda_0$ the prime
number theorem therefore gives
\begin{equation}\label{eq:realblock}
  \Re\sum_n\Lambda_0(n)n^{-\ii b_0}\psi(n/M_1)
    \ge M_1\big(\widehat\psi(1)-O(\epsilon_4)-o(1)\big),
\end{equation}
since higher prime powers cost $o(M_1)$ in absolute
value.

On the other hand under RH the complex sum equals
\begin{equation}\label{eq:mellin}
   M_1^{1-\ii b_0}\widehat\psi(1-\ii b_0)
                     +O_\psi(\sqrt{M_1}\log(2+b_0)).
\end{equation}
Integrate $-(\zeta'/\zeta)(z+\ii b_0)M_1^z\widehat\psi(z)$
on the line of real part two with measure $dz/(2\pi\ii)$
and move to real part $-1$. Use the contour bounds in
Section~\ref{sec:point}. The transform decreases faster
than any power in the imaginary direction on this strip
by integration by parts. The pole contributes the
displayed main term, while the local count of zeros
gives the stated error from their residues. The
remaining integral is $O_\psi(M_1^{-1}\log(2+b_0))$.
Since $b_0\to\infty$, the first term in \eqref{eq:mellin}
is $o(M_1)$. Comparison with \eqref{eq:realblock}
gives $\log b_0\gg\sqrt{M_1}$ as claimed.

\subsection{Neighbours among all indices}

Decrease the constants in the two distance assertions
so that retained indices are more than twice the
asserted distance apart vertically. Each discarded
index can have at most one retained index within that
distance. Thus the number of retained indices with
a discarded neighbour is bounded by the number first
discarded. In the random model use translation-invariant
tests for retention, imposing the good conditions on
a fixed neighbourhood about the point. The same
argument applies to expected counts on a long interval,
enlarging it at both ends by the asserted distance
for the discarded indices. Let its length tend to
infinity at fixed $D$ and use stationarity.
This proves both separation assertions for the original
counts.

\section{A numerical enclosure of the maximum}\label{sec:enclosure}

Here is an optional refinement of Theorem~\ref{thm:peak}.
No numerical integration is needed for that theorem
or any of the frequency or spacing results. A calculation
with real balls gives
\begin{equation}\label{eq:enclose}
  \begin{aligned}
      .6107722670943&<s_*<.6107722670944,\\
      .00061494762568&<C(s_*)<.00061494762572 .
  \end{aligned}
\end{equation}
We specify the finite computation, including quadrature
errors. It uses the notation of Sections~\ref{sec:abscissa}
and \ref{sec:halves}. All finite decimal inputs are
rational. The arithmetic used was Arb \cite{ArbFJ}
via python-flint 0.9.0 at 112 bits.

\subsection{Two pairs of test points}

Write $D_a=R_0-L_0$ at the trial value $a$. Compute
the six integrals \eqref{eq:halves} for $j=0,1,2$
at each of the four indicated pairs $(s,a)$.
The enclosing intervals in the last three rows
are rounded outwards.
\begin{center}
\begin{tabular}{lcc}
\toprule
$s$ & $.6107722670943$ & $.6107722670944$\\
\midrule
$10^{14}a_{\rm low}$  & $10360084624874$ & $10360084624910$\\
$10^{14}a_{\rm high}$ & $10360084624876$ & $10360084624912$\\
$10^{14}D_{a_{\rm low}}$ & $[6.9,7]$ & $[6.5,6.7]$\\
$10^{14}D_{a_{\rm high}}$& $[-6.9,-6.7]$ & $[-7.2,-7]$\\
$10^{12}M$ & $[-8.3,-5.1]$ & $[5.8,9]$\\
\bottomrule
\end{tabular}
\end{center}
The two signs in each column bracket the true $a$.
For $M$ use monotonicity of each unnormalized
moment in $a$ to take the interval hull of the two
evaluations, then use
\[
   S=L_1+R_1,\qquad b=\log S/\delta,\qquad M=b+(R_2-L_2)/S.
\]
The signs of $M$ give the first line of
\eqref{eq:enclose} by uniqueness. By monotonicity
$a(s_*)$ lies between the two outer trial values.
On this rectangle in $(s,a)$,
\[
    |\partial_s S|\le6a/h^4+4/\delta^3<340,\qquad
    |\partial_a S|\le1/h^3+1/(a\delta^2)<165.
\]
Differentiate under the integral with
$0\le v\mu'(v)\le\mu(v)\le\min(1,v/2)$, using
the decrease of $\mu(v)/v$. Enlarge the enclosure
for $S$ from the first column by $340$ times the
width in $s$ plus $165$ times the width in $a$
on both sides. Then evaluate $C=\delta a\exp(-sb)$
with this $S$ to get the second line of \eqref{eq:enclose}.

\subsection{Quadrature with an explicit remainder}

For $L_j$ integrate to $U=256$, for $R_j$ to $U=128$.
Bound the positive tails respectively by the integrals
from $U$ to infinity of
$(a/2)u^{j+1}\e^{-hu}$ and $u^j\e^{-\delta u}$,
obtained by integration by parts. On each interval
of length $1/16$ use interpolation at $24$ equally
spaced nodes including both endpoints. More precisely,
for an integrand $G$ compute
\[
 \frac1{16}\sum_{k=0}^{16U-1}\sum_{i=0}^{23}
      w_i G\left(\frac{k+i/23}{16}\right),\qquad
 w_i=\int_0^1\prod_{\substack{0\le j\le23\\j\ne i}}
                       \frac{23x-j}{i-j}\dd x.
\]
Use rational polynomial arithmetic for the $w_i$,
checking $\sum_i w_i(i/23)^k=1/(k+1)$ for $0\le k\le23$.
At zero take the integrand to be zero. Else evaluate
$\mu(v)$ as the ratio of the two exponentially scaled
Bessel functions $I_1$ and $I_0$. Add the interval
from zero to the tail bound, and add a symmetric
error interval of radius $100U/8^{24}$.

To justify this radius, all six integrands extend
holomorphically with modulus at most $100$ to every
disc $|z-u|\le1/4$, $u\ge0$. Indeed $.61\le s\le.611$
and $0<a\le.105$. For $v=az\e^{-sz}$,
\[
       |v|\le.105(u+1/4)\e^{-s(u-1/4)}<.1 .
\]
For $v=az\e^{sz}$ and $u\le1$ one has $|v|<.3$.
In these cases the series give $|I_0(v)|\ge2-\e^{|v|^2/4}$
and $|I_1(v)|\le|v|\e^{|v|^2/4}/2$, so $|\mu(v)|\le|v|$.
For the left integrands one can use the bound
$.105\e^{1/4}(1+u)^3\e^{-.22u}<100$.

For $v=az\e^{sz}$ with $u\ge1$ one has
$|\arg v|\le\arctan(1/3)+.611/4<.48$.
Write $v=x+\ii y$, so $x>0$, $|y|<.6x$.
The circle integrals give
\[
 |I_0(v)|\ge I_0(x)(1-|y|(1-\mu(x)))>.4I_0(x),
       \qquad |I_1(v)|\le I_0(x).
\]
For the first inequality multiply the integral by
$\e^{-\ii y}$ before comparing to its value at $x$,
then use $x(1-\mu(x))\le1$. Thus the right integrands
are bounded by $2.5\e^{1/4}(1+u)^2\e^{-.389u}<100$.
Cauchy's estimate now bounds the derivative of order
$24$ divided by $24!$ by $100\cdot4^{24}$ on the
real axis. In the interpolation remainder the product
of distances to each symmetric pair of nodes is at most
the square of the half-length, $1/32^2$. Integrating
the remainder over the panels proves the claimed
error bound.

\section*{AI assistance and verification}

OpenAI Codex (GPT-6) developed the arguments, searched
the literature, wrote and reviewed the manuscript and
prepared the files. Lean 4.36.0 with Mathlib checked
the recurrence for the formal exponential of a complex
polynomial with zero constant term and the gap bound
in Lemma~\ref{lem:nogap}. It also checked algebraic
steps in the variation of the Hermite roots, the strict
bound on the largest root, the horizontal offsets and
the comparison of two phase costs. Other formal checks
include the algebraic inequalities in \eqref{eq:polyone}
and \eqref{eq:polytwo} and parts of the arithmetic
in the last crossing argument. In the reconstruction
of the logarithm, Lean verified the forward recurrence
and the full rank of the resulting evaluation matrix
under the stated conditions on its rows.
The finite calculation
of Section~\ref{sec:enclosure} relies on ball arithmetic
and is separate from these formal checks. Numerical checks
used local exponential models for the derivative zeros
and their inversion, finite tilted prime sums for
the covariance identity, and a reduced quadratic
model for the displacement of equal costs.
The analytic estimates, asymptotic counts
and distributional limits are written proofs and have
not been formalized. No part of the manuscript has
been verified by a human reader.

\phantomsection

\end{document}